\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{xcolor,booktabs,enumitem}
\usepackage[pdfdisplaydoctitle]{hyperref}
\hypersetup{bookmarksdepth=2,colorlinks=true,linkcolor={red!45!black},citecolor={blue!45!black},
 urlcolor={blue!55!black},pdftitle={Monoidal categorification and mutation equivalences for quantum cluster algebras}}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{example}[thm]{Example}
\numberwithin{equation}{section}
\allowdisplaybreaks
\setlist[enumerate]{label=\textup{(\roman*)},topsep=4pt,itemsep=2pt}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\HH}{\mathsf A}
\newcommand{\Rep}{\mathcal R_B}
\newcommand{\eps}{\epsilon}
\newcommand{\bcol}{\mathbf b}
\newcommand{\tr}{\mathsf t}
\newcommand{\im}{\operatorname{im}}
\newcommand{\alt}{\operatorname{Alt}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\UCA}{\mathcal U}
\newcommand{\CA}{\mathcal A}
\newcommand{\cur}{\mathcal R(E,\Omega)}
\newcommand{\curp}{\mathcal R(E',\Omega')}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\pol}{\mathcal P}
\newcommand{\art}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\title[Monoidal categorification for quantum cluster algebras]{Monoidal Categorification and Mutation Equivalences\\ for Quantum Cluster Algebras}
\author{Jiarui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by the National Natural Science Foundation of China (No. 12571038).}
\date{}

\begin{document}
\raggedbottom
\begin{abstract}
For a quantum cluster algebra with skew-symmetric principal part, we construct quantum monoidal seeds in a category of current representations. We assume that the extended exchange matrix $E$ and the integral skew form $\Omega$ satisfy $\Omega E=(I\;0)^{\tr}$. Each cluster monomial is the character of a real simple object. For a mutable cluster variable this object is also prime. Two nonsplit exact sequences realize each exchange, and their classes span the respective one-dimensional extension spaces. The construction assigns to each seed a category in which one-dimensional objects represent its variables. We lift mutation to an exact graded monoidal equivalence by reflecting Clifford modules at one vertex and using ordered flags in framed quiver representations to transport the remaining operators. After a sign correction, the quantum coordinate change along a path of mutations determines the composite functor between the two categories up to graded monoidal natural isomorphism. The correction is trivial for principal coefficients. With frozen variables inverted, the image of the character map contains the quantum cluster algebra and lies in the quantum upper cluster algebra. We obtain a monoidal categorification whenever the two algebras coincide. If the quiver admits a reddening sequence, the character map identifies the Grothendieck ring with the upper cluster algebra. The normalized simple characters then form the global cluster basis, and graded composition multiplicities give its structure constants.
\end{abstract}
\maketitle
\vspace{-1.2\baselineskip}
\setcounter{tocdepth}{1}
\begingroup
\linespread{0.93}\selectfont
\tableofcontents
\endgroup
\clearpage
\section*{Introduction}

We construct \emph{quantum monoidal seeds} in the sense of \cite[Section~6]{KKKO} for quantum cluster algebras with skew-symmetric principal part and the compatible forms specified below. Each cluster monomial is the character of a simple object whose square is simple. Two nonsplit exact sequences realize each exchange, one for each order of the factors.

Mutation plays two roles in this construction. To each quantum seed we attach a category of \emph{current representations} with the geometric fusion of \cite{Fcr}. In Theorem~\ref{intro:mutation} we lift each mutation to an exact graded monoidal equivalence between the categories of adjacent seeds. The characters of an object and its image are the Laurent expansions of the same element in the two seeds.

In Theorem~\ref{intro:seed} we fix one category and mutate a quantum monoidal seed in it. We replace the simple object at the chosen vertex by one representing the new cluster variable. The other objects of the seed remain unchanged up to isomorphism.

We also compare paths of mutations. For principal coefficients, two paths between the same seeds that induce the same quantum coordinate change give isomorphic graded monoidal functors. If the quiver admits a reddening sequence, Theorem~\ref{intro:upper} identifies the Grothendieck ring with the quantum upper cluster algebra via the character map. The normalized simple characters then form the global cluster basis of Fei and Liu \cite{FL}.

\subsection*{A rank-one exchange}

Consider a seed with one \emph{mutable} variable and one \emph{frozen} variable. Mutation replaces the former and fixes the latter. Write $e_1,e_2$ for the coordinate vectors and $X^x$ for the based monomial of exponent $x\in\ZZ^2$. With $q$ an indeterminate, take
\[ X^xX^y=q^{x_1y_2-x_2y_1}X^{x+y}. \]
For the exchange column $e_2$, the variable replacing $X^{e_1}$ is $X^{-e_1}+X^{-e_1+e_2}$. Its products with the old variable are
\begin{align*}
 X^{e_1}\bigl(X^{-e_1}+X^{-e_1+e_2}\bigr)&=1+qX^{e_2},\\
 \bigl(X^{-e_1}+X^{-e_1+e_2}\bigr)X^{e_1}&=1+q^{-1}X^{e_2}.
\end{align*}

We call a one-dimensional representation a \emph{line}. In the original category the variables $X^{e_1},X^{e_2}$ are represented by lines $A,C$, respectively. The new mutable variable is represented by a line in the adjacent category. Transporting this line back by the inverse equivalence gives a two-dimensional simple $N$ in the original category. Thus mutation of the monoidal seed replaces $(A,C)$ by $(N,C)$.

The two exponent spaces of $N$, at $-e_1$ and $-e_1+e_2$, are both in degree zero. A raising operator takes the first to the second and a lowering operator takes the second to the first. Both maps are nonzero.

Write $*$ for the monoidal product for which characters multiply in the given order, $\mathbf1$ for its unit and $q$ for the shift up by one degree. Only the raising map is nonzero in $A*N$, and only the lowering map is nonzero in $N*A$. We obtain the nonsplit exact sequences
\begin{align*}
 0&\longrightarrow qC\longrightarrow A*N\longrightarrow\mathbf1\longrightarrow0,\\
 0&\longrightarrow q\mathbf1\longrightarrow q(N*A)\longrightarrow C\longrightarrow0 .
\end{align*}
Thus the order of the factors determines which line occurs as a subobject. The first Laurent identity alone cannot distinguish $A*N$ from $\mathbf1\oplus qC$. In the direct sum the raising map vanishes. In $A*N$ it prevents the sequence from splitting. To recover the exchange sequences in other seeds, we therefore transport morphisms as well as objects. Section~\ref{sec:current-consequences} shows that the same calculation gives both sequences for every mutation.

\subsection*{Equivalences for adjacent seeds}

Let $E$ be an integral $m\times n$ exchange matrix, $1\le n\le m$. The first $n$ coordinates are mutable and the others frozen. Write $\pi:\ZZ^m\to\ZZ^n$ for projection to the mutable coordinates and $e_j$ for the $j$-th coordinate vector in either lattice. We assume that $B=\pi E$ is skew-symmetric. We draw $B_{ij}$ arrows from $i$ to $j$ when $B_{ij}>0$. Let $\Omega$ be an integral skew form satisfying $\Omega E=\pi^{\tr}$. We call $(E,\Omega)$ a \emph{compatible pair}. The form may be singular. The \emph{quantum torus} has basis $X^x$ for $x\in\ZZ^m$ over $\ZZ[q^{\pm1}]$, with multiplication $X^xX^y=q^{\Omega(x,y)}X^{x+y}$.

An object $M$ of the category $\cur$ is a finite-dimensional complex vector space graded by an exponent $x\in\ZZ^m$ and an internal degree $s\in\ZZ$. At a mutable vertex $j$ the raising and lowering operators change $x$ by $Ee_j$ and $-Ee_j$, respectively. The commuting power sum operators preserve $x$. The relations among these operators come from the geometry of framed quiver representations. In particular the raising operators act through the spherical cohomological Hall algebra, and the lowering operators through its opposite. Writing $M_{x,s}$ for the graded spaces, we define the \emph{character} by
\[ \ch M=\sum_{x,s}q^s\dim M_{x,s}\,X^x . \]
The \emph{fusion} product of \cite{Fcr} uses flags in which the framings occur in a prescribed order. We incorporate a grading shift determined by $\Omega$ and reverse this order to obtain $M*N$. Then $\ch(M*N)=(\ch M)(\ch N)$.

For a mutable vertex $i$, let $(E',\Omega')$ be the mutated pair. Write $b=Ee_i$ and $b^\pm=[\pm b]_+$, where $[x]_+$ denotes the componentwise positive part of $x$. In the primed coordinates the old variable at $i$ becomes a sum of two monomials. Write $X'^x$ for the new based monomials. The \emph{quantum coordinate change} $\mu_i$ of \cite{BZ} is the isomorphism of skew fields given by
\[ X^{e_i}\longmapsto X'^{-e_i+b^+}+X'^{-e_i+b^-},\qquad X^{e_j}\longmapsto X'^{e_j}\quad(j\ne i). \]

We order exponents by $x\le_E y$ if $y-x$ is a nonnegative integral combination of the columns of $E$. Each simple has a least exponent in this order. The corresponding exponent space is one-dimensional. We call the simple \emph{normalized} if that space lies in degree zero. By the classification in \cite[Theorem~10.1]{Fcr}, a least exponent $x$ determines a unique normalized simple $S(x)$ up to isomorphism whenever such a simple exists. We write $S'(x)$ for the analogous simple in the mutated seed. Define the \emph{tropical mutation} by
\[ \phi_i(x)=x-2x_i e_i+[x_i]_+b^+-[-x_i]_+b^- . \]

A \emph{mutation path} is a finite sequence of mutations and relabelings of mutable vertices. Its quantum coordinate change is the composite of the corresponding isomorphisms of skew fields.

\pdfbookmark[2]{Theorem A. Mutation and comparison of paths}{overview-A}
\begin{mainthm}[Mutation and comparison of paths]\label{intro:mutation}
For each mutable vertex $i$ there is an exact graded monoidal equivalence
\[ \mathsf M_i:\cur\xrightarrow{\ \sim\ }\curp,\qquad \ch(\mathsf M_i M)=\mu_i(\ch M). \]
It sends $S(x)$ to $S'(\phi_i(x))$ without a grading shift.

Fix an order on the frozen indices. We can choose the tensor isomorphisms of these equivalences so that any two paths between the same compatible pairs inducing the same quantum coordinate change give isomorphic graded monoidal functors. For paths starting with principal coefficients the tensor isomorphisms from fusion already have this property.
\end{mainthm}

We construct the equivalence in Sections~\ref{sec:current-data}--\ref{sec:cm-chars} (Theorem~\ref{thm:currentmutation}). For \emph{principal coefficients} the exchange matrix and form are
\[ E=\binom{B}{I_n},\qquad \Omega=\begin{pmatrix}0&I_n\\-I_n&B\end{pmatrix}. \]
In this case $\cur$ is exactly the category $\Rep$ of \cite{Fcr}. If $B'=\pi E'$, a change of the frozen coordinates identifies the new category with $\mathcal R_{B'}$ (Corollary~\ref{cor:cm-principal}). Hence mutation gives equivalences of the categories attached to the quivers themselves. Along a path we mutate the frozen rows at every step and change coordinates at the end. Proposition~\ref{prop:cm-principal-path} and the example following it explain how resetting the frozen rows to $I_n$ after each step can change the resulting equivalence.

A simple object is determined up to isomorphism by its character. Hence two paths inducing the same coordinate change agree on the isomorphism classes of simples. The second assertion of Theorem~\ref{intro:mutation} gives a natural isomorphism on all objects, compatible with tensor products. In particular, it identifies the images of each short exact sequence under the two functors. On the quiver $1\to2$ with principal coefficients, for example, the five mutations $2,1,2,1,2$ followed by the transposition of vertices $1$ and $2$ give a functor monoidally isomorphic to the identity (Example~\ref{ex:cm-pentagon}). Theorem~\ref{intro:mutation} does not address whether one can choose these isomorphisms coherently for all relations among paths.

To compare two paths, we follow one and then the inverse of the other. The resulting autoequivalence fixes each simple up to isomorphism. We extend the comparison to a larger category of subquotients of finite direct sums of products of simples. Here we allow some simples of infinite total dimension. A $\CC$-linear exact graded monoidal autoequivalence of this larger category fixing all simples up to isomorphism is monoidally isomorphic to the identity if it preserves certain maps interchanging two lines (Theorem~\ref{thm:cm-detection}). The proof uses a special feature of the product with a line. In fusion order, tensoring on the left by a line of exponent $a$ shifts the index of each raising operator at $j$ by $a_j$, up to a sign. Tensoring on the right has the analogous effect on the lowering operators. With sufficiently large shifts on both sides we can recover each exponent space separately. By varying one side at a time we then recover the individual operators.

It remains to determine the effect of mutation on the interchange maps (Theorem~\ref{thm:cm-paths}). Even two consecutive mutations at the same vertex can multiply an interchange map by $-1$ when the frozen entries of the mutation column have opposite signs (Example~\ref{ex:cm-mixed-return}). Formula~\eqref{eq:cm-edge-sign} corrects the tensor isomorphisms by a sign. With principal coefficients the frozen entries of any column are all nonnegative or all nonpositive. This sign coherence makes the correction trivial (Corollary~\ref{cor:cm-edges}).

\subsection*{Mutation of monoidal seeds in a fixed category}

Fix an initial seed and use quantum coordinate changes to view all the seed tori inside its skew field. We first invert all frozen variables. The \emph{quantum cluster algebra} $\CA$ is generated by the variables of all seeds and the inverses of the frozen variables. The \emph{quantum upper cluster algebra} $\UCA$ is the intersection of the seed tori. A \emph{cluster monomial} is a based monomial in one seed with nonnegative mutable exponents.

We call the one-dimensional objects of exponent $e_j$ and degree zero the \emph{coordinate lines}. Write $K_0(\cur,*)$ for the Grothendieck group with multiplication induced by $*$ and $q$ acting by grading shift. A simple object is \emph{real} if its square is simple. It is \emph{prime} if it is noninvertible and in any factorization one factor is invertible. We use \emph{head} and \emph{socle} for the largest semisimple quotient and the largest semisimple subobject, respectively.

\pdfbookmark[2]{Theorem B. Monoidal seeds and exchange sequences}{overview-B}
\begin{mainthm}[Monoidal seeds and exchange sequences]\label{intro:seed}
The character embeds the Grothendieck ring in the initial quantum torus, with
\[ \CA\ \subseteq\ \ch K_0(\cur,*)\ \subseteq\ \UCA . \]
Each cluster monomial is the character of a real simple, and each mutable cluster variable is the character of a prime simple. If $M$ is any real simple and $N$ is simple, both $M*N$ and $N*M$ have simple head and simple socle.

The coordinate lines form a quantum monoidal seed admitting successive mutations in every mutable direction. The two exchange sequences are nonsplit and their classes span the respective one-dimensional extension spaces.
\end{mainthm}

For each seed choose one path from the initial seed and compose the equivalences of Theorem~\ref{intro:mutation} along it. Transporting the coordinate lines and the inverses of frozen lines back along this path gives the first inclusion. In the forward direction we obtain the second, since the Laurent coefficients of any object are graded dimensions in $\N[q^{\pm1}]$, where $\N=\{0,1,\ldots\}$. For a cluster monomial the character already determines the transported simple up to isomorphism.

Consider two adjacent seeds as in Theorem~\ref{intro:mutation}, with $i$-th coordinate lines $A$ and $A'$, respectively. The character of $\mathsf M_i A$ expresses the old variable in the new coordinates. To mutate the monoidal seed in $\cur$, we use a quasi-inverse $\mathsf M_i^{-1}$ and replace $A$ by $N=\mathsf M_i^{-1}(A')$. Its character expresses the new variable in the old coordinates. For $j\ne i$ the quasi-inverse takes the $j$-th coordinate line to the corresponding line in $\cur$, up to isomorphism.

The two exponents of $N$ are $-e_i+b^-$ and $-e_i+b^+$. The lines $C_-$ and $C_+$ of exponents $b^-$ and $b^+$ in degree zero represent the two monomials in the exchange relation. Shifting each product so that its simple quotient lies in degree zero gives
\begin{align*}
 0&\longrightarrow qC_+\longrightarrow q^{-\Omega(e_i,b^-)}(A*N)
     \longrightarrow C_-\longrightarrow0,\\
 0&\longrightarrow qC_-\longrightarrow q^{\Omega(e_i,b^+)}(N*A)
     \longrightarrow C_+\longrightarrow0 .
\end{align*}
The difference $\Omega(e_i,b^+)-\Omega(e_i,b^-)=1$ accounts for the shift of the subobject in each sequence. Both sequences remain nonsplit under the exact equivalence back to the initial category, where the outer terms may have dimension greater than one. Section~\ref{sec:current-consequences} computes the extension spaces using \cite[Theorem~14.3]{Fcr}. The assertions about heads and socles follow from \cite[Theorem~16.2]{Fcr}.

If $\CA=\UCA$, we obtain a monoidal categorification of the quantum cluster algebra (Corollary~\ref{cor:cm-categorification}). This holds, for instance, if one seed has acyclic principal part \cite[Theorem~7.5]{BZ}.

\subsection*{The upper cluster algebra and its basis}

Distinct normalized simple characters have distinct least exponents, so they are linearly independent over $\ZZ[q^{\pm1}]$. Even when every exponent occurs, spanning $\UCA$ requires a separate argument.

A monoidal category is \emph{rigid} if every object has left and right duals. With principal coefficients write each exponent as $(g+Bd,d)$ with \emph{weight} $g$ and \emph{charge} $d$. The \emph{elementary source} $P_{e_i}$ is the simple of weight $-e_i$ generated by a vector of charge and degree zero, its \emph{vacuum}. Its charge spaces are finite dimensional, but their sum can be infinite dimensional.

By Theorem~\ref{thm:cm-rigid}, every $x\in\ZZ^m$ occurs as the least exponent of a simple exactly when the category is rigid, or equivalently when all elementary sources are finite dimensional. Either extremal exponent then parametrizes the normalized simples in every seed by the symmetry with the opposite quiver \cite[Theorems~12.2 and~13.3]{Fcr}.

A \emph{reddening sequence} for $B$ is a sequence of mutations taking the lower $n$ rows of $\binom B{I_n}$ to a negative permutation matrix. Transporting the mutable coordinate lines back from this seed gives the elementary sources for principal coefficients.

\pdfbookmark[2]{Theorem C. The upper cluster algebra and its basis}{overview-C}
\begin{mainthm}[The upper cluster algebra and its basis]\label{intro:upper}
Suppose $B$ admits a reddening sequence. Then $\cur$ is rigid and the character map is an isomorphism
\[ \ch:K_0(\cur,*)\xrightarrow{\ \sim\ }\UCA . \]
The normalized simple characters form the global cluster basis of Fei and Liu \cite{FL}. The structure constants of this basis are the graded composition multiplicities of products of simples.
\end{mainthm}

We prove the isomorphism in Theorem~\ref{thm:current-upper} and identify the basis in Theorem~\ref{thm:current-global}. More explicitly, write $Z(x)=\ch S(x)$. The coefficient of $q^r Z(z)$ in the expansion of $Z(x)Z(y)$ counts the composition factors isomorphic to $q^r S(z)$ in $S(x)*S(y)$. In Section~\ref{sec:current-global} we return to the opening example to compute a multiplicity of two. For $1\to2$, Example~\ref{ex:cm-two} identifies the subobject in an exchange sequence transported to the initial seed.

To prove that the simple characters span $\UCA$, we must show that the expansion of each element terminates. Fix an element $f\in\UCA$. In the initial seed $t$, subtracting simple characters successively at minimal exponents of the remaining support gives a formal expansion. Its indices lie in $\operatorname{supp}_t(f)+E_t\N^n$, where $E_t$ is the exchange matrix and $\operatorname{supp}_t(f)$ is the Laurent support in this seed. Each coefficient is a finite sum, but the expansion could still have infinitely many nonzero coefficients.

Assume for the moment only that the elementary sources are finite dimensional. Lemma~\ref{lem:cm-adjacency} proves that the expansion has finite support on each coset of the subgroup generated by the mutation column. This lets us compare the coefficients in adjacent seeds without applying a change of coordinates to an infinite sum. To bound the entire support we use the seed $s$ reached by a reddening sequence. Let $L$ have as columns the least exponents in $t$ of the variables of $s$. Lemma~\ref{lem:cm-bound} gives $LE_s=-E_t$ and relates the least exponent in $t$ to the greatest exponent in $s$. Consequently every index in the initial expansion lies in
\[ \bigl(\operatorname{supp}_t(f)+E_t\N^n\bigr)\cap\bigl(L\operatorname{supp}_s(f)-E_t\N^n\bigr). \]
For fixed support exponents $u,v$, the equality $u+E_t d=Lv-E_t e$ determines $d+e$, since $E_t$ has full column rank. Only finitely many pairs $d,e\in\N^n$ have this sum.

To identify the basis, we use a geometric description of simple characters. By \cite[Theorem~10.2]{Fcr}, the graded pieces of a simple are images of the map from compactly supported to ordinary cohomology of a moduli space of framed quiver representations. In Section~\ref{sec:current-global} we show that the dimensions of these images count shifted skyscraper sheaves supported at the origin. This lets us read the composition multiplicities in a product from Fei's geometric multiplication formula \cite{Fei}. In the product of a seed variable with a simple character, we normalize the leading coefficient to one. Only strictly positive powers of $q$ occur in the coefficients of the other simple characters. This proves the triangularity required in every seed by the uniqueness theorem of Fei and Liu \cite[Theorem~2.8]{FL}.

We can also leave some frozen variables uninverted. We call a representation \emph{regular} at those indices if the corresponding coordinates of every exponent in its support are nonnegative. This condition is independent of the seed. Under reddening, if each such frozen vertex is a source or a sink relative to the mutable vertices in some seed, the regular simple characters give a basis of the corresponding upper algebra (Theorem~\ref{thm:cm-regular}). The seed may depend on the frozen vertex. Example~\ref{ex:cm-specialization} shows that a simple can survive the quotient by frozen lines even when its Laurent expansion in a particular seed vanishes on setting the corresponding variables to zero.

\subsection*{Construction of the equivalence}

We begin by lifting the quantum binomial formula to a construction on graded vector spaces. We call a mutable vertex a \emph{color}. Fix the vertex $i$ at which we mutate and write $b=Ee_i$. The raising and lowering operators at $i$ preserve each \emph{slice}, the direct sum of the exponent spaces on a coset of $\ZZ b$. The coordinate $w=x_i$ is constant along the slice since $B_{ii}=0$. After changing signs, the operators at $i$ satisfy Clifford relations whose coefficients depend on the power sums at the other vertices.

For $w\ge0$, reflection tensors the slice with an exterior algebra on $w$ generators, one in each degree $2a+1-w$ for $0\le a<w$. Its graded dimension, with $z$ recording exterior degree, is
\[ \prod_{a=0}^{w-1}(1+q^{2a+1-w}z). \]
The coefficients of this polynomial occur in the quantum binomial expansion of $\mu_i(X^{e_i})^w$. For instance, if $w=2$, the two generators have degrees $-1$ and $1$. The coefficient of $z$ is $q^{-1}+q$, the coefficient of the mixed monomial in the square of the exchange sum. Thus the two possible orders of the summands in the quantum torus correspond to the two homogeneous generators of exterior degree one.

For $w<0$ we remove an exterior factor by taking the common kernel of the first $-w$ raising operators. The Clifford form may be degenerate. The construction needs only a perfect pairing on a finite set of modes. Sections~\ref{sec:rankone}--\ref{sec:current-natural} construct the reflection and compare it with products in one color.

We must make the reflections on different slices compatible. A raising or lowering operator at another vertex maps one slice to another, and the Clifford form can change from one slice to the next. We encode each of these operations by an intertwiner involving an additional one-color factor. To transport such intertwiners we present objects as subquotients of products of simples, using Section~\ref{sec:current-simples}. Ordered flags in framed quiver representations give a presentation of these products by generators and relations. We can then compare the relations before and after reflection (Sections~\ref{sec:current-slices}--\ref{sec:cm-transport}). Example~\ref{ex:cm-path} explains the change of sign when two arrows cancel under mutation.

Specialization is essential. For distinct framing parameters an ordered product splits into tensor factors. Some intertwiners exist only when the parameters coincide. In the opening example $A*N$ is the fusion product $NA$. Assign parameters $u,v$ to the framing lines for $N,A$, respectively. One arrow goes from the first line to the mutable vertex and one from the vertex to the second line. Before specialization the exponent space at $e_2$ is the ideal $(u-v)$ of $\CC[u,v]$ \cite[Section~8]{Fcr}. Its fiber at the origin is a line, even though the inclusion of the ideal in the polynomial ring induces the zero map there. The raising operator sends the generator at exponent zero to the class of $u-v$. Since this class is nonzero, the first exchange sequence does not split.

We compare the kernels of the two flag presentations while their images are still torsion-free (Proposition~\ref{prop:current-words}). To transport a lowering operator, we extract Laurent coefficients before specializing the frame parameters (Lemma~\ref{lem:current-edges}). To compare products of arbitrary subquotients when the parameters coincide, we use the locally free quotients supplied by \cite[Theorem~6.2]{Fcr} (Section~\ref{sec:cm-fusion}). By Proposition~\ref{prop:cm-sign}, any two choices of auxiliary signs with the prescribed commutation factors give monoidally isomorphic functors. In Section~\ref{sec:cm-chars} we prove the character formula by comparing graded dimensions on each slice before and after mutation. This comparison also applies to the auxiliary simples of infinite total dimension.

\subsection*{Relation to earlier work}

In the definition of Hernandez and Leclerc \cite[Definition~2.1]{HL}, an isomorphism from the cluster algebra to the Grothendieck ring identifies cluster monomials with the classes of all real simples and cluster variables, including frozen ones, with the classes of all real prime simples. Theorem~\ref{intro:seed} realizes each cluster monomial by a real simple and each mutable cluster variable by a real prime simple. Our frozen lines are invertible.

We use the quantum monoidal seeds of Kang, Kashiwara, Kim and Oh \cite[Section~6]{KKKO}, who proved monoidal categorification for quantum unipotent coordinate algebras using symmetric quiver Hecke algebras \cite[Theorem~11.2.3]{KKKO}. For certain other categories of quiver Hecke modules, Kashiwara, Kim, Oh and Park \cite[Theorem~8.2]{KKOP} prove inclusions of the form in Theorem~\ref{intro:seed} with polynomial frozen variables. Here the equivalences of Theorem~\ref{intro:mutation} allow us to construct all the monoidal seeds of Theorem~\ref{intro:seed} from one-dimensional representations.

Gaiotto, Grygoryev and Li \cite[Sections~1.2 and~4]{GGL} study ordered products of line defects using bimodules over cohomological Hall algebras. The shifts and outer terms in our opening example also occur in their rank-one calculation \cite[(5.2), (5.15)--(5.19)]{GGL}. Their second extension splits on forgetting equivariance. In the current category the raising and lowering maps make both extensions nonsplit. We construct the mutation functors directly from the current relations and the geometry of fusion, without passing through shuffle bimodules.

Our spanning argument under reddening adapts the method of pointed bases of Qin \cite{Qin} and its integral quantum form in \cite[Proposition~2.5]{FL}. Fei and Liu construct the global cluster basis and identify it with Qin's common triangular basis \cite[Definition~6.1.3]{QinTri}, \cite[Theorem~2.8]{FL}. Fei proves positivity of its structure constants in the skew-symmetric case under reddening \cite[Theorem~D]{Fei}. We use his geometric multiplication theorem to relate the summands supported at the origin to the images of compactly supported cohomology that describe the simple current representations. This gives the interpretation of the structure constants in Theorem~\ref{intro:upper}.

\clearpage

\section{Current representations and the mutation theorem}\label{sec:current-data}

\subsection{Compatible pairs}
We work over $\CC$. Let $\N=\{0,1,\ldots\}$ and $\mathbb A=\ZZ[q^{\pm1}]$, where $q$ is an indeterminate. Fix integers $1\le n\le m$. The first $n$ indices are \emph{mutable} and the others are \emph{frozen}. We use column vectors and write $\pi:\ZZ^m\to\ZZ^n$ for projection onto the mutable coordinates. In either lattice $e_j$ denotes the $j$-th standard basis vector.

Let $E$ be an integral $m\times n$ matrix with skew-symmetric principal part $B=\pi E$. We write $\bcol_j=Ee_j$ for its $j$-th column. For a scalar $a$ set $[a]_+=\max(a,0)$ and apply this notation entrywise to vectors and matrices. The \emph{quiver of $B$} has vertices $1,\ldots,n$ and $P_{ij}=[B_{ij}]_+$ arrows $i\to j$. It has no loops or oriented two-cycles. We write $P=(P_{ij})$, so $B=P-P^{\tr}$. For $d,e\in\ZZ^n$ set
\[ h(d,e)=d^{\tr}Pe,\qquad \eps_j(d)=(-1)^{d_j+h(d,e_j)} . \]

Write $\Omega(x,y)=x^{\tr}\Omega y$ for an integral skew form on $\ZZ^m$. Our \emph{compatibility} condition on $E$ and $\Omega$ is
\begin{equation}\label{eq:compat}
 \Omega E=\pi^{\tr}.
\end{equation}
Thus $J=\pi\Omega$ satisfies $JE=I_n$. For $x\in\ZZ^m$ we write
\begin{equation}\label{eq:decomp}
 x=\bar x+Ed,\qquad d=Jx,\qquad \bar x=x-EJx\in\ker J .
\end{equation}
We call $d$ the \emph{charge} of $x$ and $\bar x$ its \emph{exchange degree}. The map $x\mapsto\bar x$ identifies $\ZZ^m/E\ZZ^n$ with $\ker J$. For \emph{principal coefficients} we take the following pair and write $g=\pi\bar x$.
\[ E_{\mathrm{pr}}(B)=\binom B{I_n},\qquad \Omega_{\mathrm{pr}}(B)=\begin{pmatrix}0&I_n\\-I_n&B\end{pmatrix},\quad x=(g+Bd,d),\quad \bar x=(g,0). \]

The \emph{based quantum torus} $\mathbb T_\Omega$ is free over $\mathbb A$ with basis $X^x$, $x\in\ZZ^m$, and product $X^xX^y=q^{\Omega(x,y)}X^{x+y}$. The bar involution fixes these monomials, inverts $q$ and reverses products. We order exponents by $x\le_E y$ when $y-x\in E\N^n$. This is a partial order since $E$ has a left inverse.

\subsection{Currents and fusion}
We also call a mutable vertex a \emph{color}. Let $\HH$ be the spherical cohomological Hall algebra of the quiver with zero potential \cite{KS,Fcr}. In the Hall product the first factor corresponds to the subrepresentation. We recall the polynomial description to fix the signs. For each color $i$ choose two lists of variables $X_i,Y_i$, called \emph{roots}. Write $X=(X_i)_i$, $Y=(Y_i)_i$. For polynomials $f(X),g(Y)$ alternating separately in each color, the Hall product is the sum of
\[ f(X)g(Y)\prod_{i,j}\prod_{x\in X_i,\,y\in Y_j}(x-y)^{P_{ij}} \]
over all shuffles of the two lists in each color, weighted by the signs of the permutations. The spherical subalgebra $\HH$ is generated by the unit and the elements $u_{i,k}=z^k$ on one root $z$ of color $i$, for $k\ge0$.

\begin{defn}\label{def:cm-current}
A \emph{current representation} in $\cur$ is a finite-dimensional complex vector space $M=\bigoplus_{x,s}M_{x,s}$, graded by \emph{exponent} $x\in\ZZ^m$ and \emph{internal degree} $s\in\ZZ$, with the following operators at each color $j$. Write $M_x=\bigoplus_s M_{x,s}$.
\begin{enumerate}
\item The \emph{power sums} $H_{j,r}$, $r>0$, preserve exponents and have degree $2r$. They commute with one another for all colors and indices.
\item The \emph{raising} and \emph{lowering} modes $E_{j,k}:M_x\to M_{x+\bcol_j}$ and $F_{j,k}:M_{x+\bcol_j}\to M_x$, $k\ge0$, both have degree $2k+1+x_j$. The assignments $u_{j,k}\mapsto E_{j,k}$ and $u_{j,k}\mapsto F_{j,k}$ define actions of $\HH$ and $\HH^{\mathrm{op}}$, respectively.
\end{enumerate}
For $1\le j\le n$ define the series at infinity
\begin{equation}\label{eq:cm-R}
 R_j(z)|_{M_x}=\eps_j(Jx)z^{x_j}
 \exp\left(-\sum_{l=1}^n\sum_{r\ge1}\frac{B_{jl}H_{l,r}}{rz^r}\right).
\end{equation}
We use the ordinary commutator $[A,D]=AD-DA$, write $[z^a]$ for coefficient extraction and denote the Kronecker delta by $\delta_{jl}$. We require, for $r>0$ and $a,k\ge0$,
\begin{equation}\label{eq:cm-mixed}
\begin{aligned}
 [H_{j,r},E_{l,k}]&=\delta_{jl}E_{l,k+r},&
 [H_{j,r},F_{l,k}]&=-\delta_{jl}F_{l,k+r},\\
 [F_{j,a},E_{l,k}]&=\delta_{jl}[z^{-a-k-1}]R_j(z).
\end{aligned}
\end{equation}
Morphisms preserve both gradings and commute with all the operators. The grading shift $q$ raises degree by one.
\end{defn}

For $f(z)=\sum_k f_k z^k$ write $E_j(f)=\sum_k f_k E_{j,k}$ and $F_j(f)=\sum_k f_k F_{j,k}$. We reserve $E_{j,k}$ for the raising mode and write $(\bcol_k)_j$ for the entry in position $(j,k)$ of the exchange matrix.

All operators preserve exchange degree. In the component of degree $p\in\ker J$, Definition~\ref{def:cm-current} agrees with \cite[Definition~1.1]{Fcr} for the current category $\Rep$ at \emph{weight} $g=\pi p$, with charge $d$ as in \eqref{eq:decomp}. For principal coefficients we recover $\Rep$ itself. In general distinct exchange degrees may have the same weight.

For objects $M,N$ of exchange degrees $p,p'$, we take their geometric fusion in $\Rep$ as in \cite[Theorem~1.2]{Fcr}, shift it by $q^{-\Omega(p,p')}$ and place it in component $p+p'$. We denote this product by $MN$ and extend it by direct sums. The \emph{cluster product} is
\[ M*N=NM . \]
Thus $MN$ uses the order of the frames in the geometric construction, and $M*N$ uses the order in which characters multiply in the quantum torus. The \emph{graded transpose} $M^\dagger$ has spaces $(M^\dagger)_{x,s}=(M_{x,-s})^*$ and operators $F_{j,k}^{\tr},E_{j,k}^{\tr},H_{j,r}^{\tr}$ in place of $E_{j,k},F_{j,k},H_{j,r}$, respectively.

\begin{prop}\label{prop:cm-fusion}
Fusion and the cluster product are graded, monoidal and biexact. Their common unit $\mathbf1$ is the line of exponent and degree zero on which all modes and power sums vanish. The character
\[ \ch M=\sum_{x,s}q^s\dim M_{x,s}\,X^x \]
is additive and satisfies $\ch(M*N)=(\ch M)(\ch N)$. Graded transpose induces the bar involution on characters.
\end{prop}
\begin{proof}
The shift is bilinear in the exchange degrees, so the associator and unit constraints of \cite[Theorem~1.2]{Fcr} apply. For $x=p+Ed$ and $y=p'+Ee$, the shift on the corresponding graded piece of $MN$ is
\begin{equation}\label{eq:cm-shift}
 -\Omega(p,p')+d^{\tr}Be+(\pi p')\cdot d-(\pi p)\cdot e=-\Omega(x,y)
\end{equation}
by \eqref{eq:compat}. The filtration of \cite[Theorem~1.2]{Fcr} therefore gives the character identity in cluster order. Exactness in each graded space gives additivity. Graded transpose preserves exponents and negates internal degrees, hence induces the bar involution on characters. It reverses fusion by \cite[Proposition~6.3]{Fcr}, since the additional shift also changes sign.
\end{proof}

\subsection{Mutation}
Fix a mutable index $i$ and write $b=\bcol_i$. Let $E'$ be the matrix obtained by mutation at $i$ \cite[Section~3]{BZ}, with columns $\bcol'_j$. Thus $\bcol'_i=-b$, and for $j\ne i$
\[ \bcol'_j=\bcol_j-2B_{ij}e_i+[B_{ij}]_+[b]_+-[-B_{ij}]_+[-b]_+ . \]
Write $b'=\bcol'_i$ and define an integral involution $R$ and a new form $\Omega'$ by
\begin{equation}\label{eq:linear-mutation}
 Re_i=-e_i+[b]_+,\qquad Re_j=e_j\quad(j\ne i),\qquad R^{\tr}\Omega' R=\Omega .
\end{equation}
Here the formulas for $R$ include the frozen directions. Set $B'=\pi E'$, $P'=[B']_+$ and $J'=\pi\Omega'$. Direct substitution gives
\begin{equation}\label{eq:columns}
 Rb=-b',\qquad R\bcol_j=\bcol'_j+P_{ji}b'\quad(j\ne i),\qquad \Omega'E'=\pi^{\tr}.
\end{equation}
For the last identity, pair the first two column formulas with $Re_l$ for each $1\le l\le m$, using $\Omega'$ and \eqref{eq:compat}.

The \emph{quantum coordinate change} $\mu_i$ from the skew field of fractions of $\mathbb T_\Omega$ to that of $\mathbb T_{\Omega'}$ is given by
\begin{equation}\label{eq:cm-exchange}
 X^{e_l}\longmapsto X'^{e_l}\quad(l\ne i),\qquad
 X^{e_i}\longmapsto X'^{-e_i+[b]_+}+X'^{-e_i+[-b]_+}.
\end{equation}
To obtain these formulas from \cite[Proposition~4.9]{BZ}, use the skew form $-2\Omega$ and parameter $q^{-1}$. Then $E^{\tr}(-2\Omega)=2\pi$. In the convention of \cite[(5.3)]{KKKO}, the commutation matrix is $2\Omega$ and the parameter is $q$.

A \emph{graded monoidal functor} is a strong monoidal functor $F$ equipped with a natural isomorphism $F(qM)\simeq qF(M)$. We require its tensor isomorphisms to respect the shift on either factor. A graded monoidal natural transformation respects both structures.

By \cite[Theorem~10.1]{Fcr} each simple has a least exponent, and the corresponding exponent space is one-dimensional. We \emph{normalize} the simple by placing this line in degree zero. We recall the classification in Section~\ref{sec:current-simples}. The \emph{tropical mutation} of an exponent is
\begin{equation}\label{eq:trop}
 \phi_i(x)=Rx-[-x_i]_+b'.
\end{equation}
This is the formula in the introduction, since $b'=-b$. Its inverse is the same rule in the primed seed. Indeed $x'_i=-x_i$ for $x'=\phi_i(x)$, and $R_-R x=x+x_i b$, where $R_-$ uses $[b']_+$ in place of $[b]_+$.

\begin{thm}[Mutation equivalence]\label{thm:currentmutation}
There is an exact graded monoidal equivalence
\[ \mathsf M_i:\cur\longrightarrow\curp \]
for which $\ch(\mathsf M_i M)=\mu_i(\ch M)$. It carries a normalized simple of least exponent $x$ to the normalized simple of least exponent $\phi_i(x)$.
\end{thm}

We construct the equivalence for fusion. Reversing the arguments of each tensor isomorphism gives the assertion for the cluster product. The construction occupies Sections~\ref{sec:current-simples}--\ref{sec:cm-chars}. We use presentations by framed simples to reduce mutation to a reflection in one color, then transport the remaining operators and check compatibility with fusion. The character formula completes the proof. Section~\ref{sec:cm-return} compares the functors along different paths.

\section{Framed simples and presentations}\label{sec:current-simples}

We first construct the mutation functor on ordered products of simples. To pass to all finite-dimensional objects we need two facts. Every such object is a subquotient of a finite direct sum of shifted products if we allow simple factors of infinite total dimension. Moreover, the graph of a graded linear map between subquotients is invariant precisely when the map is an intertwiner. We prove the first assertion here and use the second in Section~\ref{sec:current-descent}.

\subsection{Least exponents}

In addition to the objects of $\Rep$, we use \emph{auxiliary representations}. Each charge space is finite dimensional and the charges with nonzero spaces lie in a translate of $\N^n$. For $a,b\in\N^n$ let $L(a)$ be the \emph{sink}, the line of weight $a$, charge zero and degree zero. Let $P_b$ be the \emph{source} of weight $-b$ generated by a vector $1$ of charge and degree zero. We call this vector the \emph{vacuum}. The lowering operators and power sums annihilate it. Its defining relations for the raising algebra are $E_{j,k}1=0$ for $k\ge b_j$ \cite[Proposition~3.1]{Fcr}. We also choose a vacuum on each sink.

For $g=a-b$ the unique vacuum-preserving intertwiner
\begin{equation}\label{eq:cm-theta}
 \theta_{a,b}:P_bL(a)\longrightarrow L(a)P_b
\end{equation}
has simple image $S_g$, independent up to isomorphism of the expression $g=a-b$ \cite[Theorem~10.1]{Fcr}. In particular $P_b=S_{-b}$ and $L(a)=S_a$. Write $c_{B,g}(d)=\sum_s q^s\dim(S_g)_{d,s}$ for the graded dimension at charge $d$.

For $d\in\N^n$ let $X_{a,b}(d)$ be the moduli space of quiver representations of dimension $d$ generated by one framing line, with $b_j$ arrows from the line to $j$ and $a_j$ arrows back. We divide out by changes of bases at the mutable vertices. If nonempty, this space has complex dimension $D=h(d,d)+(a+b)\cdot d-\sum_jd_j^2$. With complex coefficients, \cite[Theorem~10.2]{Fcr} gives
\begin{equation}\label{eq:cm-compact}
 (S_g)_{d,s}\simeq
 \im\bigl(H_c^{D+s}(X_{a,b}(d))\longrightarrow H^{D+s}(X_{a,b}(d))\bigr).
\end{equation}
Here $H_c^*$ denotes cohomology with compact support and the arrow forgets the support condition. For the empty space the image is zero.

We write $K_0$ for the Grothendieck group of an abelian category. A biexact monoidal product induces multiplication on this group, and the grading shift induces the action of $q$.

We now pass from weights to exponents. For $x\in\ZZ^m$ define $S(x)$ by placing the charge space $(S_{\pi x})_d$ at exponent $x+Ed$ with its original internal grading. Set $c=Jx$. Multiply each raising mode of color $j$ by $\eps_j(c)$, leaving the lowering modes and power sums unchanged. This is charge translation by $c$ in component $\bar x$. Indeed the new weight is $\pi x-Bc$, the new charge is $d+c$, and the sign in \eqref{eq:cm-R} changes by $\eps_j(c)$.

\begin{prop}\label{prop:current-simple}
The objects $S(x)$ with $S_{\pi x}$ finite dimensional form a complete set of pairwise nonisomorphic normalized simples of $\cur$. Each is isomorphic to its graded transpose and has character
\begin{equation}\label{eq:pointed}
 Z(x)=\sum_{d\in\N^n}c_{B,\pi x}(d)X^{x+Ed},\qquad c_{B,\pi x}(0)=1 .
\end{equation}
The character embeds $K_0(\cur,*)$ into $\mathbb T_\Omega$.
\end{prop}
\begin{proof}
Apply \cite[Theorem~10.1]{Fcr} in a component $p\in\ker J$. Every simple in this component has a least charge $c$, and the corresponding charge space is one-dimensional. Translating to charge zero gives weight $\pi p+Bc$, so the least exponent $x=p+Ec$ determines the simple up to shift. The graded transpose preserves $x$ and negates the internal degree of the corresponding line. This proves the classification and the assertion about transpose. The definition of $S(x)$ gives \eqref{eq:pointed}, which we also use as a formal sum for $S(x)$ of infinite total dimension.

Finite dimensionality gives finite length. Each shift orbit of simples has exactly one normalized representative, so their classes are a basis of $K_0$ over $\mathbb A$. In a finite relation among their characters, choose an index $x$ minimal for $\le_E$. Only $Z(x)$ contributes to $X^x$, with coefficient one. Hence the scalar multiplying $Z(x)$ in the relation vanishes. Induction proves independence. Proposition~\ref{prop:cm-fusion} gives multiplicativity.
\end{proof}

\subsection{Products of frames}

A \emph{frame} with least exponent $x_h$ represents the simple $S(x_h)$, which may have infinite total dimension. We call a finite ordered product $W$ of such representations a \emph{word of frames}. The empty word is the unit. For a fixed exponent $\sum_h x_h+Ed$, there are only finitely many decompositions $d=\sum_h d_h$ with $d_h\in\N^n$, so \cite[Proposition~6.3]{Fcr} defines these products.

A \emph{presentation} of $M$ is an isomorphism $M\simeq C/A$ with $A\subseteq C\subseteq W$, where $W$ is a finite direct sum of grading shifts of words and $A,C$ are graded subspaces stable under all current operators. A morphism between presented objects is any intertwiner of the subquotients. In particular it need not be given by a map of the words.

We write $\mathcal R^{\mathrm{pres}}(E,\Omega)$ for the category of presented objects. A subobject of $C/A$ is $D/A$ for the inverse image $D$ of that subobject in $C$, and the corresponding quotient is $C/D$. Thus the category is closed under subobjects and quotients in the category of graded current representations. It is additive and hence abelian. Fusion of presentations is biexact by \cite[Proposition~6.3]{Fcr}.

At each fixed exchange degree the \emph{total charge} $\sum_j(Jx)_j$ is bounded below on the support of a presented object. Only finitely many exponents occur at each value of the total charge, which we call a \emph{level}. The simples in this category are the shifts of all $S(x)$. Indeed, in a simple representation we choose a homogeneous vector of largest internal degree at the least level in its support. All lowering modes and power sums annihilate it. The vacuum argument in the proof of \cite[Theorem~10.1]{Fcr} then shows that the vectors obtained by applying products of raising modes to this vector span the simple. Thus the exponent of the chosen vector is least.

\begin{lem}\label{lem:cm-present}
Every object of $\cur$ admits a presentation.
\end{lem}
\begin{proof}
Work in a component $p\in\ker J$. By \cite[Section~7]{Fcr} a presentation in $\Rep$ uses sources, sinks and \emph{translation lines}. A translation line of charge $c'$ has weight $-Bc'$ and degree zero. For each word in the presentation, let $c$ be the sum of the charges of its translation lines. For each factor $h$, let $\gamma_h$ be its weight if it is a source or sink and zero if it is a translation line. Then $\sum_h\gamma_h=\pi p+Bc$.

Choose lifts $x_h\in\ZZ^m$ with $\pi x_h=\gamma_h$ and $\sum_h x_h=p+Ec$. We can achieve the second equality by adjusting the frozen coordinates of one lift, inserting a unit if the word is empty. Applying $J$ gives $\sum_h Jx_h=c$. By \cite[Section~5]{Fcr} the operators on the word of frames $S(x_h)$ depend on the translations only through this sum. In particular the total raising sign is $\eps_j(c)$. The exponent of each space is also unchanged. The correction to its internal degree is constant on the word, since the translations shift degrees by constants and the additional shift $-\Omega(p,p')$ in \eqref{eq:cm-shift} depends only on the exchange degrees. Shifting each word separately gives the required presentation.
\end{proof}

\subsection{Families and restriction}

We let the frames vary in families over a polynomial ring, giving each parameter degree two. We refer to a consecutive set of factors, with its induced order, as a \emph{group of frames}. The \emph{translate} of a frame by a parameter $y$ has operators
\begin{equation}\label{eq:cm-translate}
 E_j^y(f)=E_j(f(z+y)),\quad F_j^y(f)=F_j(f(z+y)),\quad
 H_{j,r}^y=\sum_{l=0}^r\binom rl y^{r-l}H_{j,l},
\end{equation}
where $H_{j,0}$ acts at exponent $x'$ by $(Jx')_j$. The same formula translates a whole group by a common parameter. Under this translation we extend each invariant graded subspace by scalars and keep the matrix of each intertwiner unchanged. To write the series in \eqref{eq:cm-R} for several parameters, take $x'=p+Ed$ and factor $z^{x'_j}=z^{(\pi p)_j}z^{(Bd)_j}$. For a word with least exponents $x_h$ and parameters $y_h$, replace the first factor by $\prod_h(z-y_h)^{(\pi\bar x_h)_j}$ and use the full translated power sums in the exponential. In particular the vacuum of the frame at $y_h$ contributes $(Jx_h)_j y_h^r$ to $H_{j,r}$.

We recall three properties of these families from \cite[Theorems~4.2 and~6.2, Proposition~6.3]{Fcr}. A \emph{cut} divides a word into a prefix and a suffix. We call the two groups \emph{separated} once we invert all differences of parameters across the cut. The parameters within each group may coincide.
\begin{enumerate}
\item Each exponent space of the family is finite locally free over the parameter ring. Specializing all parameters to zero gives the product of the original factors. For products of the maps \eqref{eq:cm-theta}, taking the image commutes with this specialization.
\item For separated groups $M,N$, \emph{normalized restriction} $s_{M,N}$ identifies $MN$ with the tensor product of their graded spaces, with the shift $-\Omega(x,y)$ at exponents $x,y$. Power sums add, the series $R_j$ multiply and the operators take the form
\begin{equation}\label{eq:cm-split}
 \begin{aligned}
 E_j(f)&=E_j^M(f)\otimes1+E_j^N(fR_j^M),\\
 F_j(f)&=1\otimes F_j^N(f)+F_j^M(fR_j^N).
 \end{aligned}
\end{equation}
For example, in $E_j^N(fR_j^M)$ the coefficients of $R_j^M$ act on $M$, and the mode acts on $N$. We evaluate its rational argument modulo a monic polynomial annihilating the modes in $N$. All roots of this polynomial are parameters of $N$, so denominators coming from $M$ are invertible modulo it. We call these \emph{split coordinates}. Successive cuts give the same coordinates as restriction to all the groups at once.
\item Let $K\subseteq W$ and $L\subseteq Y$ be invariant graded subspaces of two words. Translate the words by independent parameters. In the concatenation $WY$ the intersection $(KY)\cap(WL)$ is a \emph{subbundle}, a locally direct summand in each exponent. In split coordinates it agrees with $K\otimes L$, with the indicated shifts, and its fiber at the origin is $KL$. Exactness gives the products of quotients and the action on morphisms.
\end{enumerate}
To apply the first assertion to our frames, write each $S(x_h)$ as a charge translate and grading shift of the image of \eqref{eq:cm-theta}. These single-frame images are constant subspaces in translated coordinates. The subbundle construction applies to their products at each fixed exponent, even when a frame has infinite total dimension.

\section{Reflection in one color}\label{sec:rankone}

We begin with the operators at the chosen vertex. After a change of signs they satisfy Clifford relations. We work over a commutative coefficient ring so that the power sums at the other vertices can later act as coefficients. Reflection replaces the series $\rho$ in the Clifford relations by its reciprocal, thus negating its leading exponent.

\subsection{The Clifford relations}

Let $K$ be a graded $\CC$-algebra that is commutative in the ordinary sense, including for pairs of odd-degree elements. Write $\pol=K[z]$ with $\deg z=2$. For $h\ge0$ let $\pol_{<h}$ consist of the polynomials of degree less than $h$ in $z$. For a Laurent series at infinity let $\res$ denote the coefficient of $z^{-1}$ and use subscripts $+$ and $-$ for its polynomial and strictly negative parts. Fix an integer $w$, the \emph{weight}, and a series with coefficients $c_j\in K$ as follows.
\[ \rho=z^w\Big(1+\sum_{j>0}c_j z^{-j}\Big),\qquad \deg c_j=2j,\qquad \nu=\rho^{-1}. \]
For any such series $\alpha$ define a map $T_\alpha:\pol\to\pol$ and a symmetric $K$-bilinear form $\kappa_\alpha$ by
\[ T_\alpha x=(\alpha x)_+,\qquad \kappa_\alpha(x,y)=\res(\alpha xy)\qquad(x,y\in\pol). \]
For each $r>0$ choose an element $C_r\in K$ of degree $2r$. We use it to adjust the power sum after reflection. Set
\begin{equation}\label{eq:cm-tau}
 \tau_r(\rho)=\res\left(z^r\frac{d\rho/dz}{\rho}\right),\qquad C'_r=C_r+\tau_r(\rho).
\end{equation}
If $\rho=A/B$ for monic polynomials $A,B$, then $\tau_r(\rho)$ is the $r$-th power sum of the roots of $A$ minus that of the roots of $B$, counted with multiplicity. We can compute these power sums in a splitting ring.

A \emph{one-color representation with series $\rho$} is a $K$-module $X$ graded by charge $k\in\ZZ$ and internal degree, with the following $K$-linear operators. The ring $K$ has charge zero. The modes $e(x),f(x)$ depend $K$-linearly on $x\in\pol$ and have charges $1,-1$, respectively. For $x=z^a$ both have internal degree $2a+1+w$. The power sums $H_r$, $r>0$, commute and have charge zero and degree $2r$. Writing $\{A,B\}=AB+BA$ for the anticommutator, we require
\begin{equation}\label{eq:cm-clifford}
\begin{aligned}
 \{e(x),e(y)\}&=\{f(x),f(y)\}=0,&
 \{f(x),e(y)\}&=\kappa_\rho(x,y)\id,\\
 [H_r,e(x)]&=e(z^r x),&
 [H_r,f(x)]&=-f(z^r x).
\end{aligned}
\end{equation}
For an ordinary one-color current with series $(-1)^k\rho$ on charge $k$, these relations hold for $e(x)=E(x)$ and $f(x)|_{X_k}=(-1)^{k-1}F(x)|_{X_k}$, as in \cite[Section~17]{Fcr}. Morphisms are $K$-linear intertwiners preserving both gradings. In applications the $c_j,C_r$ may be commuting endomorphisms. We then take $K$ to be the polynomial ring acting through them.

\subsection{The two constructions}

The correction to a power sum involves a divided difference. For $r\ge0$ define $D_r^\alpha\in\pol\otimes_K\pol$ using independent variables $x,y$ for the two factors.
\[ D_r^\alpha(x,y)=\frac{(x^r\alpha(x))_+-(y^r\alpha(y))_+}{x-y}. \]
For a one-color representation $Z$ define the $K$-linear map $Q_Z:\pol\otimes_K\pol\to\operatorname{End}_K Z$ by $Q_Z(a\otimes b)=e_Z(a)f_Z(b)$.

\emph{Nonnegative weight.} Suppose $w\ge0$ and set $L=\pol_{<w}$. Then
\begin{equation}\label{eq:orthrank}
 \pol=L\oplus T_\rho \pol,\qquad L\perp_{\kappa_\nu} T_\rho \pol,\qquad
 \kappa_\nu(T_\rho x,T_\rho y)=-\kappa_\rho(x,y).
\end{equation}
The polynomials $T_\rho z^a$ are monic of successive degrees $w+a$, giving the decomposition. For orthogonality, multiply $\nu T_\rho x=x-\nu(\rho x)_-$ by a polynomial of degree less than $w$ and take the residue. For the last identity expand both factors $T_\rho x,T_\rho y$. Each cross term subtracts $\kappa_\rho(x,y)$, and the product of the two negative parts has zero residue after multiplication by $\nu$. For $0\le a,b<w$, the entry $\kappa_\nu(z^a,z^b)$ is zero if $a+b<w-1$ and one if $a+b=w-1$. Thus the pairing on $L$ is perfect.

We call the modes with arguments in $L$ the \emph{low modes} and those with arguments in the complementary summand the \emph{high modes}. Define $U(X)=\bigwedge L\otimes_K X$. A tensor in exterior degree $j$ with second factor in charge $k$ has new charge $j-k$. Give $z^a\in L$ internal degree $2a+1-w$. For arguments in $L$, let $e'$ and $f'$ act on $\bigwedge L$ by exterior multiplication and contraction with respect to $\kappa_\nu$, respectively. Write $S$ for multiplication by $(-1)^j$ in exterior degree $j$. Define the remaining operators by
\begin{equation}\label{eq:reflectpos}
 e'(T_\rho x)=S\otimes f(x),\qquad f'(T_\rho x)=-S\otimes e(x),\qquad
 H'_r=-1\otimes H_r+Q_{U(X)}(D_r^\rho)+C_r .
\end{equation}
Here $Q_{U(X)}$ uses the new modes. We write $a_X(v)=1\otimes v$.

\emph{Negative weight.} Suppose $w<0$ and set $h=-w$, $L=\pol_{<h}$. Now the low and high modes of $X$ correspond to $\pol=L\oplus T_\nu\pol$, by \eqref{eq:orthrank} with $\rho$ and $\nu$ interchanged. At original charge $k$ define
\begin{equation}\label{eq:reflectneg}
\begin{aligned}
 U(X)&=\bigcap_{\ell\in L}\ker e(\ell),\qquad k'=-k,\\
 e'(x)&=f(T_\nu x),\qquad f'(x)=-e(T_\nu x),\\
 H'_r&=-H_r+Q_X(D_r^\nu)+C'_r .
\end{aligned}
\end{equation}
We restrict these operators to $U(X)$. Let $a_X:X\to U(X)$ be the projection along $\sum_{\ell\in L} f(\ell)X$. We verify the direct sum decomposition and invariance in the proof.

\begin{prop}\label{prop:rankreflection}
The \emph{reflection} $U$ defined by \eqref{eq:reflectpos} and \eqref{eq:reflectneg} is an exact graded equivalence from one-color representations with series $\rho$ to those with series $\nu$. On morphisms it acts by tensoring with the identity of $\bigwedge L$ for $w\ge0$ and by restriction for $w<0$. It commutes with extension of scalars. For all $w$ and $x\in\pol$,
\begin{equation}\label{eq:avac}
 e'(T_\rho x)a_X=a_X f(x).
\end{equation}
For $w\ge0$ we also have $f'(T_\rho x)a_X=-a_Xe(x)$. Over a field, if $X$ is finite dimensional then $\dim U(X)=2^w\dim X$.
\end{prop}
\begin{proof}
\emph{The mode commutators.} Assume $w\ge0$. The operator $S$ anticommutes with exterior multiplication and contraction, so low and high modes anticommute. The sign in the last identity of \eqref{eq:orthrank} cancels the minus sign in $f'(T_\rho x)$, giving the Clifford relations for the high modes. The shifted degrees agree since $T_\rho z^a$ is homogeneous of degree $2(a+w)$ in $\pol$, and the new weight is $-w$. Each term of $Q_{U(X)}(D_r^\rho)$ has degree $2r$.

The tensor $D_0^\rho$ represents the inverse of the pairing $\kappa_\nu|_L$. Indeed, contracting in $y$ with $y^a$, $0\le a<w$, gives $x^a$ by expanding $1/(y-x)$ at infinity and using $\nu(y)(\rho(y))_+=1+O(y^{-w-1})$. Polynomial division gives
\[ D_r^\rho(x,y)=x^r D_0^\rho(x,y)+\sum_{a=0}^{r-1} x^{r-1-a}T_\rho(y^a). \]
Contracting the second factor of this tensor against $\kappa_\nu$ gives multiplication by $z^r$ on $L$. On $T_\rho p$ it gives
\[ -\sum_{a=0}^{r-1}z^{r-1-a}\kappa_\rho(z^a,p)=z^r T_\rho p-T_\rho(z^r p). \]
The commutator of $Q_{U(X)}(a\otimes b)$ with $e'(v)$ is $e'(a)\kappa_\nu(b,v)$. The commutator with $f'(v)$ is $-\kappa_\nu(a,v)f'(b)$. Symmetry of $D_r^\rho$ now gives both desired commutators after adding the contribution of $-1\otimes H_r$.

\emph{Commutation of the power sums.} Let $\Delta_r$ act on $\pol$ by zero on $L$ and by $T_\rho p\mapsto T_\rho(z^r p)$ on $T_\rho\pol$. The $\Delta_r$ commute and are self-adjoint for $\kappa_\nu$ by \eqref{eq:orthrank}. Commuting $-1\otimes H_r$ past $e'(v)$ gives $e'(\Delta_r v)$, and commuting it past $f'(v)$ gives $-f'(\Delta_r v)$. Thus its commutator with $Q_{U(X)}(D)$ is $Q_{U(X)}\big((\Delta_r\otimes1-1\otimes\Delta_r)D\big)$.

For brevity write $Q=Q_{U(X)}$. Directly from \eqref{eq:cm-clifford},
\[ [Q(a\otimes b),Q(c\otimes d)]=Q\big(\kappa_\nu(b,c)a\otimes d-\kappa_\nu(d,a)c\otimes b\big). \]
Sending $a\otimes b$ to the operator $p\mapsto a\kappa_\nu(b,p)$ takes these two tensor expressions to commutators of operators on $\pol$. Under this map $D_r^\rho$ acts as $z^r-\Delta_r$ by the preceding calculation. Since the $\Delta_r$ commute, $[H'_r,H'_s]$ equals $Q(D)$ for a tensor $D$ whose associated operator is $[z^r,z^s]=0$.

The tensor-to-operator map need not be injective over $K$. We therefore check the finite tensor identity first over the fraction field of $\CC[c_1,c_2,\ldots]$ with independent indeterminates $c_j$. The coefficients of $\nu$ after its leading term are algebraically independent by triangular inversion. Pairing any nonzero polynomial with a sufficiently high monomial uses independent coefficients beyond the finitely many occurring in that polynomial. Thus $\kappa_\nu$ has zero radical and the map is injective on finite tensors. The tensor in the commutator vanishes over this field. Its entries are polynomials in finitely many $c_j$, since the projections in \eqref{eq:orthrank} require only subtraction of multiples of the monic polynomials $T_\rho z^a$. Specialization now proves the identity over $K$, even when the form is degenerate.

\emph{An inverse in nonnegative weight.} Let $Y$ have series $\nu$. Take the common kernel $V$ of $f_Y(L)$. The Clifford algebra generated by the low modes is isomorphic to $\operatorname{End}_K(\bigwedge L)$. Indeed, exterior multiplication and contraction for dual bases generate the matrix units in the exterior basis. The Clifford relations give a spanning set of $2^{2w}$ ordered monomials. Their images span a free matrix algebra of this rank, so they are a basis. Consequently $Y\simeq\bigwedge L\otimes V$ over $K$, naturally in $Y$, with the charges of $V$ negated to recover the old convention.

On $V$ recover $f(x),e(x)$ by $e_Y(T_\rho x),-f_Y(T_\rho x)$, and use $-H^Y_r+Q_Y(D_r^\rho)+C_r$ for the old power sum. The high modes preserve $V$ by orthogonality. Commuting the recovered power sum with $e_Y(v)$ and $f_Y(v)$ gives $-e_Y(\Delta_r v)$ and $f_Y(\Delta_r v)$, respectively, so it commutes with the low operators and gives the required shifts on the recovered modes. Its commutator with another recovered power sum equals $Q_Y(D)$ for a polynomial tensor $D$ whose associated operator is $[-\Delta_r,-\Delta_s]=0$. The same argument with independent coefficients proves its vanishing. This gives an inverse, since the low matrix units and the action of the high operators on the common kernel recover the entire representation.

\emph{Negative weight.} Apply the inverse construction with series $\nu$ and correction $C'_r$. Here $\tau_r(\nu)=-\tau_r(\rho)$, so applying the correction rule twice restores $C_r$. In $\bigwedge L$ the common kernel of the low raising operators is the top exterior power $\bigwedge^h L$. Its complement is the sum of the images of the low contractions, so the projection $a_X$ is defined over $K$. The high operators preserve this decomposition, as do the corrected power sums.

Exterior multiplication by $1\wedge z\wedge\cdots\wedge z^{h-1}$ identifies $\bigwedge^0 L$ with $\bigwedge^h L$. It adds charge $h$ and degree $\sum_{a=0}^{h-1}(2a+1-h)=0$. On the top exterior power the two high modes in \eqref{eq:reflectneg} therefore differ from the corresponding inverse operators in exterior degree zero by the common sign $(-1)^{h+1}$. Multiplying vectors of charge $k'$ by $(-1)^{(h+1)k'}$ implements this sign change. Taking $k'=-k$ on the top exterior power also shifts the charge in the inverse construction by $-h$. Translating the charge with $e,f$ fixed preserves \eqref{eq:cm-clifford}. This proves the equivalence in the negative case.

The matrix units for the low modes commute with base change. In particular the common kernels used here are images of split idempotents. This proves exactness, the base change assertion and the dimension formula. For $w<0$, $T_\nu T_\rho x-x\in L$, the high modes commute with the projection and $a_X f(L)=0$. Hence $e'(T_\rho x)a_X=a_X f(T_\nu T_\rho x)=a_X f(x)$, proving \eqref{eq:avac}. For $w\ge0$ the two assertions follow from \eqref{eq:reflectpos}.
\end{proof}

\section{Reflection of a word in one color}\label{sec:cm-rankwords}

We now compare reflection of an ordered product with the product of the reflected factors. We work over the polynomial ring in the parameters so that the comparison remains an isomorphism after specialization. We will use the signs on the two extremal charge spaces to prove monoidality and compare paths.

\subsection{Exterior coordinates}

A \emph{letter} is a one-color representation specified by a pair of monic polynomials, a least charge, a degree and scalar power sums. Let $W$ be an ordered list of $N$ letters, numbered $1,\ldots,N$. At position $a$ choose monic polynomials $A_a,B_a$ in $z$ of degrees $p_a,s_a$ with $p_as_a=0$. We work over the polynomial ring $K$ in the roots of these polynomials and assign degree two to each root. We also allow additional graded scalar parameters. A \emph{source} has $A_a=1$, a \emph{sink} has $B_a=1$, and a letter with both polynomials equal to one has weight zero. Set
\[ \rho_a=A_a/B_a,\quad w_a=p_a-s_a,\quad \rho=\prod_a\rho_a,\quad p=\sum_a p_a,\quad s=\sum_a s_a,\quad w=p-s . \]
The letter at $a$ has series $\rho_a$ and least charge $m_a$. Its space is the exterior algebra on $\pol_{<s_a}$. We call the empty wedge its \emph{bottom vector}. On a source the mode $e(x)$ acts by wedging with the remainder of $x$ modulo $B_a$, and $f(x)$ by contraction for $\kappa_{\rho_a}$. We obtain the \emph{top vector} by applying $e(1)e(z)\cdots e(z^{s_a-1})$ to the bottom vector. On a sink both modes vanish and the two vectors coincide. We choose the degree of the bottom vector and the scalar by which each $H_r$ acts on it. This scalar must be homogeneous of degree $2r$. These choices determine the remaining degrees and power sums by \eqref{eq:cm-clifford}.

A source with polynomial $B_a$ is a product of $s_a$ sources of size one at the roots of $B_a$, up to the specified choices of charge, degree and scalar power sums. Indeed, in the presentation by raising operators of \cite[Corollary~4.3]{Fcr}, the successive shifts multiply the polynomial argument by the linear factors of $B_a$. This gives the exterior algebra on $\pol/B_a\pol$. Successive monic divisions give the basis $1,z,\ldots,z^{s_a-1}$ up to a unitriangular change of basis. A sink is the product of the corresponding lines. Multiplication by a line of weight zero adjusts the least charge. Adding scalars to the power sums preserves the one-color relations.

We also write $W$ for the product of the letters in their given order. Its least charge is $m_W=\sum_a m_a$. Let $h_{0,r}$ be the sum of the eigenvalues of $H_r$ on their bottom vectors. On a product of two letters the degree correction at charges $k,l$ is $w_2 k-w_1 l$, by \cite[Theorem~1.2]{Fcr}. For a word we sum over all ordered pairs of positions $a<c$. We allow an extra constant shift of the whole word. For separated groups $X,Y$ with series $\rho_X,\rho_Y$, formula \eqref{eq:cm-split} gives
\begin{equation}\label{eq:rank-split}
\begin{aligned}
 e(x)&=e_X(x)\otimes1+K_X\otimes e_Y(\rho_X x),\\
 f(x)&=f_X(\rho_Y x)\otimes1+K_X\otimes f_Y(x),
\end{aligned}
\end{equation}
where $K_X$ acts by $(-1)^k$ on charge $k$. In the first summand of the lowering formula, the sign $(-1)^l$ in the series of $Y$ combines with the sign $(-1)^{k+l-1}$ on the total charge to give $(-1)^{k-1}$.

For arbitrary parameters we use the basis obtained by successively removing the first letter \cite[Sections~3--5]{Fcr}. It identifies the underlying space of $W$ with $\bigwedge V$, where $V=\bigoplus_{a=1}^N\pol_{<s_a}$. We order the summands by position and use increasing powers of $z$ within each. Let $o_1$ be the bottom vector of the first letter. To each basis vector of the remaining word we apply the insertion map given in split coordinates by $v\mapsto o_1\otimes v$. We then apply all products $e(z^{j_1})\cdots e(z^{j_l})$ with $0\le j_1<\cdots<j_l<s_1$, including the empty product. The bottom vector $o_W$ of the word is the empty wedge and its top vector $t_W$ is the volume vector. They have charges $m_W$ and $m_W+s$, respectively. In split coordinates they are the tensor products of the bottom vectors and of the top vectors of the letters, since each extremal charge has a unique distribution among the factors.

\begin{lem}\label{lem:cm-wedge}
Set $\sigma_a=(-1)^{\sum_{c<a}m_c}$. The operator $e(x)$ is exterior multiplication by a vector $\mathcal E_W(x)$ computed from left to right, starting with the polynomial $x$. At a sink multiply by $A_a$. At a source divide by $B_a$, use $\sigma_a$ times the remainder as the $a$-th component and continue with the quotient. The operator $f(x)$ is contraction with the functional $\mathcal F_W(x)$ given on the $a$-th summand by
\begin{equation}\label{eq:rank-contraction}
 \mathcal F_W(x)(v)=\sigma_a\res\left(\frac{v x}{B_a}\prod_{c>a}\rho_c\right).
\end{equation}
The eigenvalue of $H_r$ on $t_W$ is $h_{0,r}+S_r$, where $S_r$ is the $r$-th power sum of all roots of the $B_a$.
\end{lem}
\begin{proof}
Let $Y$ be the word following the first letter and let $\iota$ insert the bottom vector of that letter. Including the charge sign, the relation in \cite[Section~3]{Fcr} is
\[ e(B_1 x)\iota=(-1)^{m_1}\iota e_Y(A_1 x). \]
Divide the polynomial argument by $B_1$ and use this identity on the multiple of $B_1$. This gives the asserted formula for $e(x)o_W$. Anticommuting with the modes $e(z^j)$ for $j<s_1$ gives exterior multiplication on every wedge. We also have $f(x)\iota=(-1)^{m_1}\iota f_Y(x)$, by \eqref{eq:rank-split} and polynomial continuation. Anticommuting $f(x)$ with $e(v)$ for $v\in\pol_{<s_1}$ gives the scalar $\kappa_\rho(x,v)$, proving \eqref{eq:rank-contraction} by induction.

For a single source, the commutator of $H_r$ with the raising modes shows that the eigenvalue on the top vector minus the eigenvalue on the bottom vector equals the trace of multiplication by $z^r$ on $\pol/B_a\pol$. This trace is the $r$-th power sum of the roots of $B_a$. Additivity in split coordinates and polynomiality give the formula for $W$.
\end{proof}

\subsection{Two determinants}

For monic polynomials $B,A$ we use the \emph{resultant} $\operatorname{Res}(B,A)$, the determinant of multiplication by $A$ modulo $B$. It is the product of $A$ evaluated at the roots of $B$. Indeed this holds for distinct roots by evaluation and hence for all roots by polynomiality. Exchanging the two polynomials contributes the sign $(-1)^{\deg A\deg B}$.

\begin{lem}\label{lem:cm-resultants}
Restrict $\mathcal E_W,\mathcal F_W$ to $\pol_{<s}$, using the monomial basis and the ordered bases of $V,V^*$. Their determinants are
\begin{align*}
 \det\mathcal E_W
  &=\prod_a\sigma_a^{s_a}\prod_{a<c}\operatorname{Res}(B_c,A_a),\\
 \det\mathcal F_W
  &=(-1)^{\binom s2}\prod_a\sigma_a^{s_a}
                \prod_{a<c}\operatorname{Res}(B_a,A_c).
\end{align*}
In particular the raising vectors span $V$ and the contractions span $V^*=\operatorname{Hom}_K(V,K)$ over the fraction field for independent roots.
\end{lem}
\begin{proof}
First omit the signs $\sigma_a$. At each stage in the calculation of the raising vector only the class modulo the product of the remaining source polynomials matters. Division by the next $B_a$ identifies this space with the direct sum of the spaces of remainders and quotients, in that order. Its determinant is one since the inverse uses the columns $1,\ldots,z^{s_a-1},B_a,z B_a,\ldots$, of successive degrees with leading coefficients one. Multiplication at a sink has determinant $\prod_{c>a}\operatorname{Res}(B_c,A_a)$. This proves the first formula.

To compute the second determinant, start with $q_N=x$ and work from right to left. Write $q_a=B_a q_{a-1}+r_a$ at a source, with $\deg_z r_a<s_a$, and set $q_{a-1}=A_a q_a$ at a sink. Identify the dual of a source summand by the perfect pairing $(v,r)\mapsto\res(vr/B_a)$. In these coordinates the unsigned functional \eqref{eq:rank-contraction} is represented modulo $B_a$ by
\begin{equation}\label{eq:rank-backward}
 r_a+\sum_{\substack{c>a\\s_c>0}}
            \left(\frac{r_c}{B_c}\prod_{a<j<c}\rho_j\right)_+ .
\end{equation}
Indeed, expanding $x\prod_{c>a}\rho_c$ by the reverse recursion gives $q_a$ plus the indicated fractions. Their negative parts have zero residue after multiplication by $v/B_a$. The change from the $r_a$ to \eqref{eq:rank-backward} is unitriangular.

The reverse division calculation contributes the resultants in the second formula. Restoring the original order of the summands contributes $(-1)^{\sum_{a<c}s_as_c}$, and the residue pairings contribute $(-1)^{\sum_a\binom{s_a}{2}}$ from their antidiagonals. The product is $(-1)^{\binom s2}$. Restoring the signs on the individual summands gives both formulas.
\end{proof}

\subsection{The word isomorphism}

For the reflection of $W$, take corrections $C_r$ as in Section~\ref{sec:rankone}. Let $W'$ be the word obtained by exchanging $A_a,B_a$ in each letter, replacing $m_a$ by $m'_a=-m_a-s_a$ and leaving the degree of each bottom vector unchanged. Choose the eigenvalues of $H'_r$ on the new bottom vectors so that their sum is $C_r-h_{0,r}-S_r$. Only this sum affects the action on the word. Use the same extra grading shift for both words. We write $a_W:W\to U(W)$ for the inclusion or projection of Section~\ref{sec:rankone}.

\begin{prop}\label{prop:rankword}
There is an isomorphism of one-color representations over the polynomial ring
\[ A_W:U(W)\longrightarrow W',\qquad A_W a_W(t_W)=o_{W'} , \]
which commutes with specialization of the roots. Set $\xi_W=(1\wedge z\wedge\cdots\wedge z^{w-1})\otimes o_W$ for $w\ge0$, taking the empty wedge when $w=0$. For $w<0$ set $\xi_W=e(1)\cdots e(z^{-w-1})o_W$. Then
\begin{equation}\label{eq:rankextreme}
 A_W(\xi_W)=(-1)^{\sum_{a<c}m_a(s_c+p_c)}\,t_{W'} .
\end{equation}
\end{prop}
\begin{proof}
\emph{Construction for $w\ge0$.} The bottom vector $1\otimes t_W$ of $U(W)$ has charge $-m_W-s$. By \eqref{eq:reflectpos} the power sums act on it by the prescribed scalars, since every new contraction annihilates it. Its degree agrees with that of $o_{W'}$. Indeed, the top and bottom vectors of each letter have the same degree. Replacing $(w_a,m_a+s_a)$ by $(-w_a,-m_a-s_a)$ for every letter also preserves the contribution of each pair to the grading shift.

Taking $1\otimes t_W$ as the empty wedge identifies $U(W)$ with the exterior algebra on $L\oplus V^*$. A vector in $L$ acts by wedging on the first factor and a functional in $V^*$ acts by signed contraction on the second, with sign $S$ as in \eqref{eq:reflectpos}. Thus we need a linear change of generators $D:L\oplus V^*\to V'$, where $V'=\bigoplus_a\pol_{<p_a}$ is the space of exterior generators of $W'$, satisfying
\begin{equation}\label{eq:rank-generators}
 D(\ell,\mathcal F_W(x))=\mathcal E_{W'}(\ell+T_\rho x).
\end{equation}

We construct $D$ on an arbitrary pair $(\ell,\psi)\in L\oplus V^*$. Remove the signs $\sigma_a$ from the components of $\psi$, use the inverse residue pairings and invert the unitriangular transformation \eqref{eq:rank-backward} to obtain remainders $r_a$. Let $\Gamma_a=\prod_{c<a}\rho_c$ and start the recursion with
\[ u_0=\ell+\sum_{a:\,s_a>0}(\Gamma_a r_a/B_a)_+ . \]
At an old source set $u_a=B_a u_{a-1}-r_a$. At an old sink divide $u_{a-1}=A_a u_a+r'_a$, and record $\sigma'_a r'_a$ in the new source summand, with $\sigma'_a=(-1)^{\sum_{c<a}m'_c}$. These operations are polynomial in the coefficients. For the functional $\mathcal F_W(x)$, let $q_a$ be as in the proof of Lemma~\ref{lem:cm-resultants}. Then
\[ \rho x=q_0+\sum_{a:\,s_a>0}\Gamma_a r_a/B_a , \]
so $u_0+q_0=\ell+T_\rho x$. The recursion passes $u_a+q_a$ to the next letter exactly as in the primed raising rule. This proves \eqref{eq:rank-generators}.

\emph{Invertibility and the sign in \eqref{eq:rankextreme}.} The polynomials $1,z,\ldots,z^{w-1},T_\rho(1),\ldots,T_\rho(z^{s-1})$ are monic of successive degrees $0,\ldots,p-1$, with empty portions omitted. By \eqref{eq:rank-generators} and Lemma~\ref{lem:cm-resultants}, over the fraction field
\begin{align*}
 \det D
    &=\frac{\det\mathcal E_{W'}}{\det\mathcal F_W}\\
    &=(-1)^{\binom{s}{2}+
          \sum_{a<c}(s_a p_c+m_a s_c+m'_a p_c)}
      =(-1)^{\binom{s}{2}+\sum_{a<c}m_a(s_c+p_c)} .
\end{align*}
Here the paired resultants have opposite orders, and $m'_a=-m_a-s_a$. Since $D$ is polynomial with unit determinant, it is invertible at every specialization.

The map $\bigwedge D$ intertwines the raising modes. For independent roots these modes generate the word from its bottom vector over the fraction field by Lemma~\ref{lem:cm-resultants}. The bottom vectors have the same bidegree and the same power-sum eigenvalues, and all contractions annihilate them. Thus \eqref{eq:cm-clifford} gives compatibility with contractions, power sums and both gradings. The identities hold polynomially, including at coincident roots. Applying the contractions in the ordered dual basis of $V^*$ to the volume vector $t_W$ contributes $(-1)^{\binom{s}{2}}$, since the rightmost contraction acts first. This cancels the first sign in $\det D$ and proves \eqref{eq:rankextreme}.

\emph{Reduction for $w<0$.} Set $h=-w$ and $L=\pol_{<h}$. Reflect $W'$ by the nonnegative construction with correction $C'_r$. This gives $W''$ with the original polynomials, charges $m''_a=m_a-w_a$ and the original eigenvalues $h_{0,r}$ of the power sums on the bottom vector, by \eqref{eq:cm-tau}. Moving from $W$ to $W''$ translates the charge by $h$. It preserves the grading shift, since the changes for each pair sum to $-w_c w_a+w_a w_c=0$. By Lemma~\ref{lem:cm-wedge} the identification preserves the bottom vector and multiplies the top vector by $(-1)^{\sum_{a<c}w_a s_c}$, since each sign $\sigma_c$ changes by the factor $(-1)^{\sum_{a<c}w_a}$.

Under $A_{W'}^{-1}$ the bottom vector $o_{W''}$ corresponds to $1\otimes t_{W'}$. The top vector $t_{W''}$ corresponds to the volume vector of $\bigwedge^h L$ tensored with $o_{W'}$, with the sign in \eqref{eq:rankextreme} for $W'$. Thus $a_W(t_W)=t_W$ corresponds to that volume vector tensored with $o_{W'}$ up to the two signs just computed, and $\xi_W$ corresponds to the volume vector tensored with $t_{W'}$ with coefficient one. On the summand $\bigwedge^h L\otimes W'$ we use the inverse construction in Proposition~\ref{prop:rankreflection}. The translation by $h$ cancels the charge shift there, and the parity change contributes $(-1)^{(h+1)p}$ between the two extreme charges. Normalizing the map to send $t_W$ to $o_{W'}$ gives the sign exponent
\[ \sum_{a<c}\big(w_a s_c+m'_a(s_c+p_c)\big)+(h+1)p \equiv\sum_{a<c}m_a(s_c+p_c)\pmod2 , \]
since $(h+1)p\equiv sp\pmod2$ and $s_a p_a=0$. This proves the negative case over the polynomial ring as well.
\end{proof}

\section{Naturality of the one-color comparison}\label{sec:current-natural}

An invariant subspace of a specialized word need not extend to a subbundle over the original parameter space. To compare the products of this subspace with a single letter, we vary only the parameter of the added letter. We then deduce naturality for the product of two separated groups, allowing the parameters within either group to coincide.

\subsection{Coefficient spaces and one-sided products}

Let $W$ be a word over a polynomial ring $S$ in the parameters of its letters. A \emph{coefficient space} is a finite-dimensional graded $S$-module $D$ on which the roots act by commuting operators of degree two. These operators are nilpotent. The specialization of $W$ to $D$ is $W\otimes_S D$. We can translate a whole group by adding the same scalar parameter to all its roots.

We allow finite direct sums of shifts and subquotients of these specializations. On a group $X$ we keep track of the coefficients of $\rho_X$ and the corrections $C^X_r$ of Section~\ref{sec:rankone} as commuting operators. On a product the series multiply and the corrections add. We choose the eigenvalues of the power sums on the bottom vector of each reflected letter as in Proposition~\ref{prop:rankword}.

An intertwiner preserves the two gradings and commutes with the modes, the power sums, the coefficients of $\rho_X$ and the operators $C^X_r$. Invariant graded subspaces are stable under all these operators. We do not require an intertwiner to commute with the individual roots of a presentation. For example, in Section~\ref{sec:current-slices} the coefficients of a series are functions of power sums at several other vertices.

Let $T$ be a letter with polynomials $A,B$, least charge $m$ and $s=\deg_z B$. In the basis of Section~\ref{sec:cm-rankwords} the left product $TX$ has space $\bigwedge\pol_{<s}\otimes X$. Insertion of the bottom vector gives a map $\iota:X\to TX$. For the ordinary modes $E,F$ before the sign change in Section~\ref{sec:rankone}, we have
\begin{equation}\label{eq:cm-first}
 E(Bx)\iota=(-1)^m\iota E_X(Ax),\qquad F(x)\iota=\iota F_X(x).
\end{equation}
On the image of $\iota$, each power sum of $T$ contributes its eigenvalue on the bottom vector. Division by the monic polynomial $B$, the first relation and anticommutation determine the raising modes. The second relation and the commutators then determine the lowering modes on the whole space. Thus in the wedge basis the product of $T$ with a map on $X$ acts by a copy of the map on each summand. For an invariant $K\subseteq X$ the product $TK$ is the direct sum of the corresponding copies of $K$. This construction is exact and descends to subquotients.

For the right product $XT$ we transpose the left product on the reversed factors. The projection $\varpi:XT\to X$ onto the summand corresponding to the bottom vector of $T$ satisfies
\begin{equation}\label{eq:cm-last}
 \varpi F(Bx)=(-1)^m F_X(Ax)\varpi,\qquad
 \varpi E(x)=E_X(x)\varpi .
\end{equation}
These rules agree with \cite[Proposition~5.1 and Lemma~6.1]{Fcr} on words. Transposition includes the coefficient action. Indeed for a finite free word $W$ over $S$ and a coefficient space $D$ we have
\[ (W\otimes_S D)^*\simeq \operatorname{Hom}_S(W,S)\otimes_S D^* \]
where stars denote graded duals over $\CC$. The reversal pairing identifies $\operatorname{Hom}_S(W,S)$ with the product of the graded transposes of the letters in reverse order. The right product is therefore exact and acts on maps by copies of the given map in the dual bases. The monic remainder bases and their duals commute with specialization of the added letter.

\subsection{Four elementary identities}

For a word $X$ let $X'$ be the word of reflected letters. Recall the map $a_X:X\to U(X)$ of Section~\ref{sec:rankone} and the isomorphism $A_X:U(X)\to X'$ of Proposition~\ref{prop:rankword}. Their composite $b_X=A_Xa_X$ satisfies, by \eqref{eq:avac},
\begin{equation}\label{eq:universal-b}
 b_X f_X(x)=e_{X'}(T_{\rho_X}x)b_X .
\end{equation}
The image of $a_X$ generates $U(X)$ under the raising modes. For nonnegative weight the low modes generate the exterior factor, and for negative weight $a_X$ is surjective. The same holds on subquotients. Thus for an intertwiner $\lambda:X\to Z$ the identity $\lambda' b_X=b_Z\lambda$ determines the reflected intertwiner $\lambda'=A_Z U(\lambda) A_X^{-1}$.

\begin{lem}\label{lem:one-letter-natural}
Let $K$ be an invariant graded subspace of a word $X$ and let $T$ be a letter. Then
\[ A_{TX}U(TK)=T'\bigl(A_XU(K)\bigr),\qquad A_{XT}U(KT)=\bigl(A_XU(K)\bigr)T'. \]
The induced isomorphisms commute with the left and right products of intertwiners. These assertions hold for all specializations of the roots.
\end{lem}
\begin{proof}
We first give formulas for $b_{XT}$ and $b_{TX}$ in split coordinates over the fraction field of the independent roots. Let $P,L$ be the elementary source and sink at parameter $t$, both with least charge zero. Write $h=z-t$, so their series are $1/h,h$, respectively. The source $P$ has bottom vector $o$ and top vector $a=e_P(1)o$. Reflection sends $L$ to a source of least charge zero and $P$ to a sink of least charge $-1$. We suppress one-dimensional factors and use $o,a$ also for the two vectors of $L'$.

Abbreviate $D=\rho_X$ and $b=b_X$ for the four calculations. Write $K_X$ for the parity operator $(-1)^k$ on charge $k$ and $e'$ for the raising modes on the full reflected product.

By Lemma~\ref{lem:cm-resultants} the lowering modes generate $X$ from its top vector over this field. We may restrict their arguments to multiples of $h$ because $h$ is a unit at the roots of $X$. For $x\in\pol$ let $c=\res(Dx)$. Then
\[ T_D(hx)=hT_Dx+c,\qquad \{e_X(1/h),f_X(hx)\}=c\id . \]
For the second identity, choose a polynomial representative $r$ of $1/h$ modulo a monic annihilator for the modes of $X$ divisible by all denominator factors of $D$ with their multiplicities. Then $(hr-1)Dx$ is a polynomial, so $\res(rDhx)=\res(Dx)$.

\emph{A sink on the right.} We have
\begin{equation}\label{eq:cm-rightsink}
 b_{XL}(v)= b(v)\otimes o+D(t)^{-1}K_{X'} b(e_X(1/h)v)\otimes a .
\end{equation}
The formula sends $t_X$ to $o_{X'}\otimes o$. In \eqref{eq:universal-b} for $XL$, lowering by $x$ is $f_X(hx)$. On the reflected side the raising argument is $T_D(hx)$, whose value at $t$ is $c$. The second term of \eqref{eq:rank-split} thus contributes $D(t)^{-1}K_{X'}c$ on the bottom vector of the last factor. The identity $\{e_X(1/h),f_X(hx)\}=c\id$ gives exactly this term on the left. The remaining terms agree by \eqref{eq:universal-b} for $X$ and anticommutation of $K_{X'}$ with the raising modes. Since the lowering modes generate $X$ from $t_X$, this proves \eqref{eq:cm-rightsink}.

\emph{A sink on the left.} With $j(v)=o\otimes b(v)$, we have
\[ b_{LX}(v)=j(v)+e'(1)j(e_X(1)v). \]
In $T_{hD}x=hT_Dx+c$ the first term gives $e'(hT_Dx)j(v)=j(f_X(x)v)$ by \eqref{eq:rank-split} and \eqref{eq:universal-b}. The scalar term agrees with $\{e_X(1),f_X(x)\}$. Anticommuting the two raising modes gives the recursion for the second summand. The formula has the required normalization because $e_X(1)$ kills $t_X$.

\emph{A source on the right.} The formulas are
\begin{align*}
 b_{XP}(v\otimes a)&=b(v),\\
 b_{XP}(K_Xv\otimes o)&=e'(T_{D/h}1)b(v)-b(f_X(1/h)v).
\end{align*}
Acting by $f_{XP}(hx)$ on $v\otimes a$ gives $f_X(x)v\otimes a$. The corresponding reflected raising mode is $e'(T_D x)$. Since the lowering modes generate $X$ from $t_X$, this proves the first identity. Acting instead by $f_{XP}(1)$ gives the second.

\emph{A source on the left.} For $d(v)=b_{PX}(a\otimes v)$ we have
\begin{align*}
 d(v)&=b(v)-e_{X'}(1)b(e_X(1/h)v),\\
 D(t)b_{PX}(o\otimes v)&=e'(T_{D/h}1)d(v)+d(f_X(1)v).
\end{align*}
Indeed, $f_{PX}(hx)$ acts on $a\otimes v$ by $-a\otimes f_X(hx)v$. The reflected raising modes are $-e_{X'}(h\,\cdot\,)$, since the first reflected letter has charge $-1$. Thus we need $d(f_X(hx)v)=e_{X'}(hT_Dx)d(v)$. Substituting the proposed expression and using $T_D(hx)-c=hT_Dx$ gives this identity by the same anticommutator as for \eqref{eq:cm-rightsink}. Since $d(t_X)=o_{X'}$, this proves the first formula. Applying $f_{PX}(1)$ gives the second.

\emph{Naturality and specialization.} The only denominators in the four formulas are products of differences between $t$ and roots of $X$. The identities therefore hold over that localization of the polynomial ring. We may now specialize within $X$, in particular to any finite coefficient space. At this point it matters that a subspace need not be stable under the individual roots. For a finite coefficient space the modes vanish on $z^N\pol$ for $N$ large, by the grading. Thus in $e_X(1/h)$ and $f_X(1/h)$ we can use the scalar remainder
\[ -\sum_{j=0}^{N-1}z^j t^{-j-1}\equiv (z-t)^{-1}\pmod{z^N}. \]
For two words we take one such $N$ for both. For a simultaneous translate by $y$, replace $z,t$ here by $z-y,t-y$. These evaluations therefore preserve invariant subspaces and commute with intertwiners. The same holds for $D(t)$ and its inverse by expanding at infinity, since the coefficients of $D$ are intertwined. Equality of these expansions implies equality of the rational operators.

For $\lambda:X\to Z$, substituting $\lambda'b_X=b_Z\lambda$ in the four formulas proves commutativity on the image of $a_{TX}$ or $a_{XT}$. This suffices by generation. For an invariant $K\subseteq X$ the formulas send $a_{TX}(TK)$ into $T'A_XU(K)$ under $A_{TX}$, and give the analogous inclusion on the right. Generation extends each inclusion to the entire reflection. The dimensions agree by Proposition~\ref{prop:rankreflection}. Indeed the factor $2^w$ in the dimension formula is multiplicative under addition of weights.

To treat coincident parameters keep $X,Z,K,\lambda$ fixed and vary $t$. In the bases for the left and right products both composites in the naturality square are polynomial in $t$. For an invariant subspace the composite with the projection to the quotient by the proposed image is polynomial too, since the inclusion is a direct sum of copies of a fixed inclusion. Vanishing after localization implies vanishing over the polynomial ring. The dimension argument gives equality on every fiber. Both submodules are direct summands, so the restrictions agree over the ring as well. We may therefore substitute a nilpotent endomorphism of the new coefficient space for $t$.

For a line of charge $m$ and weight zero on the right, we recover $b_X$ after suppressing the one-dimensional factors. On the left both the signed lowering modes and the reflected raising modes acquire the factor $(-1)^m$. The same conclusion therefore follows from \eqref{eq:universal-b} and the normalization $b_X(t_X)=o_{X'}$. Scalar power sums change only the prescribed eigenvalues on the bottom vectors.

For a larger letter $T$, take one elementary letter of charge zero per root, followed by a line of weight zero and charge $m$. Choose the degree and power-sum eigenvalues on the line so that the bottom vectors of the product and of $T$ agree in degree and eigenvalues. The least charges of the reflected letters sum to $-m-s$, and the grading shifts on the original top vector and the reflected bottom vector agree as in Proposition~\ref{prop:rankword}. In either word the nontrivial exterior factors in this group come from sources of charge zero. Successive monic divisions thus preserve the top and bottom vectors. For independent roots the iterated comparison agrees with the comparison for $T$, by the normalization on the top vector and generation by the lowering modes over the fraction field. Polynomiality gives the same result after specialization.
\end{proof}

\begin{cor}\label{cor:rank-natural}
The one-sided comparisons hold for subquotients of sums of words and for all their intertwiners. For two separated groups the comparison for the concatenated word respects tensor products of intertwiners and of invariant subspaces in split coordinates.
\end{cor}
\begin{proof}
By Lemma~\ref{lem:one-letter-natural} the comparison respects both subspaces in a presentation. For a map on a quotient, take the inverse image of its graph in the direct sum of the presenting subspaces. This inverse image is invariant. Exactness of the one-sided rules and of $U$ identifies the induced map after passage to the quotient with the map given by the reflected graph. In particular we need no lift of the map to the words.

Iterate on either side. For several letters with a common coefficient module, first adjoin them over the polynomial ring in their parameters and then tensor with the module. All one-sided inclusions and their quotients are direct sums in the indicated bases. At a separated cut these rules are ordinary tensor operations by \eqref{eq:rank-split}. There the intersection of the two tensor subspaces is the tensor product of the two subspaces. Exactness then gives the assertion for two subquotients and their maps. When the parameters of the two groups coincide in the full current category we will use the subbundles of Section~\ref{sec:current-simples}.
\end{proof}

\section{Slices and the other colors}\label{sec:current-slices}

We return to the full current category. We decompose each representation into slices indexed by the cosets of the lattice generated by the mutation column. The operators at $i$ act on each slice separately, while the other colors give maps between slices. We describe these maps and use them to characterize morphisms and subobjects of current representations.

\subsection{One-color slices}

Fix the mutation vertex $i$ and recall $b=Ee_i$, $b'=E'e_i=-b$. We call a color $j\ne i$ \emph{external}. Let $p_j=P_{ij}$ and $s_j=P_{ji}$ be the numbers of arrows from $i$ to $j$ and from $j$ to $i$, respectively. For a direct complement $G$ of $\ZZ b$ in $\ZZ^m$, write each exponent $x$ and each external column $\bcol_j$ as
\[ x=u+kb,\qquad \bcol_j=v_j+m_j b,\qquad u,v_j\in G,\quad k,m_j\in\ZZ . \]
We call $u$ the \emph{grade} of $x$ and $k$ its \emph{one-color charge}. Together they specify $x$, independently of the internal grading. In the original seed we take $G=\ker J_i$, where $J_i$ is the $i$-th row of $J$. Then $v_j=\bcol_j$ and $m_j=0$. In the primed seed we take $G'=RG$, so that $v'_j=Rv_j$ and $m'_j=-s_j$ by \eqref{eq:columns}. The arrow counts become $p'_j=s_j$ and $s'_j=p_j$.

For $u\in G$ let $\lambda(u)=\eps_i(Ju)$ and set $\lambda_j=\lambda(v_j)=(-1)^{s_j+m_j}$. The \emph{slice} $X_u$ of a representation $M$ has space $M_{u+kb}$ in charge $k$, with its original internal grading. Let $t$ be the variable at vertex $i$. Define the ordinary one-color modes on this slice by
\[ \widehat E(f)=\lambda(u) E_i(f),\qquad \widehat F(f)=F_i(f)\qquad(f\in\CC[t]). \]
We take $H_{i,r}$ as the one-color power sums. The external power sums $H_{j,r}$, $j\ne i$, act as commuting coefficients. The series for the mixed commutator on the slice is
\[ \lambda(u)R_i(t)|_{M_{u+kb}}=(-1)^k\rho_u(t). \]
Indeed $\eps_i(J(u+kb))=(-1)^k\lambda(u)$, and $B_{ii}=0$. At zero frame parameters the series is therefore
\[ \rho_u(t)=t^{u_i}\exp\left(-\sum_{j\ne i}\sum_{r\ge1}\frac{B_{ij}H_{j,r}}{rt^r}\right). \]
In particular $\rho_u$ is independent of $k$ and depends only on the grade and the external power sums. The sign change in Section~\ref{sec:rankone} gives \eqref{eq:cm-clifford}. On products of slices of grades $u,v$ we add the constant correction $-\Omega(u,v)$ to the one-color degree correction, since
\begin{equation}\label{eq:slice-shift}
 -\Omega(u+kb,v+lb)=-\Omega(u,v)+kv_i-lu_i .
\end{equation}

\subsection{The correction to the power sums}

We want reflection to take a slice of grade $u$ to one of grade $Ru$ and to preserve the external power sums. The change of charge determines the correction $C_r$ in Proposition~\ref{prop:rankreflection}. Define the linear form
\[ \ell(x)=\sum_{a>n}[(Ee_i)_a]_+(\Omega x)_a . \]
The sum uses only the frozen entries of $b$. By \eqref{eq:compat} the form $\ell$ vanishes on $E\ZZ^n$, so it depends only on the exchange degree $\bar x$. The weight $\pi\bar x$ alone need not determine it. Since $\Omega'R=R^{\tr}\Omega$, we have
\begin{equation}\label{eq:cm-J}
 \begin{aligned}
 (J'Rx)_j&=(Jx)_j\quad(j\ne i),\\
 (J'Rx)_i&=-(Jx)_i+\sum_{j\ne i}s_j(Jx)_j+\ell(x).
 \end{aligned}
\end{equation}
For a group of frames with least exponents $x_h$ and parameters $y_h$ take
\begin{equation}\label{eq:cm-C}
 C_r=\sum_{j\ne i}s_j H_{j,r}+\sum_h\ell(x_h)y_h^r .
\end{equation}
The last sum vanishes when all parameters are zero. For a common translation by $y$, the sum is $\ell(x)y^r$ at every exponent $x$ in the group, since such exponents differ from $\sum_h x_h$ by elements of $E\ZZ^n$. Thus any translated intertwiner respects this term. A letter of exponent $\bcol_j$ contributes zero.

\begin{lem}\label{lem:cm-translation}
The reflected series is the reciprocal of $\rho_u$. With \eqref{eq:cm-C}, reflection commutes with simultaneous translation of a group, with the new zeroth power sums prescribed by $J'$.
\end{lem}
\begin{proof}
Mutation negates the coordinate $u_i$ and the $i$-th row of $B$, while reflection preserves the external power sums. At zero parameters this gives the reciprocal in \eqref{eq:cm-R}. For a translated group we must also compare the framing factors of Section~\ref{sec:current-simples}. For $x'_h=\phi_i(x_h)$ we have $(\pi\overline{x'_h})_i=-(\pi\bar x_h)_i$, where the bar on $x'_h$ uses $E',J'$. Indeed, $x'_h$ differs from $Rx_h$ by a multiple of $b'$, and $(B'J'Rx_h)_i=-(BJx_h)_i$ by \eqref{eq:cm-J}. Thus each framing exponent changes sign as required.

For a common translation by $y$, identify polynomial arguments by $f(t)\mapsto f(t+y)$. This substitution has determinant one on the low polynomial space and commutes with taking the polynomial part at infinity. Hence it intertwines the Clifford forms, the maps $T_\rho$ and $T_\nu$, and the inclusions or projections $a_X$. It sends $D_r^{\rho(t-y)}$ to $\sum_{l=0}^r\binom rl y^{r-l}D_l^\rho$, with the same formula for $\nu$. Translation invariance of the residue gives this binomial rule also for $\tau_r(\rho)$, with $\tau_0(\rho)=u_i$.

It remains to check the coefficient of $y^r$ in the translation of $H'_r$. At exponent $x=u+kb$ we have $H_{j,0}=(Jx)_j$ and set $C_0=\sum_{j\ne i}s_j(Jx)_j+\ell(x)$. In \eqref{eq:reflectpos}, $Q(D_0^\rho)$ is the exterior degree operator since $D_0^\rho$ inverts the low pairing. Thus in exterior degree $a$ the coefficient is
\[ -(Jx)_i+a+C_0=(J'Ru)_i+a-k . \]
For negative weight set $h=-u_i$. Then $Q(D_0^\nu)$ acts on $\bigwedge^h\pol_{<h}$ by $h$, cancelling $\tau_0(\rho)$ in the correction. The coefficient is then $(J'Ru)_i-k$. In both cases we obtain the $i$-th coordinate of $J'(Ru+k'b')$ at the new charge $k'$.
\end{proof}

\begin{example}\label{ex:cm-frozen-term}
With one mutable vertex and principal coefficients, $b=(0,1)^{\tr}$, $J=(0,1)$, $J'=(0,-1)$ and $J'R=(-1,-1)$. A sink with exponent $(1,0)^{\tr}$ at $y$ has zero vacuum power sums. Its reflected source has least exponent $(-1,1)^{\tr}$ and vacuum power sums $-y^r$. This is precisely the contribution of $\ell$ to \eqref{eq:cm-C}.

The distinction between exchange degree and weight occurs already for one mutable vertex. Take $E=(0,1,-1,0)^{\tr}$ and let the only nonzero entries above the diagonal of $\Omega$ be $\Omega_{12}=\Omega_{24}=\Omega_{34}=1$. Then $\Omega E=e_1$ and $Je_4=0$. The exchange degrees $0,e_4$ both have weight zero, whereas $\ell(0)=0$ and $\ell(e_4)=1$.
\end{example}

\subsection{The letter representing an external mode}

Raising in color $j\ne i$ changes the grade from $u$ to $u+v_j$. We encode all the raising modes of color $j$ in a single map from a product and all its lowering modes in a single map to a product. Introduce a variable $z$ of degree two. The \emph{external letter} $T_j(z)$ is the one-color letter of grade $v_j$ and least charge $m_j$ whose bottom vector has degree zero. Its polynomials are
\[ A_j(t)=(t-z)^{p_j},\qquad B_j(t)=(t-z)^{s_j}. \]
The bottom vector has exponent $\bcol_j$. Since $J\bcol_j=e_j$, we prescribe the eigenvalue $\delta_{lj}z^r$ for $H_{l,r}$ on this vector. In particular the power sums at $i$ annihilate it. The ordinary one-color series in charge $k$ is $(-1)^k(t-z)^{p_j-s_j}$. By Proposition~\ref{prop:rankword}, reflection takes this letter to $T'_j(z)$. Indeed $m'_j=-s_j$, the two polynomials are exchanged, and $C_r=s_j z^r$ cancels the power sum of the roots of $B_j$.

For a finite-dimensional graded $\CC[z]$-module $A$, let $T_j(A)$ denote this letter with coefficient space $A$. On $A^*$ the action of $z$ is the transpose of multiplication by $z$ on $A$. Call the slices of grades $u,u+v_j$ \emph{adjacent in color $j$}. For two finite-dimensional adjacent slices choose $N$ so large that $E_j(z^N f)=F_j(z^N f)=0$ between them for every polynomial $f$. Such $N$ exists by the mode degrees. In the next lemma take $A=\CC[z]/(z^N)$. Proposition~\ref{prop:current-words} will show that the slices of auxiliary words are also finite dimensional.

For a one-color representation $X$, let $\iota:A\otimes X\to T_j(A)X$ insert the bottom vector of $T_j$ in the first factor. Let $\varpi:X T_j(A^*)\to X\otimes A^*$ project onto the summand corresponding to the bottom vector of $T_j$ in the last factor. Then \eqref{eq:cm-first} and \eqref{eq:cm-last} give
\begin{equation}\label{eq:slice-vac}
\begin{aligned}
 \widehat E((t-z)^{s_j} f)\iota
    &=(-1)^{m_j}\iota\widehat E^X((t-z)^{p_j} f),&
 \widehat F(f)\iota&=\iota\widehat F^X(f),\\
 \varpi\widehat F((t-z)^{s_j} f)
    &=(-1)^{m_j}\widehat F^X((t-z)^{p_j} f)\varpi,&
 \varpi\widehat E(f)&=\widehat E^X(f)\varpi .
\end{aligned}
\end{equation}
The powers of $z$ act on the indicated coefficient space. On the terms involving the bottom vector we add the power sums of the two factors. A one-color intertwiner out of the first product is determined by its restriction to the image of $\iota$. An intertwiner into the second is determined by its composite with $\varpi$.

\begin{lem}\label{lem:external-current-maps}
For two finite-dimensional adjacent slices $X_u,X_{u+v_j}$ of a current representation there are canonical one-color intertwiners
\[ e_j^u:q T_j(A)X_u\longrightarrow X_{u+v_j},\qquad f_j^u:X_{u+v_j}\longrightarrow q^{-1}X_u T_j(A^*) . \]
For $x=u+kb$, $a\in M_x$, $c\in M_{x+\bcol_j}$ and $g\in A$, they are specified by
\begin{equation}\label{eq:slice-external}
 e_j^u\iota(g\otimes a)=\lambda(u)^{m_j} E_j(g)a,\qquad
 (\id\otimes\operatorname{ev}_g)\varpi f_j^u(c)=\lambda_j^k F_j(g)c .
\end{equation}
Here $\operatorname{ev}_g$ is evaluation of a linear functional at $g$. The formulas are compatible with increasing $N$.
\end{lem}
\begin{proof}
The grading shift on the image of $\iota$ is $-\Omega(\bcol_j,x)=x_j$, and the shift on the summand selected by $\varpi$ is $-\Omega(x,\bcol_j)=-x_j$. A monomial $g=z^r$ has degree $2r$, while its dual basis vector has degree $-2r$. The two shifts by $q$ and $q^{-1}$ therefore give maps of degree zero. The power-sum identities follow from the commutators with $E_j(g)$ and $F_j(g)$.

For $f\in\CC[t]$ and $g\in\CC[z]$, the two-color Hall product gives
\begin{align*}
 E_i((t-z)^{s_j} f) E_j(g)
   &=(-1)^{s_j}E_j(g) E_i((t-z)^{p_j} f),\\
 F_j(g) F_i((t-z)^{s_j} f)
   &=(-1)^{s_j}F_i((t-z)^{p_j} f) F_j(g).
\end{align*}
In these identities expand each polynomial in $t,z$, assigning the powers of $t$ to color $i$ and those of $z$ to color $j$. In the first identity the crossing factors on the left and right are $(t-z)^{p_j}$ and $(z-t)^{s_j}$, respectively. With the indicated sign both sides give the factor $(t-z)^{p_j+s_j}$. The second identity uses the opposite algebra.

For the first map, increasing the grade by $v_j$ multiplies the raising sign by $\lambda_j$. Hence the first Hall identity gives the sign $(-1)^{s_j}\lambda_j=(-1)^{m_j}$ required in \eqref{eq:slice-vac}. This proves that the formula on $\im\iota$ extends uniquely by applying products of raising modes. Also $F_i(f)$ commutes with $E_j(g)$. The one-color commutator extends compatibility with lowering from the generators to the entire product, since the power sums are intertwined and the two series agree. In fact adding $\bcol_j$ increases the $i$-th exponent by $p_j-s_j$, and adding $z^r$ to $H_{j,r}$ gives the remaining coefficients of $(t-z)^{p_j-s_j}$.

For the second map the factor $\lambda_j^k$ changes by $\lambda_j$ on changing $k$ by one. This compensates for the change of raising sign in $F_j(g)E_i(f)=E_i(f)F_j(g)$, and gives the required sign in the second Hall identity. Induction on the length of a product of lowering modes in the transposed presentation of $X_u T_j(A^*)$ therefore gives the unique extension. The projections between larger and smaller coefficient rings and the dual inclusions give the stated compatibility by uniqueness.
\end{proof}

\begin{prop}\label{prop:slice-detection}
Suppose all slices under consideration are finite dimensional. A family of graded one-color intertwiners $h_u:X_u\to Y_u$ defines a current intertwiner if and only if it commutes with the maps of Lemma~\ref{lem:external-current-maps}, using the left product of $h_u$ with $T_j(A)$ and the right product with $T_j(A^*)$. A family of graded one-color subobjects $K_u\subseteq X_u$ defines a current subobject if and only if
\[ e_j^u(qT_j(A)K_u)\subseteq K_{u+v_j},\qquad f_j^u(K_{u+v_j})\subseteq q^{-1} K_u T_j(A^*) \]
for every external color $j$ and grade $u$. In both criteria the one-color maps and subobjects must respect all external power sums.
\end{prop}
\begin{proof}
Precompose both paths in the square for $e_j^u$ with $\iota$ and postcompose both paths in the square for $f_j^u$ with $\varpi$. By \eqref{eq:slice-external} the resulting identities are precisely the intertwining identities for the external modes. These tests suffice because the raising modes generate the first product from $\im\iota$ and the second product has the dual property. For subobjects compose the first map on $qT_j(A)K_u$ with the quotient by $K_{u+v_j}$, and compose the second map on $K_{u+v_j}$ with the product of $X_u\to X_u/K_u$ and the identity. By exactness the two inclusions are equivalent to vanishing of these composites. Using $\iota$ and $\varpi$ as above, we see that the composites vanish exactly when the subspaces are invariant under the external modes.
\end{proof}

\subsection{Interchanging two letters}

We will compare flags in which the same steps occur in different orders. The necessary signs come from a \emph{bicharacter} on $G$, a map $G\times G\to\{1,-1\}$ multiplicative in each variable. On the original complement $G=\ker J_i$ define, for each external color $j$,
\[ \eta_j(u)=\eps'_j(J'Ru)\eps_j(Ju)\lambda'(Ru)^{s_j} . \]
We call $(u,v)\mapsto\delta(u,v)/\delta(v,u)$ the \emph{commutator} of a bicharacter $\delta$. Choose $\delta$ so that
\begin{equation}\label{eq:slice-delta}
 \frac{\delta(v_j,u)}{\delta(u,v_j)}=\eta_j(u).
\end{equation}
To see that this is possible, for distinct external colors $j,l$ let
\[ c_{jl}=P_{jl}+s_jp_l-P'_{jl}=\min(P_{jl}+s_jp_l,P_{lj}+s_lp_j). \]
This is the number of opposite pairs of arrows removed between the two vertices in mutation. Substitution of $J'Rv_l=e_l+s_l e_i$ gives
$\eta_j(v_l)=(-1)^{c_{jl}+s_jp_l+s_lp_j}$ and $\eta_j(v_j)=1$. Since $c_{jl}=c_{lj}$, these values determine the pairings involving the $v_j$ in an alternating bicharacter on $G=\ker J\oplus\bigoplus_{j\ne i}\ZZ v_j$. Choose the trivial pairing on $\ker J\times\ker J$. In an ordered basis take $\delta$ equal to this alternating bicharacter above the diagonal and one elsewhere, extending multiplicatively.

Let $a$ denote a single frame or an occurrence of an external color, with parameter $y$ and least exponent $x_a=u_a+k_a b$. Write $p_a=[(x_a)_i]_+$, $s_a=[-(x_a)_i]_+$. As in the construction of $T_j$, define $T_a(y)$ to have polynomials $(t-y)^{p_a},(t-y)^{s_a}$ and least charge $k_a$. Its bottom vector has degree zero and eigenvalue $(Jx_a)_l y^r$ for $H_{l,r}$. For $x_a=\bcol_j$ this gives $T_j(y)$. The bottom vector of the reflected letter has charge $-k_a-s_a$ and, by \eqref{eq:cm-J} and \eqref{eq:cm-C}, eigenvalue $(J'x'_a)_l y^r$ for $H'_{l,r}$, where
\begin{equation}\label{eq:letter-mutation}
 x'_a=\phi_i(x_a)=Ru_a-(k_a+s_a)b',\qquad
 (x'_a)_j=(x_a)_j+s_jp_a-p_js_a\quad(1\le j\le n,\ j\ne i).
\end{equation}
In particular $x'_a=\bcol'_l$ for $x_a=\bcol_l$ with $l\ne i$.

In charge $k=k_a+l$ of $T_a(y)$ write $V$ for the list of $l$ roots of color $i$ corresponding to the $l$ exterior factors. Over the parameter ring $K$ a symmetric function in them acts on the exterior power of $K[t]/((t-y)^{s_a})$ by symmetric multiplication in its $l$ tensor positions. Define the full series of color $j$ on this letter by
\[ R_j^{T_a}(z)=\eps_j(Jx_a+l e_i)(z-y)^{(x_a)_j}\prod_{v\in V}(z-v)^{B_{ji}} . \]
This is \eqref{eq:cm-R} with the translated framing factor and the prescribed power sums.

\begin{lem}\label{lem:slice-interchange}
After inverting $z-y$ there is a graded one-color intertwiner
\[ T_j(z)T_a(y)\xrightarrow{\ \sim\ }T_a(y)T_j(z) \]
which in split coordinates transposes the factors after multiplying by
\begin{equation}\label{eq:slice-alpha}
 \alpha_j^{T_a}(z)\prod_{t\in Z}\big((-1)^k(t-y)^{p_a-s_a}\big),\qquad
 \alpha_j^{T_a}(z)=\lambda(u_a)^{m_j}\lambda_j^k R_j^{T_a}(z).
\end{equation}
Here $Z$ is the list of added roots on $T_j(z)$. At the highest total charge in the original seed the multiplier is a scalar. Its product with $\delta(v_j,u_a)/\delta(u_a,v_j)$ equals the scalar at the lowest total charge in the primed seed.
\end{lem}
\begin{proof}
Write $d=|Z|$. Each root differs from its own parameter by a nilpotent, so all factors are units. By \eqref{eq:compat}, half the degree of the multiplier is
\[ (x_a)_j+l B_{ji}+d(p_a-s_a)=-\Omega(\bcol_j+db,x_a+lb) . \]
Thus the multiplier compensates for reversing the degree correction.

Adding a root $t$ to $Z$ multiplies the expression by the ordinary one-color series of $T_a$ at $t$. Adding $v$ to $V$ multiplies it by $(-1)^{m_j+d}(v-z)^{s_j-p_j}$, the inverse ordinary series of the first letter at $v$. Indeed the change of the signs in $\alpha_j^{T_a}$ is $\lambda_j(-1)^{p_j}$, and changing $z-v$ to $v-z$ contributes $(-1)^{s_j-p_j}$. These are exactly the ratios required by \eqref{eq:rank-split}. Deletion uses the inverse ratios. Symmetric multiplication commutes with the power sums.

At the highest charge $d=s_j$, $l=s_a$, the roots in symmetric expressions can be replaced by $z$ and $y$, respectively. Indeed, for an indeterminate $c$, multiplication by $1+ct$ on $K[t]/((t-z)^{s_j})$ induces multiplication by its determinant $(1+cz)^{s_j}$ on the top exterior power. Comparing coefficients of $c$ gives the assertion for the elementary symmetric functions in $Z$. The same argument applies to $V$. Write $k_{\mathrm{top}}=k_a+s_a$. In the original seed $m_j=0$, so the scalar is
\[ \eps_j(Ju_a)(-1)^{p_j k_{\mathrm{top}}}(z-y)^{(x_a)_j+(s_j-p_j)s_a+s_j(p_a-s_a)} . \]
In the mutated seed both lists are empty at lowest charge. Use $m'_j=-s_j$, $\lambda'(Rv_j)=(-1)^{p_j+s_j}$ and $k'_a=-k_{\mathrm{top}}$ in \eqref{eq:slice-alpha}. The scalar becomes
\[ \lambda'(Ru_a)^{s_j}\eps'_j(J'Ru_a)(-1)^{p_j k_{\mathrm{top}}}(z-y)^{(x'_a)_j} . \]
By \eqref{eq:letter-mutation} the powers of $z-y$ agree. Formula~\eqref{eq:slice-delta} gives the ratio of the signs.
\end{proof}

\section{A presentation by ordered flags}\label{sec:current-flag-quotient}

To reflect a product of frames, we give a presentation by ordered flags. We associate a polynomial to each order of the flag steps that preserves the order of the frames. In the ideal generated by these polynomials we impose the relation that each generator whose last step is mutable vanishes. In Section~\ref{sec:cm-transport} we first set to zero the generators for orders ending in the mutation color $i$. We describe this intermediate quotient using exterior powers.

Let $W$ be an ordered list of frames. Frame $h$ has $b^h_j$ arrows to vertex $j$ and $a^h_j$ arrows from $j$, with $a^h,b^h\in\N^n$. Its weight is $g^h=a^h-b^h$. For now both multiplicities at a vertex may be nonzero. We work first in $\Rep$ with all frame vacua of charge and degree zero. Let $T$ be the torus scaling the framing lines individually. We write $S=H_T^*(\mathrm{pt})=\CC[y_h:h\in W]$, where $y_h$ has degree two.

For $d\in\N^n$ let $X_W(d)$ be the smooth moduli space of representations of mutable dimension vector $d$ generated by the frames, modulo changes of bases at the mutable vertices. Generation means that the images of paths from the frames through the mutable quiver span all mutable spaces. The maps into the frames are unrestricted. An \emph{ordered flag} is a complete flag of the total space by vertex-graded subspaces, strictly lowered by every arrow, with the framing lines occurring in the prescribed order. Forgetting the flag gives a proper map to $X_W(d)$. As in \cite[Definition~2.1]{Fcr}, the \emph{flag image} in $H_T^*(X_W(d))$ is the $S$-span of the pushforwards of polynomials in the first Chern classes of the successive line quotients.

Let $F$ index the frames. We label the $d_j$ steps at each mutable vertex $j$ by $(j,1),\ldots,(j,d_j)$. Write $\mathcal L$ for the union of $F$ and these indices. For $v\in\mathcal L$, the variable $y_v$ is the parameter $y_h$ of a frame or a root $y_{j,r}$. Let $\mathsf S_d=S[y_{j,r}:1\le j\le n,\ 1\le r\le d_j]$. For each arrow in the framed quiver we draw an arrow from every step at its source to every step at its target, counting multiplicities. A total order $\sigma$ on $\mathcal L$ is \emph{compatible} if it preserves the given frame order. We use the products
\[ D_\sigma=\prod_{u\to v,\,u<_\sigma v}(y_u-y_v),\qquad \Delta_d=\prod_j\prod_{r<s}(y_{j,s}-y_{j,r}). \]
We call an arrow with $u<_\sigma v$ a \emph{forward arrow}. The sign of its factor leaves the generated ideal unchanged. Our choice agrees with the raising formula on alternating numerators.

Let $I\subseteq \mathsf S_d$ be the ideal generated by the $D_\sigma$ for compatible orders. The \emph{tail} of an order consists of the mutable steps after the last frame, or the entire order if there are no frames. Let $I^-$ be the ideal generated by the $D_\sigma$ for compatible orders $\sigma$ with nonempty tail. Write $\alt$ for the unnormalized signed sum over permutations of the roots within each color. For a space $V$ stable under these permutations, write $V^{\mathrm{alt}}$ for its alternating part.

\begin{prop}\label{prop:flag-word-quotient}
In charge $d$, the product of the translates of $S_{g^h}$ in frame order is isomorphic to the flag image. We identify this image with $(I/I^-)^{\mathrm{alt}}$ via the injection
\[ (I/I^-)^{\mathrm{alt}}\ \longrightarrow\ H_T^*(X_W(d)),\qquad [w]\longmapsto w/\Delta_d . \]
Here $w$ is an alternating representative and we evaluate the symmetric quotient $w/\Delta_d$ on the tautological Chern roots. The internal degree is the cohomological degree minus
$D_W(d)=h(d,d)+\sum_h(a^h+b^h)\cdot d-\sum_j d_j^2$, the complex dimension of $X_W(d)$ when nonempty. The module is free over $S$. Its fiber gives the ordered product at the specified parameters, even when they coincide. Here we form $I/I^-$ before specialization.
\end{prop}

\begin{proof}
\emph{The kernel of evaluation.}
For disjoint $U,V\subseteq\mathcal L$ set
\[ D_{U,V}=\prod_{u\to v,\ u\in U,\ v\in V}(y_u-y_v). \]
We use the \emph{cut ideal}
\[ J_{\mathrm{cut}}=\sum_{F\subseteq U\subsetneq\mathcal L}D_{U,\mathcal L\setminus U}\mathsf S_d . \]
After division by $\Delta_d$, the alternating part of $J_{\mathrm{cut}}$ lies in the kernel of evaluation. Indeed, on the complete flag bundle of the mutable spaces, take the initial subspaces indexed by the first part $U$ of the cut and include all the framing lines. The arrow maps from these subspaces to the quotient spaces form a nowhere vanishing section of the direct sum of the corresponding Hom bundles. A zero would contradict generation. The Euler class of this bundle is the cut product up to sign. Integration over the complete flags alternates and divides by $\Delta_d$ \cite[Section~2]{Fcr}. Relabeling the roots allows every choice of $U$.

When all $y_h$ for $h\in F$ are zero, the alternating part of the cut ideal gives the whole kernel. Indeed, forgetting the maps into the frames is a vector bundle projection, and we can combine the incoming multiplicities into $\sum_h b^h$. We apply Franzen's presentation \cite[Theorem~3.2]{Fr} in the cohomological form of \cite[Theorems~5.3 and~5.5]{FM}. As in \cite[Section~3]{Fcr}, the second part of a cut indexes the roots of a nonzero quotient. The framing Euler class gives the factors from the frames to that quotient. Clearing the Hall denominator gives the other factors of $D_{U,V}$, where $V=\mathcal L\setminus U$. This presentation also gives surjectivity and vanishing of odd cohomology.

The spectral sequence for equivariant cohomology degenerates since the base and fiber have only even cohomology. Lifts of a homogeneous basis of the fiber form a free $S$-basis by the induced filtration. The graded Nakayama lemma gives surjectivity of evaluation from alternating polynomials, with the degree shift for $\Delta_d$. Freeness of the codomain implies that the kernel specializes to the ordinary kernel. The alternating part of the cut ideal maps onto this specialization, since the cut generators specialize and alternation is exact in characteristic zero. The quotient of the kernel by this alternating subspace is graded and bounded below, so the graded Nakayama lemma makes it zero. If $F=\varnothing$ and $d\ne0$, the cut with empty first part gives the unit ideal and the generated locus is empty.

\emph{Compatible orders.}
We adapt the cut argument in the proof of \cite[Proposition~3.1]{Fcr} to several ordered frames. For $U\subseteq\mathcal L$ let $\mathsf S_U=\CC[y_v:v\in U]$ and let $I_U\subseteq\mathsf S_U$ be generated by the products $D_\sigma$ for orders on $U$ that preserve the induced frame order. If $F\subseteq U$, let $J_U$ be the cut ideal within $U$. We claim that
\begin{equation}\label{eq:flag-cut}
 I\cap J_{\mathrm{cut}}=I^-=
 \sum_{F\subseteq U\subsetneq\mathcal L} D_{U,V} I_U I_V,\qquad V=\mathcal L\setminus U .
\end{equation}
The second equality follows by cutting after the last frame and by concatenating orders. With no frames we can cut at the beginning. This also proves the inclusion of $I^-$ in the intersection.

For the reverse inclusion write an element of $I\cap J_{\mathrm{cut}}$ as $\sum_U D_{U,V} f_U$ and choose a nonzero term with $|U|$ maximal. Reduce the variables of $U$ modulo $J_U$. For every other nonzero summand, maximality of $|U|$ implies that its first part $U'$ cannot contain $U$. Thus $U'\cap U$ is a proper subset of $U$ containing all frames. It follows that $D_{U',\mathcal L\setminus U'}$ contains the cut product for $U'\cap U$ inside $U$ and vanishes after reduction. Set $H=\mathsf S_U/J_U$ and $L=\im(I_U\to H)$. Restricting each order to $U,V$ gives $I\subseteq I_U I_V$, so
\[ \overline D_{U,V}\,\overline f_U\in L\otimes_\CC I_V\subset H\otimes_\CC \mathsf S_V . \]
Every difference $y_u-y_v$ with $u\in U,v\in V$ acts injectively on the quotient by $L\otimes I_V$. Indeed this quotient has a submodule $L\otimes(\mathsf S_V/I_V)$ with quotient $(H/L)\otimes\mathsf S_V$. Use $y_v$ and the differences $y_w-y_v$ for $w\in V\setminus\{v\}$ as coordinates. Since $V$ has no frames, the generators of $I_V$ use only these differences. Both modules are polynomial extensions in $y_v$. Multiplication by $y_v-y_u$ is injective on each by monicity.

We can therefore cancel $\overline D_{U,V}$ and lift $\overline f_U$ to $I_U I_V$. Subtracting the cut product times that lift removes an element of $I^-$. The difference between $f_U$ and this lift belongs to $J_U \mathsf S_d$. For $F\subseteq U'\subsetneq U$, the product $D_{U,V}D_{U',U\setminus U'}$ is divisible by $D_{U',\mathcal L\setminus U'}$, so the remainder uses only smaller first parts. Repeating this for all terms of maximal $|U|$ and then descending on $|U|$ proves \eqref{eq:flag-cut}. Thus the quotient $I/I^-$ embeds into $\mathsf S_d/J_{\mathrm{cut}}$ before alternation. Taking alternating parts identifies the asserted quotient with the flag image by the flag integration formula of \cite[Section~2]{Fcr}.

\emph{The ordered product.}
Split each frame into $P_{b^h}$ and $L(a^h)$ with the same parameter $y_h$. Write $W_-$ for the word with each pair in source--sink order and $W_+$ for the word with each pair in sink--source order. The generated moduli space and its tautological bundles are unchanged. We have evaluation maps from the free word modules with these parameter identifications to $H_T^*(X_W(d))$, obtained by specializing the flag classes. Write $\mathrm{ev}_-$ and $\mathrm{ev}_+$ for these evaluation maps.

The image of $\mathrm{ev}_-$ is precisely the flag image for $W$. Indeed, we obtain every order for $W$ by merging adjacent source--sink pairs in a suitable order for $W_-$. Conversely, move every mutable step between a source and its paired sink just before the source, preserving the relative order of the mutable steps. This removes factors contributed by arrows from the source and creates no new forward arrows, so the original numerator is a polynomial multiple of one from an unsplit order. Splitting each frame instead into adjacent sink and source steps, in that order, shows that this image lies in $\im\mathrm{ev}_+$.

The map $\mathrm{ev}_+$ is injective over $S$. Separate the pairs by inverting the differences of distinct frame parameters. The normalized restrictions of \cite[Theorem~4.2]{Fcr} then identify the word with a sum of tensor products of the individual pair modules. For a single pair in sink--source order, pullback along the vector bundle projection identifies the module of the pair with the source module up to the grading shift given by the rank of the bundle. Evaluation on the source is injective by \cite[Proposition~3.1]{Fcr}. Since the normalization factors across groups are units, restriction to direct sums detects the entire word after separation. The word module is free over $S$, so $\mathrm{ev}_+$ is injective over $S$.

Let $\Theta:W_-\to W_+$ be the product of the translated maps \eqref{eq:cm-theta}. We claim that $\mathrm{ev}_+\Theta=\mathrm{ev}_-$. For one pair the two evaluations agree under the single-frame map. Raising on the vacuum in either order contributes the additional multiplier $\prod_{j,r}(y_{j,r}-y_h)^{a^h_j}$ relative to the source alone, and products of raising modes applied to the vacuum span the source--sink pair. Across pairs the normalized restrictions use the same factors in the two orders. The two evaluations therefore agree after restriction to separated direct sums by \cite[Proposition~6.3]{Fcr}. Both take values in $\im\mathrm{ev}_+$, on which that restriction is injective after separation. Equality over $S$ follows by torsion-freeness.

By exactness $\im\Theta$ is the product of the images of its factors. In families this image is a subbundle whose formation commutes with specialization by \cite[Theorem~6.2 and Proposition~6.3]{Fcr}, since each single image is a translate of a fixed graded subspace. The resulting finite locally free module is graded free over $S$. Indeed, lift a homogeneous basis modulo the positive-degree ideal. The lifts generate by graded Nakayama and their number is the rank, so they are independent over the domain $S$. The injection $\mathrm{ev}_+$ identifies this product with the flag image, including the degree correction from the dimension of $X_W(d)$.
\end{proof}

\begin{lem}\label{lem:cm-anni}
Before alternation the module $I/I^-$ is finite over $S$. For each $v\in\mathcal L\setminus F$, multiplication by $\prod_{h\in F}(y_v-y_h)^N$ annihilates it for all sufficiently large $N$. The same relation holds on every fiber.
\end{lem}
\begin{proof}
At any common zero of $J_{\mathrm{cut}}$, each mutable root equals a frame parameter. Otherwise fix a root value distinct from every frame parameter and take the set of all indices with that value. The cut with this set as its second part has every cross difference nonzero, a contradiction. The Nullstellensatz gives the indicated powers in $J_{\mathrm{cut}}$. These monic relations make $\mathsf S_d/J_{\mathrm{cut}}$ finite over $S$, and \eqref{eq:flag-cut} embeds $I/I^-$ in it. The annihilating identities pass to the fibers, even if that embedding does not.
\end{proof}

\subsection*{Charge translations}

Return to $\cur$. Give frame $h$ least exponent $x_h^0$ with $\pi x_h^0=g^h$, and write $c^h=Jx_h^0$, $c=\sum_h c^h$. The total exponent in dimension $d$ is $\sum_h x_h^0+Ed$. The charge translations of \cite[Section~5]{Fcr} and \eqref{eq:cm-shift} give three changes to the formulas above.
\begin{enumerate}
\item Add the constant $-\sum_{h<l}\Omega(x_h^0,x_l^0)$ to the degree. Indeed, expanding $-\Omega(x_h^0+Ed_h,x_l^0+Ed_l)$ gives the same terms involving $d_h,d_l$ as for the original weights $g^h,g^l$.
\item Multiply the raising modes in color $j$ by $\eps_j(c)$, leave the lowering modes unchanged and add $\sum_h c_j^h y_h^r$ to $H_{j,r}$. The framing factor in \eqref{eq:cm-R} becomes $\prod_h(t-y_h)^{g^h_j-(Bc^h)_j}$. The change in the charge and the additional power sums compensate for this correction.
\item At a cut let $r$ be the mutable dimension vector of the first group and $c_2$ the sum of the $c^h$ in the second group. Multiply normalized restriction by $\prod_j\eps_j(c_2)^{r_j}$.
\end{enumerate}
In particular the ideals and the presentation before alternation are unchanged.

\section{Reflection of the flag presentation}\label{sec:cm-transport}

For each frame of least exponent $x_h^0$ we now choose the \emph{reduced framing} $a^h=[\pi x_h^0]_+$, $b^h=[-\pi x_h^0]_+$. This gives the same simple by \eqref{eq:cm-theta} and ensures that at color $i$ each frame is a source or a sink. We apply the one-color comparison to the presentation of Proposition~\ref{prop:flag-word-quotient}, comparing the relations before alternating in the external roots.

\subsection{Relations from orders ending in color \texorpdfstring{$i$}{i}}

Fix all mutable multiplicities except the multiplicity of $i$. We call the roots of color $i$ the \emph{moving roots}. Let $\mathcal D$ index the frames and the roots of colors $j\ne i$. For each $a\in\mathcal D$, let $y_a$ be its parameter or root variable. We associate to $a$ an exponent $x_a$. For a frame take $x_a=x_a^0$, and for an external occurrence of color $j$ take $x_a=\bcol_j$. As in Section~\ref{sec:current-slices}, write $x_a=u_a+k_a b$, $p_a=[(x_a)_i]_+$ and $s_a=[-(x_a)_i]_+$. Set
\[ S_{\mathrm{ext}}=\CC[y_a:a\in\mathcal D],\quad A_a(t)=(t-y_a)^{p_a},\quad B_a(t)=(t-y_a)^{s_a},\quad B_0(t)=\prod_a B_a(t). \]
The ring $S_{\mathrm{ext}}$ contains the frame ring $S$. Write $u=\sum_a u_a$ and $k_0=\sum_a k_a$. With $r$ moving roots the exponent is $u+(k_0+r)b$. For a fixed word $W$, the grade $u$ determines the external multiplicities since the $v_j$ for $j\ne i$ are independent.

It is convenient to change some signs in the generators $D_\sigma$ of Section~\ref{sec:current-flag-quotient}. A moving root $t$ before $a$ contributes $\alpha_a A_a(t)$, and one after $a$ contributes $\beta_a B_a(t)$, where
\[ (\alpha_a,\beta_a)=
 \begin{cases}
 (1,(-1)^{s_j})&\text{if $a$ has external color $j$},\\
 (\eps_i(Jx_a),1)&\text{if $a$ is a frame}.
 \end{cases} \]
In either case $\alpha_a\beta_a=(-1)^{k_a}\lambda(u_a)$. For $a,c\in\mathcal D$ write $D_{ac}$ for the factor contributed by this pair when $a$ precedes $c$. If their colors are $j,l$, both external, take $D_{ac}=(y_a-y_c)^{P_{jl}}$. For an external occurrence $a$ of color $j$ and a frame $c$ set
\[ D_{ac}=\eps_j(Jx_c)(y_a-y_c)^{[(x_c)_j]_+},\qquad D_{ca}=(y_a-y_c)^{[-(x_c)_j]_+}. \]
For two frames take $D_{ac}=1$. These changes of sign preserve the ideals of Section~\ref{sec:current-flag-quotient}.

Let $\sigma$ range over orders of $\mathcal D$ preserving frame order, and write $a<c$ for precedence in $\sigma$. Inserting a moving root divides $\sigma$ into a prefix $L$ and a suffix $R_0$, either of which may be empty. Let $V_\sigma\subseteq S_{\mathrm{ext}}[t]$ be the ideal generated by the products
\[ \prod_{a\in L}\beta_a B_a(t)\prod_{c\in R_0}\alpha_c A_c(t) . \]

Identify $f_1\wedge\cdots\wedge f_r$ with the determinant $\det(f_j(t_l))_{l,j=1}^r$ on the moving roots $t_l$. After alternation in these roots, the ideal $I$ is the sum of the images of $(\prod_{a<c}D_{ac})\bigwedge^r_{S_{\mathrm{ext}}} V_\sigma$ in the exterior power of $S_{\mathrm{ext}}[t]$. Indeed, no arrows join two moving roots, so we may insert them independently and expand polynomial multipliers into monomials.

Insertion at the end gives $B_0 S_{\mathrm{ext}}[t]$ in every $V_\sigma$. Division by the monic polynomial $B_0$ splits $S_{\mathrm{ext}}[t]$ into this submodule and the polynomials of degree less than $\deg B_0$. Both projections preserve every $V_\sigma$. Consequently the induced projection to wedges of remainders preserves every summand of the sum just described. On the sum its kernel is generated by wedges with at least one entry in $B_0 S_{\mathrm{ext}}[t]$. Equivalently, we take the ideal generated by the $D_\omega$ for full orders $\omega$ ending in a moving root and alternate in the moving roots. The kernel description holds for the entire sum because the projection is the same for every order.

Taking all exterior degrees together, we obtain the intermediate quotient
\begin{equation}\label{eq:current-Z}
 \mathcal Z=\sum_\sigma\left(\prod_{a<c}D_{ac}\right)\bigwedge_{S_{\mathrm{ext}}}\overline V_\sigma
 \ \subseteq\ \bigwedge_{S_{\mathrm{ext}}}(S_{\mathrm{ext}}[t]/(B_0)),\qquad
 \overline V_\sigma=V_\sigma/(B_0),
\end{equation}
where we take the images of the exterior powers in the ambient exterior algebra. In particular $0\le r\le\deg B_0=\sum_a s_a$.

If $\sigma$ ends in an external root, its entire summand vanishes in the quotient by the remaining tail relations. Indeed, placing a moving root last already gives zero in $\mathcal Z$, and every other placement leaves the external root last. This accounts for all remaining relations. By Proposition~\ref{prop:flag-word-quotient}, quotienting by these summands and alternating within the external colors gives the required slice.

\subsection{Maps from ordered words}

Let $T_\sigma$ be the product of the one-color letters $T_a(y_a)$ in order $\sigma$. Use the degree corrections in \eqref{eq:slice-shift} and add one to the degree for each external letter, as in Lemma~\ref{lem:external-current-maps}. Use the numbering $(j,r)$ within each external color. Let $\chi_\sigma$ be the product over these colors of the signs of their permutations in $\sigma$. We define an $S_{\mathrm{ext}}$-linear map $m_\sigma:T_\sigma\to\mathcal Z$. On the bottom vector its value is
\begin{equation}\label{eq:current-m}
 d_\sigma=\chi_\sigma\prod_{a<c}\lambda(u_c)^{k_a}D_{ac}.
\end{equation}
For a basis wedge in Lemma~\ref{lem:cm-wedge}, take the exterior product of the corresponding columns in the same order and multiply by $d_\sigma$. The column for a vector $v$ in the source summand at $a$ is
\begin{equation}\label{eq:cm-column}
 \left(\prod_c\beta_c\right)(-1)^{\sum_{c\ge a}k_c}
 \left(\prod_{c<a}B_c(t)\right)v(t)\left(\prod_{c>a}A_c(t)\right)
 \pmod {B_0(t)} .
\end{equation}

\begin{lem}\label{lem:cm-ordered}
Each map $m_\sigma$ has image the corresponding summand of \eqref{eq:current-Z}. It preserves both gradings and intertwines the one-color currents and external power sums. In particular their actions descend to the quotient by the remaining tail relations.
\end{lem}
\begin{proof}
Starting from a chosen insertion position, proceed through the remaining letters. At a sink multiply the polynomial by $A_a$. At a source divide by $B_a$, record the remainder and continue with the quotient. The remainders give precisely the columns in \eqref{eq:cm-column} up to signs. The final term vanishes modulo $B_0$. Conversely each column comes from the position immediately before its source. This proves the image assertion.

The raising operator with argument $f(t)$ acts on the ambient exterior algebra by wedging with
\[ \lambda(u)\left(\prod_a\alpha_a A_a(t)\right)f(t) . \]
This is the insertion formula of \cite[Section~2]{Fcr} with the frame and slice signs. In Lemma~\ref{lem:cm-wedge} each remainder acquires the sign $(-1)^{\sum_{c<a}k_c}$. Combining this with \eqref{eq:cm-column} gives the common sign $(-1)^{k_0}\prod_c\beta_c=\lambda(u)\prod_c\alpha_c$. The division recursion therefore gives the required exterior multiplication.

For ordinary lowering with argument $f(t)$, place the root $t$ last in the alternating numerator and take the residue against $f(t)/\prod_c(\beta_c B_c(t))$ by \cite[(2.3)]{Fcr}. This is well defined modulo $B_0$, since any change by a multiple of $B_0$ changes the Laurent series only by a polynomial. On a wedge of length $r$, converting deletion in the last position to contraction from the left contributes $(-1)^{r-1}$. Passing to signed lowering contributes $(-1)^{k_0+r-1}$. Together with the column and denominator signs this leaves $(-1)^{\sum_{c<a}k_c}$ on the summand at $a$. The remaining factors give exactly \eqref{eq:rank-contraction}.

Each power sum acts by summing the corresponding powers of the roots and adding the contributions of the frame vacua. Thus $m_\sigma$ intertwines the power sums on the bottom vector. Over the fraction field of $S_{\mathrm{ext}}$, the raising modes generate $T_\sigma$ from this vector by Lemma~\ref{lem:cm-resultants}. Indeed distinct letters have distinct parameters, even though one letter can have repeated roots. The commutator relations now give agreement on all vectors, and freeness of the ambient exterior algebra gives the identities over $S_{\mathrm{ext}}$.

Finally, a homogeneous alternating numerator of polynomial degree $l$ in dimension $d$ has internal degree
\[ 2l+\sum_j d_j-d^{\tr}Pd-\sum_h(a^h+b^h)\cdot d -\sum_{h<h'}\Omega(x_h^0,x_{h'}^0) . \]
Indeed, we divide by $\Delta_d$ and subtract the dimension in Proposition~\ref{prop:flag-word-quotient}. For the bottom vector of $T_\sigma$, an ordered pair of external roots of colors $j,k$ contributes $2P_{jk}-P_{jk}-P_{kj}=B_{jk}=-\Omega(\bcol_j,\bcol_k)$ to the degree. A root of color $j$ preceding frame $h$ contributes $(x_h^0)_j=-\Omega(\bcol_j,x_h^0)$, and the opposite order contributes its negative. This gives the degree of the bottom vector, including the extra degree for each external letter. Since the raising modes generate over the fraction field, the degrees agree on every wedge.
\end{proof}

\subsection{Comparison of the relations}

Write $W'$ for the product of the primed simples $S'(\phi_i(x_h^0))$ in the original frame order, with the same parameters. Let $T'_\sigma$ be the corresponding one-color word and $\mathcal Z'$ the intermediate quotient for the new seed. A slice $W_u$ corresponds to $W'_{Ru}$ by \eqref{eq:letter-mutation}. Using the bicharacter of \eqref{eq:slice-delta}, define
\[ \delta_\sigma=\prod_{a<c}\delta(u_a,u_c) . \]

\begin{prop}\label{prop:current-words}
The maps $\delta_\sigma A_{T_\sigma}:U(T_\sigma)\to T'_\sigma$ induce a graded isomorphism of one-color representations
\[ \Psi_{W,u}:U(W_u)\xrightarrow{\ \sim\ }W'_{Ru} . \]
The isomorphism intertwines all external power sums. It is defined over the frame ring and commutes with specialization. In particular each slice at zero is finite dimensional, even for an auxiliary word.
\end{prop}
\begin{proof}
On every $T_\sigma$ the series $\prod_a\rho_a$, the external power sums and the correction \eqref{eq:cm-C} are independent of the order. Thus we may apply $U$ to the surjection $\bigoplus_\sigma T_\sigma\to\mathcal Z$ from Lemma~\ref{lem:cm-ordered}. The new charges and power sums on each letter are those of Proposition~\ref{prop:rankword} by \eqref{eq:letter-mutation}. The constant shifts in \eqref{eq:slice-shift} agree because $R$ is an isometry. We first construct an isomorphism $\Psi^0:U(\mathcal Z)\to\mathcal Z'$ characterized for every order by
\begin{equation}\label{eq:cm-ordered-comparison}
 \Psi^0 U(m_\sigma)=m'_\sigma\,\delta_\sigma A_{T_\sigma}.
\end{equation}

\emph{Adjacent orders.} Over the fraction field of $S_{\mathrm{ext}}$, each $m_\sigma$ is an isomorphism onto the ambient exterior algebra. In fact the polynomial $\prod_a A_a$ from the first insertion position is a unit modulo $B_0$, since the parameters are independent and $p_as_a=0$ for all $a$. Also $d_\sigma\ne0$ and the ranks of the two exterior algebras agree.

Consider an order $\sigma$ with two adjacent letters $j,a$, the first an external occurrence of color $j$ at $z$, and let $\tilde\sigma$ interchange them. The transition $m_{\tilde\sigma}^{-1}m_\sigma$ sends the bottom vector of $T_\sigma$ to $d_\sigma/d_{\tilde\sigma}$ times the bottom vector of $T_{\tilde\sigma}$. The ratio of the products of forward factors, including $\chi_\sigma/\chi_{\tilde\sigma}$, is $\eps_j(Jx_a)(z-y_a)^{(x_a)_j}$. For a frame this follows from the two definitions of the forward factors. For another color $l$ the sign is $(-1)^{P_{lj}}$ from reversing the difference. For a second occurrence of $j$ it is $-1$ from $\chi_\sigma$. The remaining sign is $\lambda(u_a)^{m_j}\lambda_j^{k_a}$, so the ratio is exactly \eqref{eq:slice-alpha} on the bottom vector.

Thus $m_{\tilde\sigma}^{-1}m_\sigma$ agrees on the bottom vector with the interchange of Lemma~\ref{lem:slice-interchange} applied to these two letters. Since the raising modes generate the word from this vector over the fraction field, the two maps agree on the whole word. By Section~\ref{sec:current-natural} the interchange and its inverse require only $z-y_a$ to be invertible. The identity between the maps to $\mathcal Z$ holds over this localization by torsion-freeness.

\emph{Reflection.} By naturality of $a_X$ and the normalization $A_X a_X(t_X)=o_{X'}$, the scalar relating the top vectors under the original transition also relates the bottom vectors under the reflected transition. Lemma~\ref{lem:slice-interchange} gives exactly the factor $\delta_\sigma/\delta_{\tilde\sigma}$ needed to recover the primed transition. Thus the maps $\Psi^0$ prescribed by \eqref{eq:cm-ordered-comparison} for the two adjacent orders agree on the bottom vector and hence, by generation, on every vector. Such interchanges connect all orders preserving frame order. Over the fraction field the two surjections from the direct sum of reflected words therefore have the same kernel.

Both codomains are torsion-free over $S_{\mathrm{ext}}$. For $\mathcal Z'$ this follows from \eqref{eq:current-Z}. For $U(\mathcal Z)$ it follows from the free exterior factor or the split idempotent of Proposition~\ref{prop:rankreflection}. Each kernel is thus the inverse image of its extension to the fraction field. Equality of the kernels over $S_{\mathrm{ext}}$ gives the required $\Psi^0$. The transition squares commute over the individual localizations as well.

\emph{The remaining relations.} By exactness, $U$ takes the sum of the images for orders ending in external letters to the corresponding sum on the primed side. Permuting the external roots within each color changes $\chi_\sigma$ by the same sign on both sides and leaves $\delta_\sigma$ unchanged. The comparison therefore commutes with these permutations. The alternating idempotent on the quotient by the tail relations preserves the series and correction, so we can restrict the comparison to the alternating summands. The resulting modules are free over the frame ring by Proposition~\ref{prop:flag-word-quotient}. Since $\Psi^0$ and its inverse are defined over the ring, the induced maps commute with base change. Finiteness at zero follows from the bound on the moving roots after \eqref{eq:current-Z} and the finite dimension at each exponent.
\end{proof}

\begin{example}\label{ex:cm-path}
Mutate $1\to2\to3$ at $2$, and take one root $z$ of color $1$, one root $y$ of color $3$ and no frames. In the intermediate quotient, before imposing the external tail relations, each of the orders $1,3$ and $3,1$ gives a single column in \eqref{eq:cm-column}. Modulo $t-z$ these columns are $-(t-y)$ and $-1$, respectively, so their ratio is $z-y$. After mutation the ratio of the two coefficients $d'_\sigma$ of the bottom vectors is $-(z-y)$ by \eqref{eq:current-m}. The sign in \eqref{eq:slice-delta} accounts for the difference. If we add $3\to1$ to the original quiver, the second column acquires the factor $y-z$. Both ratios are then $-1$, since the opposite arrows between $1$ and $3$ cancel under mutation.
\end{example}

\section{Transport of the external modes}\label{sec:current-descent}

The comparison $\Psi_{W,u}$ of Proposition~\ref{prop:current-words} intertwines the operators at $i$ after reflection. We show that it also transports the two maps in Lemma~\ref{lem:external-current-maps} for every external color. By Proposition~\ref{prop:slice-detection} this suffices to transport subobjects and intertwiners.

\subsection{Adjoining a letter}

Let $\mathcal Y_u$ be the quotient of $\mathcal Z$ in \eqref{eq:current-Z} by the remaining tail relations. At this stage the external roots are individually numbered and their differences need not be invertible. Let $\alt_{\mathrm{ext}}$ be the unnormalized alternating sum over permutations within the external colors. For each order $\sigma$, let $\widetilde m_\sigma$ be the composite of $m_\sigma$ with the quotient map. We use the two families of maps
\[ \widetilde m_\sigma:T_\sigma\longrightarrow\mathcal Y_u,\qquad M_\sigma=\alt_{\mathrm{ext}}\widetilde m_\sigma:T_\sigma\longrightarrow W_u . \]
Each family is jointly surjective. Multiplication by an individual root need not preserve the alternating summand, but the one-color currents, external power sums, series and corrections commute with alternation.

We use the same notation after setting the frame parameters to zero. On this fiber every external root acts nilpotently on $\mathcal Y_u$ by Lemma~\ref{lem:cm-anni}. Thus the maps above factor through finite-dimensional words obtained by dividing the coefficient rings by sufficiently high powers of the individual roots. In calculations requiring inversion of root differences we first work over the polynomial rings. We truncate only after extracting the required coefficients.

Let $A=\CC[z]/(z^N)$ with $N$ sufficiently large for Lemma~\ref{lem:external-current-maps} in both seeds. At zero frame parameters, adjoining a letter of external color $j$ gives isomorphisms
\begin{align*}
 \Psi^L_{j,u}:U(T_j(A)W_u)&\xrightarrow{\ \sim\ }T'_j(A)W'_{Ru},\\
 \Psi^R_{u,j}:U(W_uT_j(A^*))&\xrightarrow{\ \sim\ }W'_{Ru}T'_j(A^*).
\end{align*}
To define these maps use \eqref{eq:cm-ordered-comparison} for the order enlarged by the new letter. Its sign $\delta_\sigma$ acquires a factor $\delta(v_j,u)$ on the left or $\delta(u,v_j)$ on the right. These factors are independent of the order of the other letters by multiplicativity. By Corollary~\ref{cor:rank-natural} these maps descend to the quotient and respect invariant subspaces and intertwiners. The construction also applies to $\mathcal Y_u$ and to a new letter over the polynomial ring $\CC[z]$.

\begin{lem}\label{lem:current-edges}
At zero frame parameters, reflection intertwines the maps of Lemma~\ref{lem:external-current-maps} for each external color $j$. More precisely, with primes for the new seed and the shifts of that lemma understood, we have
\begin{align*}
 \Psi_{W,u+v_j}\, U(e_j^u)&=(e'_j)^{Ru}\,\Psi^L_{j,u},\\
 \Psi^R_{u,j}\, U(f_j^u)&=(f'_j)^{Ru}\,\Psi_{W,u+v_j}.
\end{align*}
\end{lem}
\begin{proof}
\emph{Insertion.} Place a new occurrence of $j$ before $\sigma$ and give it index $1$ in its color. On the bottom vector of the new letter the multiplier relating $d_{j\sigma}$ to $d_\sigma$ in \eqref{eq:current-m} is $\lambda(u)^{m_j}$ times the forward factors from this occurrence. Each column of \eqref{eq:cm-column} for the original order acquires the factor $\beta_j B_j(t)=(z-t)^{s_j}$. These are the factors in the insertion formula of \cite[Section~2]{Fcr}, including the raising sign from the frames and the sign in \eqref{eq:slice-external}.

Alternating in the original roots and then summing with signs over the possible positions of the new root gives the full alternation, by decomposition into cosets. Thus $M_{j\sigma}$ agrees with $e_j^u\circ(T_j M_\sigma)$, where $T_j M_\sigma$ denotes the left product of $M_\sigma$ with $T_j$ and we suppress the grading shift. By \eqref{eq:slice-vac} it suffices to check this equality on $\im\iota$.

The calculation starts with $z$ independent. At zero frame parameters the map factors through $A$ by the bound on the external modes, since the raising modes generate the product from $\im\iota$. The comparisons commute with the coefficient quotient, proving the first identity.

\emph{Deletion of a specified occurrence.} We make the numerator calculation over the frame ring, before taking the fiber at the origin. Suppose that color $j$ occurs $d_j>0$ times in an order $\sigma$ for $u+v_j$. If there is no such occurrence, the slice at $u$ is zero and the lowering identity is automatic. Choose the occurrence $a=(j,l)$ and write $z=y_a$. Move $a$ to the end by the adjacent interchanges in the proof of Proposition~\ref{prop:current-words}. Write the resulting order as $\tau a$, where $\tau$ preserves the order of the remaining letters. This gives $I_a:T_\sigma\to T_\tau T_j(z)$ after inverting only the differences $z-y_c$ with the other letters. The grading includes the extra degree one for $a$.

Let $k_0=\sum_{c\in\tau}k_c$ and let $r$ be the number of moving roots $t_1,\dots,t_r$. Set $B_\tau(t)=\prod_{c\in\tau}B_c(t)$. We define $\mathcal D_a$ on numerators for $\sigma$ that alternate in the moving roots. First reduce each moving variable modulo $B_\tau$, then divide by
\begin{equation}\label{eq:cm-delete-denom}
 \prod_{c\in\tau}D_{ca}\ \prod_{p=1}^r(t_p-z)^{p_j}.
\end{equation}
This is the product of the factors for arrows entering $a$ in the deletion formula \cite[(2.3)]{Fcr}. We expand at $z=\infty$. Since $B_\tau$ divides $B_0=B_\tau B_a$ and is independent of $z$, reduction is well defined on the ambient exterior algebra in \eqref{eq:current-Z} and commutes with coefficient extraction in $z$.

We claim that, in the ambient exterior algebra for $\tau$ with Laurent series coefficients,
\begin{equation}\label{eq:cm-delete-one}
 \mathcal D_a m_\sigma
   =(-1)^{d_j-l}\lambda_j^{k_0+r}\,m_\tau\varpi I_a .
\end{equation}
Here the projection $\varpi$ takes the coefficient of the bottom vector of the last letter. In the exterior coordinates of Section~\ref{sec:cm-rankwords} it is the exterior power of the projection forgetting the last summand. Indeed this projection commutes with the raising modes by Lemma~\ref{lem:cm-wedge}, since the recursion on the preceding letters is unchanged. It agrees with $\varpi$ on the bottom vector, and $\varpi$ commutes with the raising modes by \eqref{eq:cm-last}. These modes generate the product from this vector over the fraction field by Lemma~\ref{lem:cm-resultants}. Both maps have polynomial matrices and hence agree at every specialization.

By construction $m_\sigma=m_{\tau a}I_a$ after inverting the indicated differences. The ratio $d_{\tau a}/d_\tau$ of the coefficients of the bottom vectors is
\[ (-1)^{d_j-l}\lambda_j^{k_0}\prod_{c\in\tau}D_{ca}, \]
since $\chi_{\tau a}/\chi_\tau=(-1)^{d_j-l}$. Each preceding column in \eqref{eq:cm-column} acquires the factor $\beta_a(-1)^{m_j}A_j(t)=\lambda_j(t-z)^{p_j}$. A column from the last letter contains $B_\tau(t)$, so reduction kills it. Division by \eqref{eq:cm-delete-denom} now gives \eqref{eq:cm-delete-one}.

\emph{Independence of the numerator.} Every Laurent coefficient on the right of \eqref{eq:cm-delete-one} lies in the intermediate quotient $\mathcal Z$ for the shorter order $\tau$. This quotient embeds in its ambient exterior algebra over the polynomial ring. Hence the left side determines those coefficients independently of how the numerator is written as a sum of elements in the images of the $m_\sigma$. The coefficients of negative powers of $z$ descend further to $\mathcal Y_u$. In fact, if $\sigma$ ends in another external root, then $\tau$ still ends in that root, so the remaining tail relations set the entire image of $m_\tau$ to zero. If $\sigma$ ends in $a$, then $I_a$ is the identity and the right side is polynomial in $z$. These are all the remaining relations. We may now specialize the resulting coefficient maps to zero frame parameters. This argument does not require the embedding of $\mathcal Z$ to remain injective on a fiber.

Expanding the alternating sum according to the occurrence occupying the last position of color $j$ contributes $(-1)^{d_j-l}$ a second time. The two signs cancel. Thus we sum over $a$ with coefficient $+1$, and the factor $\lambda_j^{k_0+r}$ is the lowering sign in \eqref{eq:slice-external}.

\emph{Taking residues.} At zero frame parameters form the free $\CC[z]$-module $L=\mathcal Y_u T_j(z)$ in the bases for right products of Section~\ref{sec:current-natural}. Compose $I_a$ with the right product of $\widetilde m_\tau$ and the identity, keeping the entire last letter. Every $y_c$ for $c\ne a$ now acts nilpotently on the preceding factor, so each $1/(z-y_c)$ has a finite expansion in negative powers of $z$. The map therefore takes values in $z^{-N}L$ for sufficiently large $N$. Indeed there are finitely many exterior basis vectors and polynomial multipliers introduce no new denominators. Increase $N$ to cover all orders in both seeds.

The residue pairing gives an isomorphism
\[ z^{-N}\CC[z]/\CC[z]\longrightarrow A^*,\qquad v(z)\longmapsto\big(g\mapsto [z^{-1}]g(z)v(z)\big). \]
It is $\CC[z]$-linear of degree two, since $z^{-p-1}$ maps to the dual of $z^p$. The matrices for the action on the last letter are polynomial in $z$, so $z^{-N}L/L$ identifies up to shift with $\mathcal Y_u T_j(A^*)$. The external occurrence contributes one degree, whereas the residue map raises the degree by two. We therefore obtain the shift $q^{-1}$ in Lemma~\ref{lem:external-current-maps}. At this stage $z^N$ acts by zero and sufficiently high powers of the other roots act by zero through $\mathcal Y_u$. Hence the map factors through a common finite truncation of the original coefficient rings. Alternate in the remaining external roots and sum over $a$. By \eqref{eq:cm-delete-one} and the sign cancellation, the result has the same composite with $\varpi$ as $f_j^u M_\sigma$. It equals that map by \eqref{eq:slice-vac}.

To check reflection, let $D_a:T_\sigma\to z^{-N}L/L$ be the composite just constructed from $I_a$ before alternation. Write $\overline\Psi^R$ for the map on the quotients induced by the right comparison for $\mathcal Y_u$. We claim that the following square commutes.
\[
\begin{array}{ccc}
 U(T_\sigma)&\xrightarrow{\ U(D_a)\ }& U(z^{-N}L/L)\\
 {\scriptstyle\delta_\sigma A_{T_\sigma}}\downarrow&&\downarrow{\scriptstyle\overline\Psi^R}\\
 T'_\sigma&\xrightarrow{\ D'_a\ }& z^{-N}L'/L'
\end{array}
\]
Before taking residues, the transition square commutes after inverting the differences $z-y_c$, by Proposition~\ref{prop:current-words}. Passing to $\mathcal Y_u$ gives commutativity over $\CC[z,z^{-1}]$. The comparison for the last letter is an isomorphism over $\CC[z]$, so torsion-freeness gives the identity with values in $z^{-N}L'$. The functor $U$ uses a free exterior factor or a split idempotent. It therefore preserves the inclusion $L\subset z^{-N}L$ and the quotient by $L$, proving the claim. Alternation and summation preserve the identity. Joint surjectivity of the $M_\sigma$ proves the second assertion.
\end{proof}

\begin{example}
Let $j$ be an isolated vertex of the mutable quiver. Add one framing line with two arrows to $j$ and no other framing arrows. In dimension two at $j$ the numerator $x_2-x_1$ is the alternation of $x_2$. Deletion with $F_{j,1}$ gives $[z^{-2}](z-x)/z^2=-x$, with $x$ the remaining root. If we compute with ordered roots, only the occurrence initially labeled $1$ contributes to the coefficient of $z^{-2}$. Moving it past the other occurrence gives the minus sign.
\end{example}

\subsection{Descent to arbitrary representations}

\begin{prop}\label{prop:cm-abelian}
The slice comparisons define an exact graded equivalence $\mathsf M_i:\mathcal R^{\mathrm{pres}}(E,\Omega)\to\mathcal R^{\mathrm{pres}}(E',\Omega')$ carrying $W$ to $W'$ on words. It restricts to an equivalence $\cur\to\curp$.
\end{prop}
\begin{proof}
For an invariant subspace $K\subseteq W$, let $K_u$ be its slice of grade $u$. At grade $Ru$ in $W'$ take the subspace
\[ K'_{Ru}=\Psi_{W,u}\big(U(K_u)\big) . \]
At zero frame parameters we can take the coefficient algebra on a slice to be the polynomial algebra in the external power sums. The series and the correction \eqref{eq:cm-C} are determined by those operators and the grade. Thus Proposition~\ref{prop:rankreflection} applies to all the slice subobjects. By Lemma~\ref{lem:current-edges} and the subspace assertion of Corollary~\ref{cor:rank-natural}, the two inclusions of Proposition~\ref{prop:slice-detection} hold for $K$ exactly when they hold for $K'$. Indeed, exactness and faithfulness of $U$ make vanishing of each composite in the proof of that proposition equivalent to vanishing of its image.

Conversely, take an invariant subspace of $W'$. The slice equivalences induce bijections on subobjects, so this determines a unique subobject in each $W_u$. The same tests show that these subobjects form an invariant subspace of $W$. The correspondence preserves sums and intersections, since it and its inverse preserve inclusions. For finite sums of shifted words we take direct sums of the slice comparisons, using a common annihilator bound for each pair of adjacent slices. For $C/A$ we use the subobjects between $A$ and $C$.

Let $M,N$ be two such subquotients. A family of one-color intertwiners $\lambda_u:M_u\to N_u$ respecting the external power sums defines a current morphism precisely when its graph in $M\oplus N$ is invariant. Each slice of the graph is the image of $(1,\lambda_u)$. Since $U$ is additive and exact, the corresponding primed slice is the graph of $U(\lambda_u)$ in the comparison coordinates. Conversely, the slice equivalences lift the components of any primed intertwiner uniquely, and invariance of the primed graph implies invariance of the lifted graph. This proves full faithfulness. Composition is computed on slices. In particular, applying the construction to the identity map of an object presented in two ways gives a canonical isomorphism between its two images, and these identifications are compatible with composition. Exactness and compatibility with grading shifts hold on each slice.

Since $\phi_i$ is bijective, every primed word is $W'$ for some $W$. The correspondence of subquotients therefore gives essential surjectivity on presented objects. At zero parameters every slice of a presenting word is finite dimensional by Proposition~\ref{prop:current-words}. The grade correspondence $u\mapsto Ru$ is bijective and $U$ detects zero, so an object has only finitely many nonzero slices if and only if its image does. Lemma~\ref{lem:cm-present} in the two seeds now gives the claimed restriction.
\end{proof}

\subsection{The action on a representation}

Let $M$ be finite dimensional, with slices $X_u$. The slice of $\mathsf M_i M$ at $Ru$ is $U(X_u)$. We keep the external power sums and use Proposition~\ref{prop:rankreflection} for the power sums and signed modes at $i$, with correction \eqref{eq:cm-C} at zero. On the reflected space of one-color charge $k'$, the exponent is $Ru+k'b'$. Thus the ordinary modes there are $E'_i=\lambda'(Ru)e'$ and $F'_i=(-1)^{k'-1}f'$.

For an external color $j$, descend the two comparisons $\Psi^L_{j,u},\Psi^R_{u,j}$ to the subquotients in a presentation of $M$, using Corollary~\ref{cor:rank-natural}. On the right of each comparison use the inverse of the induced slice comparison $\Psi_{W,u}$ on the factor coming from $M$. This gives isomorphisms
\begin{align*}
 P^L&:U(T_j(A)X_u)\longrightarrow T'_j(A)U(X_u),\\
 P^R&:U(X_u T_j(A^*))\longrightarrow U(X_u)T'_j(A^*).
\end{align*}
In the coordinates just described the maps for the primed object are
\[ (e'_j)^{Ru}=U(e_j^u)(P^L)^{-1},\qquad (f'_j)^{Ru}=P^R U(f_j^u) . \]
To recover the individual modes, we use \eqref{eq:slice-external} in the primed seed. We precompose the raising map with $\iota$ and postcompose the lowering map with $\varpi$. The identities of Lemma~\ref{lem:current-edges} descend by exactness, and the graph argument proves independence of the presentation in these slice coordinates. Since $M$ has finitely many nonzero slices, a single bound $N$ for the coefficient rings suffices.

\section{Compatibility with fusion}\label{sec:cm-fusion}

Proposition~\ref{prop:cm-abelian} gives an equivalence on subquotients of words. To make it monoidal we must show that the comparison on a concatenated word respects products of subobjects and intertwiners. We first separate the two groups of frames and relate the restriction maps for the full category and for a single color. The subbundle theorem for fusion will then let us specialize the two groups to the same parameter. We write $\Psi_W$ for the collection of maps $\Psi_{W,u}$.

\subsection{The signed restriction}

Let $W,Y$ be two groups of frames with all differences of parameters between the groups invertible. We write $s_{W,Y}$ for normalized restriction in the full current category. Fix grades $u,v$ of the groups. On the summand where the first group has one-color charge $k$ define the \emph{signed restriction} by
\[ \widehat s_{W,Y}=\lambda(v)^k s_{W,Y}. \]
In these coordinates the slice of the product has the one-color split action \eqref{eq:rank-split} with shift \eqref{eq:slice-shift}. In \eqref{eq:cm-split} raising in the first group increases $k$ by one, so the sign changes the coefficient from $\lambda(u+v)$ to $\lambda(u)$. For lowering in the first group the same sign removes the factor $\lambda(v)$ in the series of the second group. For a change in the second group the restriction sign is constant. The raising term has multiplier $(-1)^k\rho_u$. The ordinary lowering term is unchanged, so on passing to the Clifford modes its sign is $(-1)^k$, the ratio of the total charge sign to the sign on the second factor. The power sums and the corrections add.

We use $\boxtimes$ for the tensor product of the underlying spaces of two separated groups, equipped with this action and grading. For a pair $T_\tau,T_\gamma$ of ordered one-color words, let $s^{(1)}_{\tau,\gamma}:T_\tau T_\gamma\to T_\tau\boxtimes T_\gamma$ denote one-color normalized restriction. It uses the least charges of the letters and hence already includes their charge signs.

\begin{lem}\label{lem:cm-cut}
In the coordinates given by the signed restrictions $\widehat s_{W,Y}$ and $\widehat s_{W',Y'}$, the map $\Psi_{WY}$ carries the reflection of the summand of grades $u,v$ onto the summand of grades $Ru,Rv$. There it is the comparison induced by the ordered one-color presentations of the two groups, multiplied by $\delta(u,v)$. It respects products of invariant graded subspaces and products of one-color intertwiners in the sense of Section~\ref{sec:current-natural}. These statements hold even when parameters within a group coincide.
\end{lem}
\begin{proof}
\emph{Distributing the external roots.} Fix the multiplicities of each external color in $W$ and $Y$. Within each color assign the smaller indices to $W$. Let $\tau,\gamma$ order the frames and external roots of the respective groups. Treat their variables as independent and invert all differences across the cut. Write
\[ k_W=\sum_{a\in\tau} k_a,\qquad \beta_W=\prod_{a\in\tau}\beta_a,\qquad c_Y=\sum_{h\in Y}Jx_h^0,\qquad D_\times=\prod_{a\in\tau,\,c\in\gamma}D_{ac}. \]
The sum for $c_Y$ is over frames only. Define $\mathfrak b_W(t)=\prod_{a\in\tau}B_a(t)$ and $\mathfrak a_Y(t)=\prod_{c\in\gamma}A_c(t)$, and define $\mathfrak b_Y,\mathfrak a_W$ by interchanging the groups. Thus $\mathfrak b_W\mathfrak b_Y$ is the polynomial $B_0$ for the concatenation.

The Chinese remainder decomposition modulo $\mathfrak b_W\mathfrak b_Y$ distributes the moving variables between the two groups. On the exterior power we evaluate in two lists of roots, first the $r$ roots $X$ in $W$ and then the $l$ roots $Z$ in $Y$. We reduce each list modulo the corresponding monic polynomial. We multiply the resulting component by
\begin{equation}\label{eq:cm-cut-factor}
 \frac{\lambda(v)^{k_W+r}\eps_i(c_Y)^r\beta_W^l}
      {D_\times\prod_{x\in X}\mathfrak a_Y(x)\prod_{z\in Z}\mathfrak b_W(z)} .
\end{equation}
Call the resulting map on the ambient exterior algebras $S_{\tau,\gamma}$. Its denominators are units under the present localization.

We verify that \eqref{eq:cm-cut-factor} is the signed normalized restriction on numerators before alternation. In the restriction formula of \cite[(4.1) and Section~5]{Fcr}, the mixed Vandermondes cancel those coming from division by $\Delta_d$. The factors involving only external roots and frames are $D_\times$ in the denominator, including the signs contributed by the external roots in $W$ and the frame charges in $Y$. A moving root $x$ in $W$ gives $\mathfrak a_Y(x)$ in the denominator and the sign $\eps_i(c_Y)$. A moving root $z$ in $Y$ gives $\beta_W \mathfrak b_W(z)$ in the denominator, since an external root $y_a$ before it contributes $(y_a-z)^{s_a}$. Finally $k=k_W+r$. This gives exactly \eqref{eq:cm-cut-factor}.

\emph{Comparison on ordered words.} Before imposing the relations for orders ending in external roots we have
\begin{equation}\label{eq:cm-cut-ordered}
 S_{\tau,\gamma}m_{\tau\gamma}=(m_\tau\otimes m_\gamma)s^{(1)}_{\tau,\gamma}.
\end{equation}
On the bottom vector the extra factor $\lambda(v)^{k_W}D_\times$ in $d_{\tau\gamma}$ cancels against the factor in \eqref{eq:cm-cut-factor}. The sign $\chi_{\tau\gamma}$ is $\chi_\tau\chi_\gamma$ by our numbering of the roots. Adding a moving root $x$ in $W$ multiplies \eqref{eq:cm-cut-factor} by $\lambda(v)\eps_i(c_Y)/\mathfrak a_Y(x)$. This converts the raising multiplier of Lemma~\ref{lem:cm-ordered} for the full word into that for $W$. For a moving root $z$ in $Y$ the factor is $\beta_W/\mathfrak b_W(z)$, with an additional exterior sign $(-1)^r$ from passing the $r$ roots in $W$. Since $\prod_{a\in\tau}\alpha_a\beta_a=(-1)^{k_W}\lambda(u)$, the result is $(-1)^{k_W+r}(\mathfrak a_W/\mathfrak b_W)(z)$ times the raising multiplier for $Y$. This is \eqref{eq:rank-split}. Generation over the fraction field proves \eqref{eq:cm-cut-ordered}. Both maps take values in a free ambient module with only mixed differences inverted. The identity therefore holds before we specialize parameters within either group or impose the remaining tail relations.

\emph{Passing to the frame groups.} We now invert only the differences between frame parameters in distinct groups. To isolate one assignment of roots under alternation, choose $N$ as in Lemma~\ref{lem:cm-anni} for both seeds, both groups and their concatenation. At a fixed total grade there are only finitely many distributions of the external roots, so we can use a single $N$. Set
\[ D_W^{\mathrm{fr}}(z)=\prod_{h\in W}(z-y_h)^N,\qquad D_Y^{\mathrm{fr}}(z)=\prod_{h\in Y}(z-y_h)^N . \]
These polynomials are coprime. Choose $e_W(z)$ congruent to $1$ modulo $D_W^{\mathrm{fr}}$ and to $0$ modulo $D_Y^{\mathrm{fr}}$, and set $e_Y=1-e_W$. Let $e_{\tau,\gamma}$ be the product of $e_W(y_a)$ for the external roots in $\tau$ and $e_Y(y_c)$ for those in $\gamma$.

Multiply by $e_{\tau,\gamma}$ on $T_{\tau\gamma}$ before restriction and alternation. This multiplication becomes a projector modulo the annihilating polynomials of Lemma~\ref{lem:cm-anni}, by the two congruences. We check its effect before dividing by the Vandermondes within each group. An ordered numerator restricts to a multiple of the product of the two generators for the induced orders. In the quotients of the two groups before alternation, all differences across the cut are units. If a permutation assigns a root in $\tau$ to $Y$, its factor $e_W$ vanishes by Lemma~\ref{lem:cm-anni}. The same holds for a root in $\gamma$ assigned to $W$. The surviving terms are exactly the two independent alternating sums, with no factorial since alternation is unnormalized. Thus \eqref{eq:cm-cut-ordered} gives
\begin{equation}\label{eq:cm-cut-test}
 \widehat s_{W,Y} M_{\tau\gamma} e_{\tau,\gamma}
       =(M_\tau\otimes M_\gamma)s^{(1)}_{\tau,\gamma}.
\end{equation}
Here $M_\sigma$ denotes the ordered map of Section~\ref{sec:current-descent} over the frame ring. To justify reducing the moving roots in this computation, consider a numerator alternating in those roots. If one wedge entry is divisible by $\mathfrak b_W$ in $W$ or by $\mathfrak b_Y$ in $Y$, the wedge vanishes by the relation for orders ending in a moving root, as in \eqref{eq:current-Z}. Indeed, the cut separating a single moving root gives the corresponding polynomial up to sign.

In \eqref{eq:cm-cut-test} the right side factors through coefficient modules obtained by imposing $D_W^{\mathrm{fr}}$ or $D_Y^{\mathrm{fr}}$ on each assigned variable. Both $D_W^{\mathrm{fr}}e_W$ and $D_Y^{\mathrm{fr}}e_Y$ are multiples of $D_W^{\mathrm{fr}}D_Y^{\mathrm{fr}}$, which annihilates the ordered image in each external variable by Lemma~\ref{lem:cm-anni}. The two maps $M_\tau,M_\gamma$ factor through the assigned modules before alternation, and the one-color restriction is linear over the coefficient ring. The coprime relations make every mixed difference invertible on these modules. Thus \eqref{eq:cm-cut-test} holds over the localized frame ring, the other summands on the left vanish, and we can specialize the parameters within each group. The maps on the right are jointly surjective as $\tau,\gamma$ vary, by the surjectivity of the ordered presentations and invertibility of the one-color restrictions.

\emph{Reflection and naturality.} The polynomials $e_{\tau,\gamma}$ use the same external variables in both seeds. Reflection commutes with multiplication by them on each ordered word. Apply $U$ to \eqref{eq:cm-cut-test} and compare with the primed identity by Proposition~\ref{prop:current-words}. On the summand indexed by the concatenated order $\tau\gamma$, the resulting map between the split spaces is induced by
\[ \delta_{\tau\gamma}\, (s^{(1)}_{\tau,\gamma})'\, A_{T_{\tau\gamma}}\, U(s^{(1)}_{\tau,\gamma})^{-1}. \]
The internal factors of $\delta_{\tau\gamma}=\delta_\tau\delta_\gamma\delta(u,v)$ are those already used in $\Psi_W,\Psi_Y$. The remaining factor is independent of the orders. Joint surjectivity proves the claimed identification. For naturality use Corollary~\ref{cor:rank-natural} on the assigned coefficient modules. Indeed, a high power of $D_W^{\mathrm{fr}}$ annihilates the modes of each ordered word for $W$. The raising and lowering arguments in Lemma~\ref{lem:cm-wedge} can be reduced modulo the product of the source polynomials, and every source root satisfies the assigned relation. The same holds for $Y$ and for the reflected words. When the groups are separated, we can therefore compute the scalar remainders in the proof of Lemma~\ref{lem:one-letter-natural} modulo these annihilating polynomials. In particular, when each group is translated by a single parameter, its external roots differ from that parameter by nilpotents. Besides the gradings and the one-color modes, the intertwiners must preserve the series, corrections and power sums in each group. They need not preserve individual root labels.
\end{proof}

\subsection{Specialization and coherence}

\begin{prop}\label{prop:cm-monoidal}
Concatenating presentations gives the equivalence $\mathsf M_i$ of Proposition~\ref{prop:cm-abelian} a graded monoidal structure.
\end{prop}
\begin{proof}
We first translate all frames of $W$ by a common parameter. Under \eqref{eq:cm-translate}, the comparison for this family is the translate of $\Psi_W$. To see this, translate all roots, including the moving roots, by the same amount. The factors in $D_\sigma$ depend only on differences of roots and frame parameters. Remainders, polynomial parts at infinity and residue pairings commute with the substitution. On the spaces of polynomials indexing the low modes the substitution has a triangular matrix with ones on the diagonal in the monomial basis. Thus translation preserves the top and bottom vectors used to normalize the comparisons in Proposition~\ref{prop:rankword}. The power-sum assertion is Lemma~\ref{lem:cm-translation}. The resulting identifications commute with the ordered maps and descend to the quotient. They apply to arbitrary translated subspaces and maps by the construction in Proposition~\ref{prop:cm-abelian}.

Let $K\subseteq W$, $L\subseteq Y$ be invariant graded subspaces. Translate the two groups by independent parameters, using one parameter for each group. On each exponent space the product $KL$ is a subbundle of $WY$ by \cite[Theorem~6.2]{Fcr}. The same holds on each slice, since only finitely many exponents occur there. Applying $U$ preserves this property. Both the subspace and the quotient remain locally free, by the exterior factor or split idempotent in Proposition~\ref{prop:rankreflection}. Inside $W'Y'$ we can therefore compare the subbundles $\Psi_{WY} U(KL)$ and $K'L'$, with the prime denoting the subspace constructed in Proposition~\ref{prop:cm-abelian}.

By Lemma~\ref{lem:cm-cut} these subbundles agree when the two parameters are distinct. The maps from each to the locally free quotient by the other vanish on that dense open set, so they vanish everywhere. The fibers at the origin are therefore equal. The same argument applied to direct sums and graphs gives the equality for maps. For instance, adjoining the second factor to the graph of a map in the first variable gives the graph of its product with the identity by additivity and exactness. Now work in the fiber at the origin. For $A\subseteq C\subseteq W$ and $B_0\subseteq D\subseteq Y$ we use the presentation of \cite[Proposition~6.3]{Fcr} in the concatenated word,
\[ (C/A)(D/B_0)=CD/(AD+CB_0) . \]

Consequently $\mathsf M_i(M)\mathsf M_i(N)$ and $\mathsf M_i(MN)$ have a common presentation in the primed word. The identity on this subquotient defines the tensor isomorphism. The graph argument gives naturality. Applied to identities between different presentations, it gives independence of the presentations. Since we concatenate shifted words, the tensor isomorphism respects grading shifts on either factor. For three factors both composites use the comparison for the same concatenated word. Given presentations $C_j/A_j$, $j=1,2,3$, both parenthesizations give the quotient of $C_1 C_2 C_3$ by $A_1 C_2 C_3+C_1 A_2 C_3+C_1 C_2 A_3$. The associators identify these quotients as in \cite[Section~6]{Fcr}. The signs agree because
\[ \delta(u,v)\delta(u+v,w)=\delta(v,w)\delta(u,v+w). \]
The empty word has identity comparison and the signs with grade zero are one. This verifies the associativity and unit axioms.
\end{proof}

\subsection{Independence of the sign choice}

\begin{prop}\label{prop:cm-sign}
Any two choices of $\delta$ in \eqref{eq:slice-delta} with trivial commutator on $\ker J\times\ker J$ give monoidally isomorphic mutation functors.
\end{prop}
\begin{proof}
Let $\widetilde\delta$ be the second choice and $D=\widetilde\delta/\delta$. The ratio is a symmetric bicharacter. Indeed its commutator is trivial on $\ker J\times\ker J$ and whenever one argument is a $v_j$, by \eqref{eq:slice-delta}. The decomposition of $G$ in Section~\ref{sec:current-slices} allows us to choose an ordered basis $(g_a)_a$ containing all the $v_j$. For $u=\sum_a n_a g_a$ set
\[ \xi(u)=\prod_a D(g_a,g_a)^{\binom{n_a}{2}}\prod_{a<c}D(g_a,g_c)^{n_a n_c} . \]
Then $\xi(v_j)=1$ and $\xi(u+v)=D(u,v)\xi(u)\xi(v)$. In an order $\sigma$ of grade $u$ the ratio $\widetilde\delta_\sigma/\delta_\sigma$ therefore equals $\xi(u)d_W$, where $d_W=\prod_{h\in W}\xi(u_h)^{-1}$ involves only the frame grades. It follows from Proposition~\ref{prop:current-words} that
\[ \widetilde\Psi_{W,u}=\xi(u)d_W\Psi_{W,u}. \]
On a direct sum of shifted words, multiplication by $d_W$ on each primed word carries each subspace obtained using $\delta$ to the corresponding subspace obtained using $\widetilde\delta$. Indeed the extra factor $\xi(u)$ is common to the whole slice. This gives isomorphisms on subquotients. Applying the assertion to graphs proves naturality, including independence of the chosen presentations. Since $d_{WY}=d_Wd_Y$ and $d_{\varnothing}=1$, the isomorphism is monoidal by the concatenation description in Proposition~\ref{prop:cm-monoidal}.
\end{proof}

\section{The quantum coordinate change}\label{sec:cm-chars}

It remains to identify the effect of reflection on characters. The two terms of the exchange relation give rise to quantum binomial coefficients. We recover these coefficients as the graded dimensions of the exterior powers of the space spanned by the low modes.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:currentmutation}]
Propositions~\ref{prop:cm-abelian} and~\ref{prop:cm-monoidal} give the graded monoidal equivalence. For a single frame the comparison in Proposition~\ref{prop:current-words} gives $S(x)\mapsto S'(\phi_i(x))$, with the vacuum of the image in degree zero. Here $S'$ denotes the simple for the primed pair. By Proposition~\ref{prop:current-simple} these are all normalized simples.

Fix a slice of grade $u$ and write $w=u_i$. For $w\ge0$, a homogeneous basis vector of degree $s$ at exponent $u+kb$ contributes
\begin{equation}\label{eq:cm-positive}
 q^s\sum_{I\subseteq\{0,\ldots,w-1\}}
 q^{\sum_{a\in I}(2a+1-w)}X'^{Ru+(|I|-k)b'}
\end{equation}
to the reflected character. Each subset $I$ indexes an exterior product of low modes, one of degree $2a+1-w$ for each $a\in I$. The new charge of the corresponding vector is $|I|-k$.

The exponents $Re_i$ and $Re_i+b'$ of the two monomials in \eqref{eq:cm-exchange} have pairing $-1$. Expand the $w$-th power of their sum, numbering the factors from the right starting at zero. Choose the second term at precisely the positions $a\in I$. For each $a\in I$ count $+1$ for every position to its right and $-1$ for every position to its left. This gives $a-(w-1-a)$. For two positions in $I$ the contributions cancel. For a pair with exactly one position in $I$, the contribution is the pairing of the exponents in that order. Summing over $I$ therefore gives the exponent of $q$.

Write $y=u+kb-we_i$. Since $y_i=0$, we have $Ry=y$ and $\Omega'(y,b')=0$. Hence all terms in the expansion have the same pairing with $y$, namely $\Omega(y,we_i)$ by \eqref{eq:linear-mutation}. Multiplication on the left by $q^{s-\Omega(y,we_i)}X'^y$ now gives \eqref{eq:cm-positive}. This proves the character identity for $w\ge0$, including the empty wedge for $w=0$.

Now let $w=-h<0$. By Proposition~\ref{prop:rankreflection} the original slice is the exterior algebra on the $h$ low modes tensored with the common kernel of the low contractions. Formula~\eqref{eq:reflectneg} selects the top exterior degree. The top wedge has internal degree $\sum_{a=0}^{h-1}(2a+1-h)=0$. Thus a homogeneous basis vector of the common kernel of degree $s$ and charge $k-h$ gives, after multiplication by the top wedge, a vector of degree $s$ and charge $k$. Reflection places it at exponent $Ru-kb'$ of weight $h$. Since $R_-R u=u+wb$ and $R_-b'=-b$, the positive-weight calculation for the inverse mutation gives the exponents
\[ R_-(Ru-kb')+jb=u+(k-h+j)b \]
with $j=|I|$ and degree $s+\sum_{a\in I}(2a+1-h)$ for every subset $I\subseteq\{0,\ldots,h-1\}$. These are exactly the exponents and degrees of the original exterior basis. Inverting the coordinate change proves the assertion for $w<0$.
\end{proof}

\begin{example}
For the one-vertex quiver with principal coefficients, the line of exponent $(2,0)$ becomes a four-dimensional simple. Its character is
\[ X'^{(-2,2)}+(q+q^{-1})X'^{(-2,1)}+X'^{(-2,0)} . \]
The two vectors at exponent $(-2,1)$ are the two exterior generators, of degrees $-1$ and $1$. The inverse mutation selects the top wedge and recovers the original line.
\end{example}

\subsection{Mutation in the original current category}

When we start with principal coefficients, the frozen rows after mutation need not form the identity matrix. To recover the category for $B'$ with its original grading, write $C$ for the lower $n$ rows of $E'$. The matrix $C$ differs from $I_n$ only in row $i$, where $C_{ii}=-1$ and $C_{ij}=P_{ij}$ for $j\ne i$. Let $\varphi_i^B(g)$ be the mutable part of $\phi_i(g,0)$. Explicitly,
\[ \varphi_i^B(g)=g-2g_i e_i+[g_i]_+[Be_i]_+-[-g_i]_+[-Be_i]_+ . \]
For the quiver of $B$, write $S^B_g$ for the simple of weight $g$ whose vacuum has charge zero. Let $\mathcal F_B=\{g\in\ZZ^n:\dim S^B_g<\infty\}$ as in \cite[Section~13]{Fcr}.

\begin{cor}\label{cor:cm-principal}
Apply $\mathsf M_i$ and then regrade the exponents by $(v,d)\mapsto(v,Cd)$. This gives an exact graded monoidal equivalence $\Rep\to\mathcal R_{B'}$. It sends weight $g$ to $C^{\tr}g$. For $g\in\mathcal F_B$ the image of $S^B_g$ is $S^{B'}_{\varphi_i^B(g)}$ translated to least charge $-[g_i]_+e_i$, with no internal shift. In particular $\varphi_i^B(\mathcal F_B)=\mathcal F_{B'}$.
\end{cor}
\begin{proof}
By mutation and \eqref{eq:linear-mutation} we have
\[ C^2=I_n,\qquad B'=C^{\tr}BC,\qquad \Omega'=\begin{pmatrix}0&C\\-C^{\tr}&B\end{pmatrix}. \]
Thus $T=\operatorname{diag}(I_n,C)$ takes $E_{\mathrm{pr}}(B')$ to $E'$ and $T^{\tr}\Omega'T=\Omega_{\mathrm{pr}}(B')$. We have $\pi T=\pi$ and $J'T=(0\;I_n)$. Thus the current operators and fusion shifts agree under this change of grading.

Modulo $E'\ZZ^n$ the new exponent is $Rx$, by \eqref{eq:columns} and \eqref{eq:trop}. This suffices to compute the weight on simples, hence on each component by finite length. For $x=(g,0)$ we have
\[ T^{-1}\phi_i(x)=(g',-[g_i]_+e_i),\qquad g'=\varphi_i^B(g)=C^{\tr}g-[g_i]_+B'e_i . \]
Thus the new weight is $C^{\tr}g$. The description of the simple follows from Theorem~\ref{thm:currentmutation} and Proposition~\ref{prop:current-simple}. We have proved $\varphi_i^B(\mathcal F_B)\subseteq\mathcal F_{B'}$. Applying the same argument to $B'$ gives equality, since $\varphi_i^{B'}$ is the inverse of $\varphi_i^B$.
\end{proof}

\subsection{Graded dimensions under mutation}

Fix $a\in\N^n$ with $a_i=0$. Recall the graded dimensions $c_{B,g}(d)$ from \eqref{eq:cm-compact}. For $g\in\ZZ^n$ and $l\ge0$ set
\[ f^a_{B,g}(z)=\sum_{k\ge0}c_{B,g}(a+ke_i)z^k,\qquad Q_l(z)=\prod_{r=0}^{l-1}(1+q^{2r+1-l}z). \]
The series $f^a_{B,g}$ is a polynomial by Proposition~\ref{prop:current-words}, even if $S_g^B$ has infinite total dimension. We obtain a quantum binomial identity relating the images of compactly supported cohomology for a quiver and its mutation. Compare the mutation formulas in \cite[Lemma~2.1]{FL} and \cite[Section~6.2]{Fei}.

\begin{prop}\label{prop:cm-string}
Let $g'=\varphi_i^B(g)$, $w=g_i+(Ba)_i$ and $h=[-g_i]_++\sum_{j\ne i}P_{ji}a_j$. Then $\deg_z f^a_{B,g}\le h$ whenever this polynomial is nonzero, and
\[ Q_{[-w]_+}(z) f^a_{B',g'}(z)=z^h Q_{[w]_+}(z) f^a_{B,g}(z^{-1}). \]
\end{prop}
\begin{proof}
Apply the comparison of Proposition~\ref{prop:current-words} to the single frame at $(g,0)$. At $x=(g+B(a+ke_i),a+ke_i)$ the $i$-th coordinate is $w$. For $w\ge0$, exterior degree $r$ in \eqref{eq:cm-positive} gives exponent $Rx+rb'$, with frozen part $a+(k+w-r)e_i$. Subtract the frozen part $[g_i]_+e_i$ of the new least exponent and multiply by $C^{-1}=C$. The result is $a+(h-k+r)e_i$, since $h+w=[g_i]_++\sum_{j\ne i}P_{ij}a_j$. The exterior degrees contribute $Q_w(z)$. This proves the formula for $w\ge0$, using only the finite slice.

For $w<0$ the inverse mutation has weight $-w$ and bound $h+w$. Replace $z$ by $z^{-1}$ in that calculation and use $Q_l(z^{-1})=z^{-l}Q_l(z)$. This proves the identity in both cases. If $f^a_{B,g}\ne0$, the lowest power of $z$ on the right is $h-\deg_z f^a_{B,g}$, since $Q_{[w]_+}(0)=1$. The left side is a polynomial, proving the bound.
\end{proof}

\begin{example}
On the directed triangle $1\to2\to3\to1$ with four arrows on each side, $S^B_{-e_1}$ is infinite dimensional by \cite[Example~11.4]{Fcr}. Take $i=2$ and $a=e_1$, so $g'=-e_1$, $w=-4$ and $h=4$. In the mutated quiver a representation generated from vertex $1$ with zero space at $3$ has zero space at $2$. At charge $e_1$ the framed space is a point. Hence $f^{e_1}_{B',-e_1}=1$ and Proposition~\ref{prop:cm-string} gives $f^{e_1}_{B,-e_1}=Q_4$. Indeed the original framed moduli spaces at charges $e_1+ke_2$ are the Grassmannians of $k$-dimensional quotients of $\CC^4$.
\end{example}

\section{Monoidal autoequivalences and products of lines}\label{sec:cm-detection}

Suppose two paths between the same compatible pairs induce the same quantum coordinate change. By Proposition~\ref{prop:current-simple} and Theorem~\ref{thm:currentmutation}, they send each finite-dimensional simple to isomorphic objects. To compare the functors on morphisms and extensions, we study the maps interchanging two lines in a product. Tensoring on both sides with suitable lines isolates a given exponent space. Tensoring on one side lets us recover a single raising or lowering operator.

We work in fusion order in $\mathcal R^{\mathrm{pres}}(E,\Omega)$. This category contains the simple objects $S(x)$ for all $x\in\ZZ^m$, including those of infinite total dimension. Propositions~\ref{prop:cm-abelian} and~\ref{prop:cm-monoidal} give graded monoidal equivalences on these categories. To compare their action on all simples we use a valuation argument in Lemma~\ref{lem:cm-loop}, since an infinite character need not belong to the skew field.

Write $\Lambda_+=\{a\in\ZZ^m:\pi a\ge0\}$. For $a\in \Lambda_+$ let $\mathbb L_a=S(a)$, a line of degree zero. We use the chosen vacuum vectors to identify products of lines and to define the \emph{interchange maps}
\[ \mathbb L_a\mathbb L_c=q^{-\Omega(a,c)}\mathbb L_{a+c},\qquad \sigma_{a,c}:\mathbb L_a\mathbb L_c\xrightarrow{\ \sim\ }q^{-2\Omega(a,c)}\mathbb L_c\mathbb L_a . \]
Each $\sigma_{a,c}$ sends the tensor product of the two vacua to their tensor product in the opposite order. Suppose a graded monoidal autoequivalence fixes the isomorphism classes of all lines. Identify the images of the lines with the original lines and use the tensor and shift isomorphisms to compare the two products. We say the functor \emph{preserves the interchange maps on lines} if it carries every $\sigma_{a,c}$ to itself under these identifications. This condition is independent of the choice of isomorphism on each line.

\begin{thm}[A criterion for triviality]\label{thm:cm-detection}
Let $\mathsf F$ be a $\CC$-linear exact graded monoidal autoequivalence of $\mathcal R^{\mathrm{pres}}(E,\Omega)$ such that $\mathsf F S(x)\simeq S(x)$ for every $x\in\ZZ^m$. If $\mathsf F$ preserves the interchange maps on lines, there is a graded monoidal natural isomorphism from $\mathsf F$ to the identity functor.
\end{thm}

\subsection{Identifying the graded spaces}

Assume the hypotheses of Theorem~\ref{thm:cm-detection}. We can choose the isomorphisms $\mathsf F(\mathbb L_a)\simeq\mathbb L_a$ compatibly with all products of lines. Indeed, start with arbitrary choices, normalized on the unit. Under these choices the tensor isomorphism on a pair of lines is a scalar. The scalars satisfy the two-cocycle identity by associativity and are symmetric because $\mathsf F$ preserves interchanges. Choose the isomorphisms on the coordinate lines. For each frozen coordinate line the isomorphism on its inverse is then determined by the one on the unit. Extend these choices multiplicatively. Symmetry and the cocycle identity give independence of the ordering and parenthesization of the factors. This suffices because $\Lambda_+$ is the product of a free commutative monoid and a free abelian group.

For an object $M$ and lines on either side we use the tensor coordinates of \cite[Lemma~9.2]{Fcr}. In $\mathbb L_a M\mathbb L_c$ the space $M_x$ occurs at exponent $a+x+c$ with shift $-\Omega(a,x)-\Omega(a+x,c)$. The power sums are unchanged. Since the series of $\mathbb L_a$ at $j$ is $\eps_j(Ja)z^{a_j}$, the new modes are
\begin{equation}\label{eq:cm-lines}
 E_{j,k}^{\mathrm{new}}=\eps_j(Ja)E^M_{j,k+a_j},\qquad
 F_{j,k}^{\mathrm{new}}=\eps_j(Jc)F^M_{j,k+c_j}.
\end{equation}
By compatibility of normalized restriction with refinement, tensoring successively with lines gives the same coordinates as tensoring with their product. In each case the filtration used to define the coordinates has only one nonzero graded piece.

\begin{lem}\label{lem:cm-spaces}
There are natural graded vector space isomorphisms
\[ \theta_{M,x}:(\mathsf F M)_x\longrightarrow M_x \]
compatible with grading shifts, inducing the chosen identifications on lines and unchanged under multiplication by a line on either side. The last assertion uses the tensor isomorphism of $\mathsf F$ and the coordinates of \eqref{eq:cm-lines}.
\end{lem}
\begin{proof}
We first show that $M$ and $\mathsf F M$ have the same dimension in each bidegree. Fix $(x,s)$ and induct on the sum of the two dimensions there. If the sum is positive, choose a nonzero vector of this bidegree on one side. The cyclic subobject it generates has a maximal proper graded subobject, since the union of any chain of proper subobjects omits the generator. The simple quotient is nonzero at $(x,s)$. Use $\mathsf F$ or a quasi-inverse to obtain the corresponding filtration on the other side. The simple factors just chosen have equal dimensions by the hypothesis on simples and compatibility with shifts. Exactness and induction on the two remaining subquotients give the assertion, even for objects of infinite length.

Consider objects concentrated at a single exponent $x$. The leading term of \eqref{eq:cm-R} forces $x\in\Lambda_+$ for a nonzero object. For $x\in\Lambda_+$ these objects are exactly the finite-dimensional graded modules over the polynomial algebra in the $H_{j,r}$ modulo the coefficients of negative powers in \eqref{eq:cm-R} at $x$. Denote this quotient by $A_x$. Indeed all raising and lowering operators vanish, and Lemma~\ref{lem:cm-present} applies to every such finite-dimensional representation. By the dimension assertion, $\mathsf F$ restricts to an equivalence here.

In the subcategory supported in degrees $s,\ldots,s+D$, with $D\ge0$, consider the module $q^s(A_x/(A_x)_{>D})$. It is finite dimensional because only finitely many variables have degree at most $D$. It represents evaluation at degree $s$, an exact functor. Moreover, every submodule mapping onto the simple quotient contains the generator, since the generator spans degree $s$. Thus this module is the projective cover of $q^s\mathbb L_x$. The equivalence preserves the subcategory and the cover. Its identification with the original cover is unique once we fix the map on the simple quotient, again by the one-dimensional generating space. These identifications commute with the truncation maps by uniqueness on the generator. For any object supported at this exponent with degrees bounded above by $s+D$, maps from this module still represent its vectors of degree $s$. Applying $\mathsf F$ to those maps gives the inverse of the required $\theta_{M,x}$, independently of $D$. The construction respects shifts.

For two such objects the identification on their product agrees with the tensor product of the identifications. To test on a pair of homogeneous vectors, use the maps just described from two truncated cyclic modules. In their product the tensor product of the two generators spans the component of least degree, including the common shift from \eqref{eq:cm-shift}, and the map to the product of the two simple quotients is an isomorphism there. The assertion on that degree follows from our choices on lines, and naturality gives it on the given vectors.

For general $M$, choose the mutable coordinates of $a,c$ sufficiently large that the exponent space at $a+x+c$ in $\mathbb L_a M\mathbb L_c$ is a direct summand as a current representation. By \eqref{eq:cm-lines} it suffices to make all raising and lowering maps into or out of this space vanish. The finitely many adjacent exponent spaces are finite dimensional, so modes of sufficiently large index vanish between them and $M_x$ by degree. Do the same for $\mathsf F M$. The image of the isolated summand is the entire corresponding summand by the dimension assertion. Use the isomorphism already constructed for objects supported at a single exponent and undo the degree shift. By the preceding calculation, tensoring on either side with additional lines does not change the result. Two choices of $a,c$ can always be made equal by adding suitable elements of $\Lambda_+$ to each pair. For a map $M\to N$ choose the same lines for both objects. This proves naturality, and the same argument proves compatibility with tensoring by lines and with grading shifts.
\end{proof}

\subsection{Recovering the currents}

Use $\theta$ to express the operators of $\mathsf F M$ on the spaces of $M$, denoting them by $\widetilde E,\widetilde F,\widetilde H$. These operators commute with all morphisms of the original representations and satisfy \eqref{eq:cm-lines} under tensoring with lines.

\begin{lem}\label{lem:cm-rigid-modes}
There are nonzero constants $t_j$, independent of $M$, such that
\[ \widetilde E_{j,k}=t_j E_{j,k},\qquad \widetilde F_{j,k}=t_j^{-1}F_{j,k},\qquad \widetilde H_{j,r}=H_{j,r} . \]
\end{lem}
\begin{proof}
Consider objects supported on $x,x+\bcol_j$ with all lowering operators zero. For $v\in M_{x,s}$ the subobject generated by $v$ has space at $(x+\bcol_j,s+1+x_j)$ spanned by $E_{j,0}v$. Indeed every path reaching $x+\bcol_j$ uses exactly one raising operator by independence of the columns. Neither a power sum nor a higher mode can occur in this degree. Naturality for the inclusion of this subobject gives $\widetilde E_{j,0}v\in\CC E_{j,0}v$. For two vectors with nonzero images, shift one of their objects to match the degrees and apply this inclusion to the pair in the direct sum. Both components have the same scalar. Thus a single scalar works at $x$.

For $x,x+\bcol_j\in\Lambda_+$ this scalar is uniquely determined and nonzero. Indeed take the extension of $\mathbb L_x$ by $q^{1+x_j}\mathbb L_{x+\bcol_j}$ with just $E_{j,0}$ nonzero. It satisfies the relations since the two series at each color are polynomials and every product of two modes is zero. Its image under $\mathsf F$ is again nonsplit, and the subobject, quotient and degrees force all other operators to vanish. Tensoring on the right with a line leaves the raising operators unchanged by \eqref{eq:cm-lines}. Since we can translate any two such exponents to the same exponent by tensoring with lines, we obtain a single nonzero scalar $t_j$.

To recover $E_{j,0}:M_x\to M_{x+\bcol_j}$ in general, work in one exchange degree and let $l$ be the total charge at $x$. Multiply on the right by a line with sufficiently large mutable coordinates. This preserves the raising operators and makes all lowering maps vanish from each of the levels $l,l+1,l+2$ to the preceding level, in the original numbering. Such a line exists because each level contains only finitely many exponent spaces, all finite dimensional. We can also arrange that the translates of both exponents lie in $\Lambda_+$.

The sum of the spaces of total charge $\ge l$ is now a subobject, as is the corresponding sum for $l+2$. The quotient of the former by the latter is concentrated at levels $l$ and $l+1$, and every lowering mode vanishes on it. The sum of the translate of $M_x$ and the entire upper level is a subobject, since each raising mode increases the level by one. All exponent spaces at the upper level are themselves subobjects, so we can divide out all but the translate of $M_{x+\bcol_j}$. We have reduced to the case of two exponents. Naturality for both inclusions and quotients proves the formula on $M$. Apply it after left multiplication by $\mathbb L_a$ with $a_j=k$ to recover $E_{j,k}$. The common sign in \eqref{eq:cm-lines} cancels.

For the lowering modes, start with an object supported at $x,x+\bcol_j$ on which all raising modes vanish. Consider the subobject generated by a vector of exponent $x+\bcol_j$. The degree and direct sum arguments give a scalar, independent of the exponents by multiplication on the left. For a general object, tensor on the left with a line whose mutable coordinates are large enough to make all raising maps between the same three pairs of levels vanish. Take the levels at most $l+1$ modulo those at most $l-1$, restrict the upper level to the translated space at $x+\bcol_j$ and quotient out all translated exponent spaces on the lower level except the one at $x$. Right multiplication gives the formula for all lowering indices. The scalar is $t_j^{-1}$, since on the vacuum of $S(-e_j)$ the commutator $[F_{j,0},E_{j,0}]$ is the nonzero leading sign in \eqref{eq:cm-R} for both actions.

By the commutator relations, $\widetilde H_{j,r}-H_{j,r}$ now commutes with every raising mode. It vanishes on the vacuum of $S(x)$ by degree, hence on the whole simple by generation. It also vanishes after multiplying a simple on either side by arbitrary lines.

It remains to recover the power sums on a single exponent space. Given a finite-dimensional graded space with commuting power sums, the proof of \cite[Lemma~7.1]{Fcr} realizes it as a subquotient of a finite direct sum of shifts of one charge space of $P_b$ for $b$ sufficiently large. The construction uses a cyclic subspace on which the monomials in the power sums are independent through a prescribed degree, then truncates above that degree. Here we take the frame $S((-b,0))$, with zero in the frozen coordinates. It has exactly the same power sums. By \eqref{eq:cm-lines} tensoring with suitable lines on the left and right makes the chosen exponent space a direct summand. The desired subquotient for the power sums is then a subquotient in the current category. To compare it with any given object supported at one exponent, multiply both by further lines to match their exponents, and adjust the grading shift. Naturality gives the vanishing on that object. Finally isolate any exponent space of $M$ as in Lemma~\ref{lem:cm-spaces}. This proves the last identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cm-detection}]
Multiply $\theta_{M,x}$ by $\prod_j t_j^{-(Jx)_j}$. Since $J\bcol_j=e_j$, Lemma~\ref{lem:cm-rigid-modes} makes the new maps current intertwiners. The multiplier is a character of the exponent lattice, so compatibility with multiplication by lines persists, with the same adjustment on the lines. We have a graded natural identification of $\mathsf F$ with the identity.

Transport the tensor isomorphism to a natural automorphism $D_{M,N}$ of $MN$, suppressing associators. Compatibility with multiplication by lines gives $D_{\mathbb L_a,N}=D_{M,\mathbb L_a}=1$. In the category of presented objects a left dual of $\mathbb L_a$ is $P=S(-a)$, even when its total dimension is infinite. Indeed the evaluation $P\mathbb L_a\to\mathbf1$ and coevaluation $\iota:\mathbf1\to\mathbb L_a P$ come from \eqref{eq:cm-theta}. In word coordinates the two charge translations cancel, and $\Omega(-a,a)=0$. The restriction sign at the cut is one on the two vacua. In each triangle only the tensor of all three vacua contributes to the least exponent, by independence of the columns of $E$. Thus on this space all product maps are the ordinary tensor maps, and both triangle composites fix the vacuum. Simplicity proves the identities as in \cite[Lemma~15.1]{Fcr}.

Since $D_{\mathbb L_a,P}=D_{\mathbb L_a,PN}=1$, tensor coherence on $(\mathbb L_a,P,N)$ gives $D_{\mathbb L_a P,N}=1_{\mathbb L_a}\otimes D_{P,N}$, where $\otimes$ denotes fusion of maps. By naturality
\[ (1_{\mathbb L_a}\otimes D_{P,N})(\iota\otimes1_N)=\iota\otimes1_N . \]
Under the adjunction $\operatorname{End}(PN)\simeq\operatorname{Hom}(N,\mathbb L_a PN)$ this equality reads $D_{P,N}=1$. By coherence this holds with any word in lines and their left duals in the first argument. For any $x$ choose $a\in\Lambda_+$ with $x+a\in\Lambda_+$. The translated vacuum map in \eqref{eq:cm-theta} gives $q^{\Omega(a,x)}S(x)$ as a simple quotient of $S(-a)\mathbb L_{x+a}$. Thus $D_{S(x),N}=1$ by exactness and naturality. Coherence gives the identity for words of frames, additivity for sums of shifted words and naturality for their subquotients. Hence $D_{M,N}=1$ on all presentations. The unit identification was fixed on lines. This proves the theorem.
\end{proof}

\section{Comparing mutation paths}\label{sec:cm-return}

A \emph{path} is a finite sequence of mutations and relabelings of mutable vertices. We keep the frozen labels fixed. A relabeling permutes the colors, exponents and currents and acts on fusion by relabeling the flags. The \emph{coordinate change} of a path is the composite of its skew field isomorphisms. We call a path returning to the initial compatible pair a \emph{loop}.

Fix a total order on the frozen indices. For each frozen index $f$ define $r_f(x)=(\Omega x)_f$ on the exponent lattice. By \eqref{eq:compat} this depends only on $\bar x$. When we mutate at $i$ with column $b$, multiply the tensor isomorphism of Proposition~\ref{prop:cm-monoidal} on two components of exchange degrees $\zeta,\eta$, in fusion order, by
\begin{equation}\label{eq:cm-edge-sign}
 (-1)^{A_i(\zeta,\eta)},\qquad
 A_i(\zeta,\eta)=\sum_{f<g}[-b_f]_+[b_g]_+ r_f(\zeta)r_g(\eta) .
\end{equation}
Both indices in this sum are frozen. The sign is a bicharacter, so the new tensor isomorphisms satisfy the associativity and unit axioms. In cluster order we exchange the arguments. We call the result the \emph{adjusted equivalence}. It has the same underlying functor and the same action on characters.

\begin{thm}[Comparison of paths]\label{thm:cm-paths}
Suppose two paths with the same initial and terminal compatible pairs induce the same quantum coordinate change. Their adjusted equivalences are isomorphic as graded monoidal functors on the categories of presented objects, hence also on the finite-dimensional categories. The original equivalences already have this property if, at each mutation along either path, the frozen entries of the mutation column are all nonnegative or all nonpositive.
\end{thm}

We will reduce the comparison to the case of a loop inducing the identity on the skew field. We first show that the loop fixes every lattice point under tropical mutation. We then follow the interchange of two lines around the loop and apply Theorem~\ref{thm:cm-detection}.

\subsection{A valuation calculation}

At the beginning of a path complete $E$ to a skew-symmetric $m\times m$ matrix $\widehat B$ by choosing any skew-symmetric submatrix on the frozen indices. Apply each mutation or relabeling to the whole matrix. At each step the first $n$ columns form the extended exchange matrix of the corresponding seed.

\begin{lem}\label{lem:cm-loop}
If a loop induces the identity quantum coordinate change, its tropical map is the identity on $\ZZ^m$ and the final $\widehat B$ is the initial one.
\end{lem}
\begin{proof}
Take $v\in\RR^m$ with coordinates linearly independent over $\QQ$. For a nonzero element of the quantum torus over $\QQ(q)$ take the minimum of $v^{\tr}x$ on its support. The minimum is attained at a unique exponent. In a product only the two minimizing terms can contribute to the minimum, so these minima add. This defines a valuation trivial on scalars, which we extend to the skew field by taking differences on fractions. This is well defined by clearing common left denominators in the quantum torus \cite[Section~11]{BZ}.

Use the inverse of \eqref{eq:cm-exchange} to express the variables after one mutation in the initial coordinates. Their valuations form the vector $M^{-\tr}v$, where $M^{-\tr}=(M^{-1})^{\tr}$ and
\[ M=R\quad\text{if } b^{\tr}v<0,\qquad M=R_-\quad\text{if }b^{\tr}v>0 . \]
Indeed both matrices are involutions, and the exchange monomial of smaller valuation determines the indicated column. We can repeat this calculation at every step. The column is nonzero by compatibility, and the values remain rationally independent under every unimodular change. Thus the two monomials have distinct valuations at every step. For a relabeling take $M$ to be its permutation matrix on exponents. In all cases
\[ \Omega' M=M^{-\tr}\Omega,\qquad \widehat B'=M\widehat B M^{\tr} . \]
For mutation the first identity follows from \eqref{eq:linear-mutation} and $R_-Rx=x+x_i b$, which preserves $\Omega$ by \eqref{eq:compat}. The second follows from the matrix mutation rule with either choice of sign.

Let $M_1,\dots,M_l$ be the matrices along the loop. The coordinate change is the identity, so $(M_l\cdots M_1)^{-\tr}v=v$. Rational independence gives $M_l\cdots M_1=I_m$, proving the assertion for $\widehat B$.

For $x\in\ZZ^m$ approximate $\Omega x$ by a sequence of such generic vectors. There are only finitely many possible lists of matrices along the loop. Pass to a subsequence for which the list is constant. Since $b^{\tr}\Omega x=-x_i$, the matrix selected along this subsequence satisfies $Mx=\phi_i(x)$. If $x_i=0$, both choices agree on $x$. The new limit is $\Omega' Mx$, so induction identifies the whole tropical path on $x$ with the product of these matrices. This proves the result even for singular $\Omega$.
\end{proof}

\subsection{Interchange maps under mutation}

Suppose $S(x),S(y)$ are obtained along the same path from two lines. Their products in both orders are simple, since this holds for lines and the path acts by a monoidal equivalence. By \eqref{eq:pointed} their least exponents are both $x+y$. In fusion order the corresponding exponent spaces lie in degrees $-\Omega(x,y)$ and $\Omega(x,y)$. There is a unique \emph{vacuum-preserving interchange}
\[ \sigma_{x,y}:S(x)S(y)\xrightarrow{\ \sim\ }q^{-2\Omega(x,y)}S(y)S(x) \]
which sends the tensor product of the vacuum vectors to their tensor product in the opposite order. The map is independent of the choice of vacuum vectors.

\begin{lem}\label{lem:cm-pair}
For a pair $S(x),S(y)$ transported from lines along the same path, at every mutable vertex $i$ we have $x_i y_i\ge0$. In particular $\phi_i(x+y)=\phi_i(x)+\phi_i(y)$ and $\Omega'(\phi_i(x),\phi_i(y))=\Omega(x,y)$.
\end{lem}
\begin{proof}
For $S(x)$ the total dimension on the ray $x+\N b$ is $2^{[-x_i]_+}$. Indeed a single frame without external roots gives the exterior algebra on $[-x_i]_+$ generators. In \eqref{eq:current-Z} there is only one order and no external tail. In the product, only pairs of exponents on the two corresponding rays contribute to the character on $x+y+\N b$, by independence of the exchange columns. Evaluating graded dimensions at $q=1$ gives
\[ 2^{[-x_i]_++[-y_i]_+}=2^{[-x_i-y_i]_+} , \]
since the product is a shift of $S(x+y)$. This rules out $x_i y_i<0$. Thus the same linear branch of tropical mutation acts on $x,y,x+y$, and both branches are isometries.
\end{proof}

We next compute the sign of the transported interchange. For any exponent $x$ set $d_x=Jx$. For mutation at $i$ define
\begin{equation}\label{eq:cm-K}
 K_E(x,y)=d_x\cdot d_y+h(d_x,d_y)+(\pi x)\cdot d_y,\qquad
 \ell_\pm(x)=\sum_{f>n}[\pm b_f]_+r_f(x).
\end{equation}
The notation $K_E$ suppresses the dependence on $\Omega$. We have $\ell_+=\ell$ by \eqref{eq:cm-J}. Also $b^{\tr}\Omega x=-x_i$ and the mutable part of this pairing is $-(BJx)_i$. Hence $\ell_-(x)=\ell_+(x)+(\bar x)_i$.

\begin{lem}\label{lem:cm-swap}
For a pair as in Lemma~\ref{lem:cm-pair} write $x'=\phi_i(x)$, $y'=\phi_i(y)$. Under the original tensor isomorphisms, $\mathsf M_i$ takes $\sigma_{x,y}$ to $(-1)^\Delta\sigma_{x',y'}$, where
\begin{equation}\label{eq:cm-swap}
 \Delta\equiv K_E(x,y)+K_{E'}(x',y')+\ell_-(x)\ell_+(y)\pmod 2 .
\end{equation}
\end{lem}
\begin{proof}
\emph{Extremal charge spaces.} Write
\[ k=(d_x)_i,\quad l=(d_y)_i,\quad u=x-kb,\quad v=y-lb,\quad a_x=[-x_i]_+,\quad a_y=[-y_i]_+ . \]
It suffices to compute the map on the one-dimensional space of greatest charge in the slice with no external roots. Its generator maps to the new vacuum by Proposition~\ref{prop:rankword}. In the two flag presentations this slice is the same exterior algebra with the same raising operators, since $x_i y_i\ge0$. Both frames are sources or both are sinks at $i$, allowing a trivial letter when a coordinate vanishes. The raising modes generate this slice from the vacuum. Indeed for sources the factor $\prod_a A_a(t)$ in the first insertion position is one, and for sinks the space is a line. Therefore the vacuum-preserving interchange is the identity on these alternating numerators, after the indicated shift.

In the order $x,y$, $m_\sigma$ sends the bottom vector to $\lambda(v)^k$ times the empty wedge by \eqref{eq:current-m}. For the top vector there is an additional sign $(-1)^{(k+l)a_x+l a_y}$ from \eqref{eq:cm-column}. To see this, in the source case the two lists of columns are successive monomials of degrees $0,\ldots,a_x-1$ and $a_x,\ldots,a_x+a_y-1$, with signs $(-1)^{k+l}$ and $(-1)^l$, respectively. For sinks both lists are empty. Dividing by the corresponding factors in the other order gives the ratio of the two coefficients before mutation, namely
\[ \lambda(v)^k\lambda(u)^l(-1)^{l a_x+k a_y} . \]
After mutation the corresponding ratio for the bottom vectors is $\lambda'(Rv)^{k+a_x}\lambda'(Ru)^{l+a_y}$, since the least charges of the two reflected letters are $-k-a_x,-l-a_y$. The product of these two ratios and $\delta(u,v)/\delta(v,u)$ is the desired sign. Indeed the tensor isomorphisms use the concatenated words, and \eqref{eq:cm-ordered-comparison} multiplies the comparisons for the two orders by $\delta(u,v)$ and $\delta(v,u)$, respectively.

\emph{Simplification of the sign.} Work modulo two. Define
\[ \alpha_x=\sum_{j\ne i}s_j(d_x)_j,\qquad \beta_x=\sum_{j\ne i}p_j(d_x)_j,\qquad r_x=\ell_+(x), \]
and define $\alpha_y,\beta_y,r_y$ in the same way. Let $c_{jl}$ be as in Section~\ref{sec:current-slices} and set $c_{jj}=0$ and $C=\sum_{j,l\ne i}c_{jl}(d_x)_j(d_y)_l$. We have
\[ \lambda(u)=(-1)^{\alpha_x},\qquad \lambda'(Ru)=(-1)^{\beta_x+\alpha_x+r_x},\qquad \delta(u,v)/\delta(v,u)=(-1)^{C+\alpha_x\beta_y+\alpha_y\beta_x} . \]
Indeed \eqref{eq:cm-J} gives the first two formulas. For the third, $\eta_j$ in \eqref{eq:slice-delta} equals one on $\ker J$, since $J'R\zeta=\ell(\zeta)e_i$ there and $P'_{ij}=s_j$. Use the values of $\eta_j(v_l)$ and the prescribed trivial commutator on $\ker J$.

Substituting into the expressions for the two ratios gives
\begin{align*}
 \Delta\equiv{}& C+\alpha_x\beta_y+\alpha_y\beta_x+(k+a_x)(\beta_y+r_y)+(l+a_y)(\beta_x+r_x)\\
               &{}+a_y(k+\alpha_x)+a_x(l+\alpha_y).
\end{align*}
For comparison let $k'=(J'x')_i$ and $l'=(J'y')_i$. By \eqref{eq:cm-J} and \eqref{eq:letter-mutation},
\[ k'=-k+\alpha_x+r_x-a_x,\quad l'=-l+\alpha_y+r_y-a_y,\quad x'_j=x_j+s_j[x_i]_+-p_ja_x\quad(j\ne i,\ j\le n). \]
The external entries of $d_x,d_y$ do not change. Splitting off the index $i$ in \eqref{eq:cm-K} and using $P'_{jl}=P_{jl}+s_jp_l-c_{jl}$ for external $j,l$ gives
\begin{align*}
 K_E(x,y)+K_{E'}(x',y')\equiv{}&
 l(k+\alpha_x+x_i)+l'(k'+\beta_x+x_i)+k\beta_y+k'\alpha_y\\
 &{}+\alpha_x\beta_y+C+[x_i]_+ \alpha_y+a_x \beta_y .
\end{align*}
Adding the two expressions and substituting for $k',l'$ leaves $(r_x+x_i+\alpha_x+\beta_x)r_y+[x_i]_+a_y$. The first term is $\ell_-(x)\ell_+(y)$ modulo two, and the second vanishes by Lemma~\ref{lem:cm-pair}. This proves \eqref{eq:cm-swap}.
\end{proof}

\subsection{Cancellation around a loop}

\begin{proof}[Proof of Theorem~\ref{thm:cm-paths}]
At a mutation we have $r'_f(x')=r_f(x)$ for each frozen $f$, by $\Omega'R=R^{\tr}\Omega$ and \eqref{eq:compat}. The change in the frozen submatrix is
\[ \widehat B'_{fg}-\widehat B_{fg}=[b_f]_+[-b_g]_+-[-b_f]_+[b_g]_+ . \]
Write $A_i(x,y)=A_i(\bar x,\bar y)$. Adjusting the tensor isomorphism adds $A_i(x,y)+A_i(y,x)$ to the sign exponent, since we compare the two orders. By \eqref{eq:cm-edge-sign}, modulo two we have
\[ \ell_-(x)\ell_+(y)+A_i(x,y)+A_i(y,x)\equiv \sum_{f<g}(\widehat B'_{fg}-\widehat B_{fg})r_g(x)r_f(y) . \]
Indeed the diagonal terms vanish, and for $f<g$ the terms with $r_f(x)r_g(y)$ cancel. Thus the adjusted sign in Lemma~\ref{lem:cm-swap} is the change, modulo two, of the single quantity
\[ K_E(x,y)+\sum_{f<g}\widehat B_{fg}r_g(x)r_f(y) . \]
Mutable relabelings preserve it.

Consider a loop inducing the identity coordinate change. By Lemma~\ref{lem:cm-loop} the composite tropical mutation fixes every least exponent. Hence the loop fixes every simple of the presented category by Proposition~\ref{prop:current-words}. The loop preserves the interchange map of any two lines, since $\widehat B$ also returns to its initial value and the signs cancel. Theorem~\ref{thm:cm-detection} now identifies the loop with the identity as a graded monoidal functor.

A path followed by its reversal is such a loop in either order, so the adjusted reverse path gives a monoidal inverse. Following one of the two paths in the theorem by the reverse of the other proves the comparison. If the frozen entries of each mutation column are all nonnegative or all nonpositive, every exponent in \eqref{eq:cm-edge-sign} is zero.
\end{proof}

The theorem gives an isomorphism for each pair of paths. A coherent choice for all relations among paths would require further compatibility conditions.

\begin{cor}\label{cor:cm-return}
For two successive mutations at $i$ with the original tensor isomorphisms, the composite is naturally isomorphic to the identity as a graded exact functor. It is isomorphic to the identity as a graded monoidal functor if and only if
\begin{equation}\label{eq:cm-symmetry}
 \ell(\zeta)\eta_i\equiv\ell(\eta)\zeta_i\pmod 2\qquad(\zeta,\eta\in\ker J).
\end{equation}
\end{cor}
\begin{proof}
The first assertion follows from Theorem~\ref{thm:cm-paths}, as the adjustment changes only the tensor isomorphisms. In \eqref{eq:cm-swap} the $K$-terms cancel on the two edges. The column changes sign, so the two forms $\ell_+,\ell_-$ interchange on the transported exponents. Using $\ell_-(x)=\ell_+(x)+(\bar x)_i$ on an argument $x$, the total sign exponent on a pair of lines of exponents $x,y$ is
\[ \ell(\bar x)(\bar y)_i+\ell(\bar y)(\bar x)_i \pmod 2 . \]
If \eqref{eq:cm-symmetry} holds, apply Theorem~\ref{thm:cm-detection}. Conversely a graded monoidal natural isomorphism must preserve the shifted line interchanges by naturality. The exchange degrees of the coordinate lines generate $\ker J$, so the condition follows by bilinearity.
\end{proof}

\begin{example}\label{ex:cm-mixed-return}
Take the second pair of Example~\ref{ex:cm-frozen-term}, with $b=(0,1,-1,0)^{\tr}$. The exchange degrees $e_1,e_4$ satisfy $\ell(e_1)=-1$, $\ell(e_4)=1$. Thus the condition of Corollary~\ref{cor:cm-return} fails. The two lines commute with no shift, yet the composite multiplies their interchange map by $-1$. For the order $2<3<4$, the first step has $A_i=0$ in \eqref{eq:cm-edge-sign}. In the second step the term with $f=2$, $g=3$ cancels the sign.
\end{example}

\section{Monoidal seeds and exchange sequences}\label{sec:current-consequences}

Fix an initial compatible pair. For each seed $t$ reached from it by a mutation path, use a subscript $t$ for the matrices $E_t,\Omega_t$, the category $\mathcal R_t$, the monomials $X_t^x$ and the normalized simples $S_t(x)$. Use the inverse coordinate changes of \eqref{eq:cm-exchange} to view the seed tori as subalgebras of the initial skew field. We follow \cite[Sections~4 and~5]{BZ} with coefficients in $\mathbb A$.
\begin{itemize}
\item The \emph{quantum cluster algebra} $\CA$ is generated by the variables $X_t^{e_j}$ in all seeds and the inverses of the frozen variables.
\item The \emph{quantum upper cluster algebra} $\UCA$ is the intersection of all the tori $\mathbb T_{\Omega_t}$.
\end{itemize}
With these conventions a \emph{cluster monomial} is a based monomial $X_t^x$ with $\pi x\ge0$. We discuss polynomial frozen variables in Section~\ref{sec:cm-boundary}.

A simple is \emph{real} if its square is simple. It is \emph{prime} if it is noninvertible and every factorization as a product has an invertible factor. A Laurent polynomial is \emph{pointed at $x$} in seed $t$ if it has least exponent $x$ for $\le_{E_t}$ and coefficient one there. In particular $Z_t(x)=\ch S_t(x)$ is pointed by \eqref{eq:pointed}.

\begin{thm}[Monoidal seeds and exchanges]\label{thm:current-seed}
For every compatible pair we have the inclusions
\[ \CA\ \subseteq\ \ch K_0(\cur,*)\ \subseteq\ \UCA . \]
The character of every object has coefficients in $\N[q^{\pm1}]$ in every seed. The following assertions also hold.
\begin{enumerate}
\item Each cluster monomial is the character of a real simple. Each mutable cluster variable is the character of a prime simple.
\item If $M$ is a real simple and $N$ is simple, then $M*N$ and $N*M$ have simple head and simple socle. For any $U,V\in\{M*N,N*M\}$ we have
\[ \dim_{\CC}\bigoplus_{s\in\ZZ}\operatorname{Hom}_{\cur}(q^s U,V)=1 . \]
\item The coordinate lines form a quantum monoidal seed admitting successive mutations in every mutable direction. At each exchange the two exact sequences are nonsplit and their classes span the respective one-dimensional extension spaces.
\end{enumerate}
\end{thm}
\begin{proof}
\emph{Lines and their products.} Work first in the category at $t$, suppressing subscripts. A line of exponent $x$ exists precisely when $\pi x\ge0$. Indeed all its operators vanish, and for $x_j<0$ the leading coefficient of $R_j$ contradicts \eqref{eq:cm-mixed}. Conversely the relations hold on the line for $\pi x\ge0$. Products of lines are lines by Proposition~\ref{prop:cm-fusion}. In cluster order, the product of the degree-zero lines of exponents $x,y$ is the line of exponent $x+y$ in degree $\Omega(x,y)$. Thus lines are real. A \emph{purely frozen} line, with $\pi x=0$, is invertible.

Transport the lines back to the initial category by Theorem~\ref{thm:currentmutation}. Conversely, transport from the initial seed to $t$ expresses the Laurent expansion of any character in seed $t$ as the character of the transported object. This proves positivity and both inclusions. If a cluster monomial occurs in two seeds, the two transported simples have the same character, hence are isomorphic by Proposition~\ref{prop:current-simple}.

If a line factors, evaluating characters at $q=1$ and all variables equal to one shows that both factors are lines. Their mutable exponents are nonnegative and add to the mutable exponent of the product. A line at a mutable coordinate vector therefore has no inverse, and in any factorization one factor is purely frozen. This proves primeness, which transport preserves.

\emph{Products with a real simple.} Each simple is homogeneous for the exchange grading. In exchange degree $p$, the correspondence $x=p+Ed$ identifies the abelian category in that degree with the weight-$\pi p$ component of $\Rep$ (Section~\ref{sec:current-data}). Under these equivalences the cluster product of objects of degrees $p,p'$ becomes fusion in reverse order with a shift by $\Omega(p,p')$. The shift vanishes for squares, so a real simple remains real. For the two orders the shifts are opposite and merely reindex the sum over $s$. The assertions on heads, socles and morphisms now follow from \cite[Theorem~16.2]{Fcr}.

\emph{The two exchange sequences.} For mutation at $i$, write $b=Ee_i$, $b^\pm=[\pm b]_+$ and $\sigma^\pm=\Omega(e_i,b^\pm)$. Let $A,C_+,C_-$ be the degree-zero lines at $e_i,b^+,b^-$, respectively. Transport the line at $e_i$ from the adjacent seed back to this one. The resulting simple $N$ has character
\[ \ch N=X^{-e_i+b^-}+X^{-e_i+b^+} . \]
Only $E_{i,0}$ and $F_{i,0}$ can act nontrivially, by the exponents and degrees. On the exponent space at $-e_i+b^-$ the coefficient of $z^{-1}$ in $R_i$ is a sign. Hence both maps are nonzero by \eqref{eq:cm-mixed}.

In fusion order $NA$ has the raising operators of $N$. By \eqref{eq:cm-lines} its lowering operator of index $k$ at $i$ is $\eps_i(Je_i)F^N_{i,k+1}=0$. In $AN$ the lowering operators are unchanged and the raising operators vanish. Thus reversing the order reverses the direction of the sole nonzero map between the exponent spaces. Since $\sigma^+-\sigma^-=\Omega(e_i,b)=1$, the torus product gives the following sequences in cluster order.
\begin{equation}\label{eq:cm-sequences}
\begin{aligned}
 0&\longrightarrow q C_+\longrightarrow q^{-\sigma^-}(A*N)\longrightarrow C_-\longrightarrow0,\\
 0&\longrightarrow q C_-\longrightarrow q^{\sigma^+}(N*A)\longrightarrow C_+\longrightarrow0 .
\end{aligned}
\end{equation}
In each case the nonzero map between exponent spaces prevents the sequence from splitting. Write $U,V$ for the two middle terms, in order. Composing the quotient in one sequence with the inclusion in the other gives $qU\twoheadrightarrow qC_-\hookrightarrow V$ and $qV\twoheadrightarrow qC_+\hookrightarrow U$. By (ii) these generate all homogeneous maps between the two orders.

The lines $C_+,C_-$ have the same exchange degree, their charges differ by $e_i$, and $b_i^+=b_i^-=0$. Thus \cite[Theorem~14.3]{Fcr} gives
\[ \dim\operatorname{Ext}^1_{\cur}(C_-,qC_+)=\dim\operatorname{Ext}^1_{\cur}(C_+,qC_-)=1 . \]
The equivalence back to the initial category induces isomorphisms on $\operatorname{Ext}^1$, so the transported classes still span the respective extension spaces.

\emph{Seed axioms.} We check the grading and seed axioms of \cite[(6.1), (6.2) and Definitions~6.2.1, 6.2.3]{KKKO}. The category is abelian and $\CC$-linear, and the product is biexact. Every object has finite length. By Schur's lemma every endomorphism of a simple is scalar. The shifted unit $q\mathbf1$ is central with its coherent commutation maps given by the grading shift and the unit constraints. It is invertible. Since $M$ and $N$ are supported in finitely many degrees, we have $\operatorname{Hom}(M,q^aN)=0$ for all but finitely many $a$.

For the grading group take the initial exchange degree lattice $\ZZ^m/E\ZZ^n\simeq\ker J$, with zero symmetric form. The initial degree map sends $e_j$ to its class in this quotient, so it kills the columns of $E$. In every seed the two outer terms of each sequence in \eqref{eq:cm-sequences} have the same exchange degree in the initial category, since the extensions are nonsplit. Thus the degree map for each seed vanishes on the columns of its exchange matrix. By additivity in products, the degree of $N$ is the common degree of $C_+,C_-$ minus the degree of $A$. This is the required mutation rule.

The commutation matrix $2\Omega_t$ is even and satisfies $(2\Omega_t)E_t=2\pi^{\tr}$. All ordered products of coordinate lines in a seed are simple, and the based monomials in that seed are linearly independent. Subtracting half the commutation exponent normalizes each product of two seed lines to degree zero. In \cite[(6.3)]{KKKO} the symmetric form is zero in our grading, so the two shifts reduce to $-\Omega(e_i,b^-)$ and $\Omega(e_i,b^+)$, as in \eqref{eq:cm-sequences}. In the adjacent seed the new variable and the unchanged variables are again represented by coordinate lines. Transporting them back gives $N$ and the unchanged lines by Theorem~\ref{thm:currentmutation}. Thus the same verification applies after each mutation.
\end{proof}

We use \emph{monoidal categorification} in the sense of \cite[Definition~6.2.5]{KKKO}, with the specified convention on frozen inverses. To match the coefficient ring there, we extend scalars to $\ZZ[q^{\pm1/2}]$. The symmetric form is zero, so no further normalization of the variables is needed.

\begin{cor}\label{cor:cm-categorification}
If $\CA=\UCA$, the current category with cluster product is a monoidal categorification of $\CA$. This holds in particular if some seed has acyclic principal part.
\end{cor}
\begin{proof}
The two inclusions in Theorem~\ref{thm:current-seed} are then equalities. The same theorem gives the initial quantum monoidal seed and all its mutations. In the acyclic case apply \cite[Theorem~7.5]{BZ} with the compatible pair of Section~\ref{sec:current-data}. As in Section~\ref{sec:current-data}, we invert the quantum parameter in that convention. Adjoining $q^{1/2}$ gives a free extension with basis $1,q^{1/2}$. For $z\in\UCA$ the theorem expresses $z$ as an element of $\CA+q^{1/2}\CA$. Its half-integral part vanishes in the initial torus, so $z\in\CA$.
\end{proof}

\subsection{Frozen coordinates under mutation}

Start in seed $t$ with principal coefficients for $B$. Let $s$ be the seed at the end of any path and $C_s$ the lower $n$ rows of $E_s$. We recover the tropical duality of \cite[Theorem~1.2]{NZ} in this setting directly from simple characters.

\begin{prop}\label{prop:cm-principal-path}
There is an integral $n\times n$ matrix $G_s$ such that the least exponent of $X_s^{e_j}$ in seed $t$ is $(G_s e_j,0)$ for each mutable $j$. It satisfies $G_s^{\tr}C_s=I_n$. With $T_s=\operatorname{diag}(I_n,C_s)$ we have
\[ T_s E_{\mathrm{pr}}(B_s)=E_s,\qquad T_s^{\tr}\Omega_s T_s=\Omega_{\mathrm{pr}}(B_s). \]
Transport along the path followed by regrading by $T_s^{-1}$ gives an exact graded monoidal equivalence $\Rep\to\mathcal R_{B_s}$ taking weight $g$ to $C_s^{\tr}g$.
\end{prop}
\begin{proof}
Fix a frozen coordinate in seed $t$. Its minimum over the support of a nonzero Laurent polynomial is additive on products, since the sums of terms attaining the minimum in the two factors have nonzero product in the torus. For a sum of two Laurent polynomials with nonnegative coefficients, the minimum is the smaller of the two minima. Every mutable variable has minimum zero. Indeed this holds initially, and in each exchange at least one of the two monomials omits the chosen frozen variable. Apply positivity from Theorem~\ref{thm:current-seed} and induction to \eqref{eq:cm-sequences}.

With principal coefficients the least exponent minimizes all frozen coordinates simultaneously by \eqref{eq:pointed}. Define $G_s$ by taking the mutable parts of these least exponents as its columns. In a product of two pointed characters the coefficient of the sum of their least exponents comes only from the two least terms. Thus the commutation exponent of two seed variables is twice the pairing of their least exponents under $\Omega_t$. Pair the columns $(G_se_j,0)$ and the unchanged frozen vectors, then use $\Omega_s E_s=\pi^{\tr}$. We obtain
\[ \Omega_s=\begin{pmatrix}0&G_s^{\tr}\\-G_s&B\end{pmatrix},\qquad G_s^{\tr}C_s=I_n,\qquad G_s B_s=B C_s . \]
In particular $C_s$ is unimodular and $C_s^{\tr}BC_s=B_s$. This proves the two matrix formulas of the proposition. As in Corollary~\ref{cor:cm-principal}, regrading identifies the operators and the fusion shifts, since $\pi T_s=\pi$ and $J_s T_s=(0\;I_n)$.

By \eqref{eq:columns} and \eqref{eq:trop}, transport at every step induces the linear isomorphism on exchange degree lattices given by $R$ modulo the exchange columns. In reverse, the path takes the class of each mutable coordinate vector of $s$ to the class of $(G_se_j,0)$ in $t$. These vectors give bases of the respective quotients. Hence the forward map in weight coordinates is $G_s^{-1}=C_s^{\tr}$.
\end{proof}

For instance, start at $1\to2$ and mutate twice at $1$. The full exchange matrix returns to its initial value, so the induced map on weights is the identity. If we reset the frozen rows to $I_2$ before the second mutation, the two successive applications of Corollary~\ref{cor:cm-principal} send $e_1$ first to $-e_1+e_2$ and then to $e_1+e_2$. This explains why we carry the frozen rows along the whole path.

\begin{cor}\label{cor:cm-edges}
Along any path from principal coefficients every column of $C_s$ is either nonnegative or nonpositive. For any two such paths inducing the same quantum coordinate change between the same compatible pairs, the original equivalences are isomorphic as graded monoidal functors.
\end{cor}
\begin{proof}
This assertion about columns is \emph{sign coherence} \cite[Theorem~1.7]{DWZ}, \cite[(1.8)--(1.9)]{NZ}. We deduce it from the least exponents. In the initial seed the two mutable variables in an exchange at $s$ each have a term with all frozen coordinates zero, by Proposition~\ref{prop:cm-principal-path}. So does their product by positivity. If the corresponding column of $C_s$ had entries of both signs, each monomial on the other side of the exchange would contain a positive power of some frozen variable. Since all mutable variables have only nonnegative frozen exponents in the initial seed, neither monomial could contribute such a term. This proves sign coherence. Apply Theorem~\ref{thm:cm-paths}.
\end{proof}

\begin{example}[The pentagon]\label{ex:cm-pentagon}
Consider $1\to2$ with principal coefficients and follow the path $2,1,2,1,2$. The following table gives the successive images of the two initial mutable exponents by \eqref{eq:trop}.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Step & Image of $e_1$ & Image of $e_2$\\
\midrule
$1$ & $e_1$ & $e_1-e_2+e_4$\\
$2$ & $-e_1+e_2+e_3$ & $-e_1+e_3+e_4$\\
$3$ & $-e_2+e_3$ & $-e_1+e_3+e_4$\\
$4$ & $-e_2+e_3$ & $e_1$\\
$5$ & $e_2$ & $e_1$\\
\bottomrule
\end{tabular}
\end{center}
The terminal exchange columns are $e_2+e_4,-e_1+e_3$. Transposing the two mutable vertices restores the initial pair by Proposition~\ref{prop:cm-principal-path}. The final simple objects in the table are lines, and the frozen lines are fixed throughout. Theorem~\ref{thm:currentmutation} therefore gives the identity on the skew field after relabeling. Corollary~\ref{cor:cm-edges} identifies the resulting functor with the identity up to graded monoidal natural isomorphism, including on nonsplit extensions.
\end{example}

\section{Rigidity and the upper cluster algebra}\label{sec:cm-reddening}

We first characterize rigidity in terms of the elementary sources $P_{e_i}=S_{-e_i}$ of Section~\ref{sec:current-simples}. They depend only on the principal part $B$. We then prove that the simple characters span the upper cluster algebra if $B$ admits a reddening sequence. Recall that a monoidal category is \emph{rigid} if each object has both a left and a right dual.

\subsection{A criterion for rigidity}

\begin{thm}[Rigidity and extremal exponents]\label{thm:cm-rigid}
For every compatible pair the following conditions are equivalent.
\begin{enumerate}
\item All elementary sources for $B$ are finite dimensional.
\item The current category $\Rep$ is rigid.
\item The category $\cur$ is rigid.
\item Each $x\in\ZZ^m$ occurs as the least exponent of a normalized simple.
\end{enumerate}
These conditions are invariant under mutation. When they hold, both the least exponent and the greatest exponent give bijections from the isomorphism classes of normalized simples to $\ZZ^m$ in every seed.
\end{thm}
\begin{proof}
By \cite[Theorem~15.4]{Fcr} conditions (i) and (ii) are equivalent. Proposition~\ref{prop:current-simple} gives a unique normalized simple of least exponent $x$ precisely when $S_{\pi x}$ is finite dimensional. Since $\pi$ is surjective, \cite[Theorem~11.2]{Fcr} gives the equivalence of (i) and (iv). Theorem~\ref{thm:currentmutation} and the bijections \eqref{eq:trop} preserve (iv) under mutation.

To compare duals, work in fusion order. Reversing the product interchanges left and right duals. We identify the component of exchange degree $p\in\ker J$ with the component of weight $\pi p$ in $\Rep$. Any dual of an object in degree $p$ lies in degree $-p$. Indeed evaluation and coevaluation involve only that summand of the dual, so the composite in the triangle identity for the dual vanishes on every other summand. Hence those summands are zero. The same argument applies to weights in $\Rep$. Since $\Omega$ vanishes on $\ZZ p\times\ZZ p$, placing a dual from $\Rep$ in degree $-p$ preserves both triangle identities. Conversely, forgetting the exchange degree preserves them for such a pair. Taking finite direct sums over the components proves that (ii) implies (iii).

Suppose (iii) holds. For each mutable $i$ take the line of exponent $e_i$. In $\Rep$ this is the product of the sink $L(e_i)$ and the translation line $D_{Je_i}$, up to a grading shift. Indeed its charge is $Je_i$, its weight is $e_i-BJe_i$ and its current operators vanish. By the preceding comparison it has both duals in $\Rep$. The translation line is invertible by \cite[Theorem~13.1]{Fcr}. Thus $L(e_i)$ has a left dual, which gives the finiteness of $P_{e_i}$ by \cite[Theorem~15.4]{Fcr}. This proves (i).

For a normalized simple in seed $t$ let $x_t,y_t$ be its least and greatest exponents. Write $p_{B_t}(g)$ for the greatest charge of the finite-dimensional simple $S_g$ for the principal matrix $B_t$. By \cite[Theorem~12.2]{Fcr} both extremal coefficients are one and
\begin{equation}\label{eq:cm-greatest}
 y_t=x_t+E_t p_{B_t}(\pi x_t),\qquad x_t=y_t-E_t p_{-B_t}(\pi y_t).
\end{equation}
Under (i) both functions $p_{B_t}$ and $p_{-B_t}$ are defined on the whole lattice by \cite[Theorems~11.2 and~13.3]{Fcr}. Hence the two formulas give mutually inverse bijections on $\ZZ^m$.
\end{proof}

\subsection{The successor of a seed}

A \emph{reddening sequence} for $B$ is a sequence of mutations that takes the lower $n$ rows of $\binom B{I_n}$ to a negative permutation matrix. Equivalently, one may require only that all entries in these rows be nonpositive after the last mutation \cite[Proposition~2.4]{Keller}. To compare conventions, apply that proposition to the framed quiver of the opposite orientation. Its column matrix in our arrow convention is $-\binom B{I_n}$, and mutation commutes with negation. We allow a final relabeling of the mutable vertices.

\begin{thm}[Reddening and the upper cluster algebra]\label{thm:current-upper}
Suppose $B$ admits a reddening sequence. Then $\cur$ is rigid. In each seed, normalized simples up to isomorphism are parametrized by $\ZZ^m$ via either extremal exponent. Moreover the character map
\[ \ch: K_0(\cur,*)\xrightarrow{\ \sim\ }\UCA \]
is an isomorphism of $\mathbb A$-algebras. The normalized simple characters form an $\mathbb A$-basis.
\end{thm}

Theorems~\ref{intro:mutation} and~\ref{intro:seed} also apply when rigidity fails. Take the oriented triangle with four arrows on each side and principal coefficients. An elementary sink has neither a left nor a right dual by \cite[Example~16.5]{Fcr}, so Theorem~\ref{thm:current-upper} rules out a reddening sequence.

For the proof, suppose now that $B$ admits a reddening sequence and apply it to the initial seed $t$. We call the resulting seed $s$, with the mutable vertices permuted as in the following proof, a \emph{successor} of $t$. We use $s$ first to obtain the elementary sources and then to bound the support of an expansion in simple characters.

\begin{lem}\label{lem:current-successor}
We can relabel the mutable vertices so that $B_s=B$ and the mutable part of the least exponent of $X_s^{e_j}$ in $t$ is $-e_j$ for $1\le j\le n$. For principal coefficients these least exponents are $(-e_j,0)$. In particular all elementary sources for $B$ are finite dimensional.
\end{lem}
\begin{proof}
Start with principal coefficients and apply Proposition~\ref{prop:cm-principal-path}. Since $C_s$ is a negative permutation matrix, $G_s=C_s$. Permute the mutable vertices so that $G_s=C_s=-I_n$. Then $B_s=C_s^{\tr}BC_s=B$. By Theorem~\ref{thm:currentmutation} and Proposition~\ref{prop:current-simple}, transporting the mutable coordinate lines back to $t$ gives the elementary sources $P_{e_j}$. Thus all of them are finite dimensional.

For other compatible pairs, transport the mutable coordinate lines of $s$ back along the same path. The mutable coordinates in \eqref{eq:trop} use only the mutable coordinates of the argument and the principal matrix. Thus the mutable parts are independent of the frozen rows and of the compatible form.
\end{proof}

\subsection{Comparing expansions in adjacent seeds}

We now assume only that all elementary sources are finite dimensional. We adapt the argument for pointed bases in \cite{Qin} and its integral quantum form in \cite[Proposition~2.5]{FL}. The coordinate change acts on the skew field, so we cannot apply it term by term to an infinite expansion. We compare the coefficients separately on each affine line of exponents parallel to the mutation column. For a pair of corresponding simples, at least one of the two slices through their least exponents consists of the vacuum line alone. This lets us recover the coefficients along that line from a finite Laurent polynomial.

Let $t$ be any seed. Theorem~\ref{thm:cm-rigid} gives a pointed character $Z_t(x)$ for each $x\in\ZZ^m$. For $z\in\UCA$ write $\operatorname{supp}_t(z)$ for its finite set of exponents in that seed. Successive subtraction gives a unique formal expansion
\begin{equation}\label{eq:cm-formal}
 z=\sum_{x\in\ZZ^m}a_t(x)Z_t(x),\quad
 a_t(x)\in\mathbb A,\quad
 \operatorname{supp}(a_t)\subseteq\operatorname{supp}_t(z)+E_t\N^n .
\end{equation}
Here $\operatorname{supp}(a_t)=\{x:a_t(x)\ne0\}$. For each exponent $x$ only finitely many elements of $\operatorname{supp}_t(z)+E_t\N^n$ lie below $x$, since $E_t$ has a left inverse. Subtract at $x$ the contributions of the strictly smaller indices. The remaining coefficient is $a_t(x)$, since $Z_t(x)$ has coefficient one at $x$. This proves existence and uniqueness coefficient by coefficient in seed $t$.

\begin{lem}\label{lem:cm-adjacency}
Suppose the elementary sources are finite dimensional. For adjacent seeds $t,t'$ related by mutation at $i$ we have $a_t(x)=a_{t'}(\phi_i(x))$. Only finitely many coefficients in either expansion are nonzero on each line parallel to its mutation column.
\end{lem}
\begin{proof}
Use the notation of Section~\ref{sec:current-slices}, so $u+kb$ has grade $u\in G$. Identify grades in the two seeds by $u\mapsto Ru$. Every exponent $u+kb$ has $i$-th coordinate $u_i$. The projected external columns $v_j$, $j\ne i$, are linearly independent because the exchange columns are. They generate the same monoid $\Gamma_i=\sum_{j\ne i}\N v_j$ of grades in both seeds, since $v'_j=Rv_j$. Write $u\preceq v$ if $v-u\in\Gamma_i$.

We first show that the change of coordinates respects the decomposition of a finite Laurent polynomial into homogeneous components. Over $\QQ(q)$ a component of grade $u$ has the form $X^u f(X^b)$ for a Laurent polynomial $f$ in one variable. Under mutation $X^b$ goes to $X'^{-b'}$, and \eqref{eq:cm-exchange} takes $X^u$ to $X'^{Ru}$ times a rational function of $X'^{b'}$ on the right. This follows by factoring out one monomial in the exchange sum and commuting the remaining factors past monomials. The same description holds for inverses. Terms of distinct grades with rational coefficients of this form are independent, by clearing a common right denominator and using the Laurent basis. Thus the finite Laurent expansions of $z$ in the two seeds agree grade by grade under the coordinate change.

Project the two finite supports to the common lattice of grades and take the Minkowski sum of their union with $\Gamma_i$. Every grade in this set has only finitely many predecessors there. For a fixed grade the possible indices in \eqref{eq:cm-formal} have one-color charges bounded below in their respective seeds. Indeed for each initial support exponent the projected displacement fixes all external multiplicities, leaving only nonnegative multiples of its mutation column to be added.

We prove both assertions simultaneously by induction on the grade. We need finiteness on each line because even one smaller grade could otherwise contribute infinitely many terms. At $u$ subtract from $z$ the full simple characters whose least exponents have strictly smaller grades, with the coefficients already matched. There are finitely many of them by induction, and each pair represents the same element by Theorem~\ref{thm:currentmutation}. The residual Laurent expressions still correspond at this grade.

If $u_i\ge0$, every $Z_t(u+kb)$ contributes only $X_t^{u+kb}$ in grade $u$. Indeed a raising word that starts at the vacuum and ends in the same grade uses only color $i$, by independence of the $v_j$. All such modes kill the vacuum by the presentation from $P_{[-\pi(u+kb)]_+}$ in Section~\ref{sec:current-simples}. Hence the residual Laurent polynomial in this grade gives just finitely many $a_t(u+kb)$. Subtract the corresponding finite combination of simple characters. The component of grade $u$ and its counterpart in the primed seed now both vanish, since mutation identifies the corresponding characters. The coefficients just subtracted in the primed seed must agree with those of its formal expansion. Otherwise the difference, bounded below in the primed column direction, would have a first nonzero coefficient, contradicting pointedness.

If $u_i<0$, begin in the primed seed, where $(Ru)_i>0$. The same proof applies because $\phi_i$ is a bijection on the two corresponding fibers of the grade projections. This completes the induction. We have applied mutation only to finite expressions.
\end{proof}

\subsection{Bounds from a seed and its successor}

Assume again that $B$ admits a reddening sequence. Let $s$ be the chosen successor of the initial seed $t$. For a normalized simple and its image under transport to $s$, use $x_t,y_t$ and $x_s,y_s$ as in \eqref{eq:cm-greatest}.

\begin{lem}\label{lem:cm-bound}
Let $L$ be the $m\times m$ matrix whose columns are the least exponents in $t$ of all the variables of $s$, including the frozen variables. Then
\[ LE_s=-E_t,\qquad x_t=Ly_s \]
for every normalized simple transported along this path.
\end{lem}
\begin{proof}
We have $\pi L=-\pi$, and $L$ fixes the frozen vectors. The exchange degrees of the columns of $L$ are the degrees of the seed objects of $s$ in the category at $t$. By the grading calculation in Theorem~\ref{thm:current-seed}, each column of $LE_s$ has zero class in $\ZZ^m/E_t\ZZ^n$. Thus $LE_s=E_tD$ for an integral $n\times n$ matrix $D$. Comparing least terms in the commutation relations yields $L^{\tr}\Omega_tL=\Omega_s$. Consequently
\[ \pi^{\tr}=L^{\tr}\Omega_tLE_s=L^{\tr}\pi^{\tr}D=-\pi^{\tr}D . \]
This gives $D=-I_n$ without any nonsingularity assumption on $\Omega_t$.

Choose $a\in\ZZ^m$ with $\pi a\ge0$ sufficiently large that right multiplication by $X_s^a$ makes every term of the character in $s$ a scalar multiple of a cluster monomial. In $t$ the product has least exponent $x_t+La$, since least exponents add under multiplication and a scalar power of $q$ has no effect on exponents. A term arising from exponent $y$ in $s$ has least exponent $L(y+a)$ in $t$, by multiplication of the individual variables and frozen inverses. Write $y=y_s-E_s d$ with $d\in\N^n$. Then $L(y+a)=L(y_s+a)+E_t d$. For $y\ne y_s$ this is strictly greater than $L(y_s+a)$. Thus the contribution of $y_s$ at its least exponent cannot cancel. Hence $x_t+La=L(y_s+a)$, as claimed.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:current-upper}]
Apply Lemma~\ref{lem:cm-adjacency} at each step of the chosen path. Relabeling permutes the coefficients by uniqueness of the formal expansion. Thus a simple with nonzero coefficient in \eqref{eq:cm-formal} at $t$ has nonzero coefficient at its successor $s$. Its greatest exponent there belongs to $\operatorname{supp}_s(z)+E_s\N^n$, by \eqref{eq:cm-formal} and \eqref{eq:cm-greatest}. Lemma~\ref{lem:cm-bound} therefore gives
\[ x_t\in\bigl(\operatorname{supp}_t(z)+E_t\N^n\bigr)\cap \bigl(L\operatorname{supp}_s(z)-E_t\N^n\bigr) . \]
The intersection is finite. Each point in it has the form $u+E_t d=Lv-E_t e$ for some pair of support exponents $u,v$ and some $d,e\ge0$. There are finitely many such pairs $u,v$, and each fixes the sum $d+e=J_t(Lv-u)$. Thus \eqref{eq:cm-formal} is a finite expansion over $\mathbb A$. Proposition~\ref{prop:current-simple} gives injectivity. Lemma~\ref{lem:current-successor} and Theorem~\ref{thm:cm-rigid} give rigidity and both parametrizations.
\end{proof}

\section{Geometric multiplication and the global cluster basis}\label{sec:current-global}

We compute the graded composition multiplicities in a product of two simples, in any seed and without a reddening assumption. The calculation has two steps. We recover the dimensions of the graded pieces of a simple from the multiplicities of shifted skyscraper sheaves in a direct image. We then use Fei's multiplication theorem to compute the multiplicities for a product. Under reddening, the resulting triangularity identifies the basis of Theorem~\ref{thm:current-upper}.

\subsection{The summand at the origin}

We use constructible complexes of rational vector spaces on complex varieties, with middle perversity. Extending scalars to $\CC$ does not change the dimensions in \eqref{eq:cm-compact}. We suppress the seed index. Fei and Liu \cite{FL} and Fei \cite{Fei} write exponents as rows. To pass to their exchange matrix, skew form, symmetrizer and parameters we take
\[ E_{\mathrm{row}}=-E^{\tr},\qquad \Lambda=-\Omega,\qquad D_{\mathrm{row}}=I_n,\qquad v=q^{-1},\qquad u=v^{-1}=q . \]
Indeed $E_{\mathrm{row}}\Lambda=-\pi$, and $v^{\Lambda(x,y)}=q^{\Omega(x,y)}$ on corresponding vectors. Their displacement vector $-d^{\tr}E_{\mathrm{row}}$ is our $Ed$ after transposition. Their pointed degree, maximal in their order, is our least exponent.

The principal part in their convention is $-B^{\tr}=B$. Thus the quiver used in \cite[Section~2.1]{Fei} has $[-B_{ij}]_+$ arrows from $i$ to $j$. Dualizing a representation generated by its framing gives a \emph{costable} representation of this opposite quiver, in which the kernel of the map to the outgoing framing spaces contains no nonzero subrepresentation. Consequently $X_{a,b}(d)$ of Section~\ref{sec:current-simples} identifies with Fei's smooth space with incoming and outgoing framing multiplicities $(a,b)$.

Let $U_d$ be the affine quotient of unframed representations of the opposite quiver of dimension $d$. Its points classify semisimple representations up to isomorphism, and $0_d$ represents the direct sum of vertex simples. Setting the framing maps to zero embeds $U_d$ in the affine framed quotient $Y_{a,b}(d)$. Write
\[ \rho:X_{a,b}(d)\longrightarrow Y_{a,b}(d),\qquad \mathcal P_{a,b}(d)=R\rho_*\QQ[D] \]
for the projective quotient map of \cite[Section~2.1]{Fei} and its shifted direct image. Here $D$ is the dimension used in \eqref{eq:cm-compact}, and we take the zero complex for an empty space. Since $\rho$ is projective and the source is smooth, the decomposition theorem \cite[Theorem~1.6.1]{dCM} makes $\mathcal P_{a,b}(d)$ a \emph{semisimple complex}, a finite sum of shifts of simple perverse sheaves. Let $K_g(d)$ be the sum of the shifted simple constituents whose supports lie in $U_d$, regarded as a complex on $U_d$. Its isomorphism class depends only on $g=a-b$ and $d$ by \cite[Proposition~4.2]{Fei}.

For a semisimple complex $K$ on $U_d$ write ${}^{\mathfrak p}\mathcal H^j K$ for its $j$-th perverse cohomology sheaf. Define
\[ \nu_d(K)=\sum_j q^{-j}\operatorname{mult}_{0_d}({}^{\mathfrak p}\mathcal H^j K), \]
where $\operatorname{mult}_{0_d}$ counts copies of the skyscraper sheaf at $0_d$ in that sheaf. Thus $\nu_d(K[k])=q^k\nu_d(K)$. For complexes $K,K'$ on $U_d,U_e$, respectively, denote by $K\odot K'$ the derived direct image of their external product along the direct sum morphism $U_d\times U_e\to U_{d+e}$.

\begin{lem}\label{lem:current-nu}
For $g\in\ZZ^n$, $d,e\in\N^n$ and semisimple complexes $K,K'$ on $U_d,U_e$, respectively, we have
\[ \nu_d(K_g(d))=c_{B,g}(d),\qquad \nu_{d+e}(K\odot K')=\nu_d(K)\nu_e(K') . \]
\end{lem}
\begin{proof}
Let $i$ be the inclusion of a point. Consider the natural map $i^!K\to i^*K$ from costalk to stalk. Its rank on cohomology in degree $j$ equals the multiplicity of the skyscraper sheaf at that point in ${}^{\mathfrak p}\mathcal H^j K$. Indeed, for any other simple perverse sheaf, the costalk is in strictly positive degrees and the stalk in strictly negative degrees. The corresponding weak inequalities follow from the support and cosupport conditions for the perverse $t$-structure. A degree-zero contribution would give a subobject or quotient supported at that point by adjunction. For the skyscraper sheaf itself the map is the identity.

Assume $X=X_{a,b}(d)$ is nonempty and write $Z=\rho^{-1}(0_d)$. Use the original description of $X$ by representations generated by the framing. All maps from the framing to itself along nontrivial paths vanish on $Z$, by the invariant functions in \cite[Section~2.1]{Fei}. Since the images of paths from the framing span the representation, the outgoing framing maps vanish. The remaining condition is nilpotence of the unframed representation. Forgetting the outgoing maps expresses $X$ as a vector bundle over $X_{0,b}(d)$. Thus $Z$ is the \emph{core}, the nilpotent locus in its zero section. By the proof of \cite[Proposition~3.1]{Fcr}, restriction $H^*(X_{0,b}(d))\to H^*(Z)$ is an isomorphism. Hence $H^*(X)\to H^*(Z)$ and $H_*(Z)\to H_*(X)$ are isomorphisms. Write $H_Z^*(X)$ for cohomology with support in $Z$. Since $X$ is smooth and $Z$ proper, duality identifies the latter map with $H_Z^*(X)\to H_c^*(X)$ in complementary degrees.

Proper base change for $\rho$ and the corresponding statement for costalks identify the map from costalk to stalk in degree $j$ with the composite
\[ H_Z^{D+j}(X)\longrightarrow H_c^{D+j}(X) \longrightarrow H^{D+j}(X)\longrightarrow H^{D+j}(Z) . \]
Its first and last arrows are isomorphisms. All shifted skyscraper summands supported at $0_d$ in $\mathcal P_{a,b}(d)$ occur in $K_g(d)$, so their multiplicity in perverse degree $j$ is $\dim(S_g)_{d,j}$ by \eqref{eq:cm-compact}. The middle maps for $j$ and $-j$ are transposes by Poincar\'e duality, since $X$ is smooth of complex dimension $D$. Their ranks are equal, so weighting by $q^{-j}$ gives $c_{B,g}(d)$. When $X$ is empty both sides vanish.

The direct sum morphism is finite by \cite[Lemma~2.1]{MR} at zero stability, where every representation is semistable and the polystable ones are precisely the semisimple representations. See also \cite[Lemma~3.20]{Dav}. The finite direct image is semisimple by the argument in \cite[Lemma~5.1]{Fei}. Only $(0_d,0_e)$ lies over $0_{d+e}$, by uniqueness of the decomposition into simple summands. Proper base change and the K\"unneth isomorphism therefore identify the map from costalk to stalk with the tensor product of the two maps. Its image is the tensor product of the images, proving the second identity.
\end{proof}

\subsection{Composition multiplicities}

Let $x,x'$ be two least exponents and write $g=\pi x$, $g'=\pi x'$. For $r,s\in\N^n$ we use compatibility to compute the change in the exponent of $q$ when the two monomial exponents increase by $Er$ and $Es$, respectively.
\[ \kappa(r,s)=\Omega(x+Er,x'+Es)-\Omega(x,x')=g\cdot s-g'\cdot r-r^{\tr}Bs . \]
For $c\in\N^n$ let $N_{g,g'}(c)$ be the semisimple complex on $U_c$ of \cite[(5.1)]{Fei}. We can characterize these complexes by the multiplication formula of \cite[Theorem~5.2]{Fei}. For each $d\in\N^n$ we have
\begin{equation}\label{eq:cm-geometric}
 \bigoplus_{r+s=d}\bigl(K_g(r)\odot K_{g'}(s)\bigr)[\kappa(r,s)]
 \simeq
 \bigoplus_{c+e=d} N_{g,g'}(c)\odot K_{g+g'+Bc}(e) .
\end{equation}
All indices of summation belong to $\N^n$. The opposite quiver is finite and has no loops or oriented two-cycles. For the two pairs of framing vectors choose $(a,b),(a',b')$ with $a-b=g$, $a'-b'=g'$. Increase both entries of a pair by the same vector until $a+a'\ge d$ and $b+b'\ge d$. These are the framing hypotheses of the theorem, which also gives independence of the choice. The term $Bc$ is the transpose of $-c^{\tr}B$. Since $K_g(0)$ is the unit on a point, the summand with $c=d$ is $N_{g,g'}(d)$. Cancel the other semisimple summands in \eqref{eq:cm-geometric} to determine this isomorphism class by induction on $\sum_j d_j$.

\begin{prop}\label{prop:cm-geometric}
For finite-dimensional $S(x),S(x')$ the normalized product of characters is
\begin{equation}\label{eq:cm-product}
 q^{-\Omega(x,x')} Z(x)Z(x')=\sum_{c\in\N^n}\nu_c(N_{g,g'}(c))\, Z(x+x'+Ec) .
\end{equation}
Here $Z(y)$ initially denotes the formal series \eqref{eq:pointed}. Only finitely many coefficients are nonzero, and all corresponding simples are finite dimensional. The coefficient at $c=0$ is one. If $g\ge0$ or $g'\le0$, the coefficients for $c\ne0$ belong to $q\N[q]$.
\end{prop}
\begin{proof}
Apply Lemma~\ref{lem:current-nu} to \eqref{eq:cm-geometric}. On the left the shifts give precisely the powers $q^{\kappa(r,s)}$ in the coefficient of $X^{x+x'+Ed}$ of the normalized product. On the right the mutable part of $x+x'+Ec$ is $g+g'+Bc$. For fixed $d$, a term on the right can contribute only when $c\le d$, since the columns of $E$ are independent. Thus the comparison is finite for each monomial and gives \eqref{eq:cm-product} by \eqref{eq:pointed}. Taking $d=0$ shows that the leading coefficient is one.

All Laurent coefficients on the right belong to $\N[q^{\pm1}]$. The left side has finite support, and different $c$ give distinct least exponents. Hence only finitely many terms occur, and each contributing simple has finite support. By Proposition~\ref{prop:current-simple} the coefficient of $q^k$ in $\nu_c(N_{g,g'}(c))$ counts copies of $q^k S(x+x'+Ec)$ in a composition series of $q^{-\Omega(x,x')}(S(x)*S(x'))$.

For $c\ne0$ and either of the specified sign conditions, \cite[Lemma~5.4]{Fei} places $N_{g,g'}(c)$ in strictly negative perverse degrees. Only strictly positive powers of $q$ therefore occur in $\nu_c(N_{g,g'}(c))$.
\end{proof}

\begin{thm}[The global cluster basis]\label{thm:current-global}
If $B$ admits a reddening sequence, the normalized simple characters form the global cluster basis of Fei and Liu \cite{FL}. Its structure constants are graded composition multiplicities of products in cluster order.
\end{thm}
\begin{proof}
By Theorems~\ref{thm:currentmutation} and~\ref{thm:current-upper}, the basis is pointed in every seed with exactly one element for each \emph{tropical point}, a family of exponents related by tropical mutation. Indeed the $i$-th row of $E_{\mathrm{row}}$ is $-\bcol_i^{\tr}$, so the row rule of \cite[Section~1]{FL} is precisely \eqref{eq:trop}. Graded transpose gives bar invariance. By Theorem~\ref{thm:current-seed} the basis contains all cluster monomials.

For left multiplication by a seed variable we have $g\ge0$. By Proposition~\ref{prop:cm-geometric}, the coefficient of $Z(x+x')$ in the normalized product \eqref{eq:cm-product} is one. Every other basis element $Z(x+x'+Ec)$ that occurs has least exponent strictly greater than $x+x'$ in the order $\le_E$, and its coefficient belongs to $q\N[q]\subset u\ZZ[u]$. Thus the normalized multiplication is unitriangular in every seed. These are the common triangularity conditions of \cite[Section~2]{FL}. The mutable matrix is skew-symmetric, admits a reddening sequence and has the compatible quantization specified above. The uniqueness theorem \cite[Theorem~2.8]{FL} identifies the basis.

For the ordinary product $Z(x)Z(x')$ the structure constant at $Z(x+x'+Ec)$ is $q^{\Omega(x,x')}\nu_c(N_{g,g'}(c))$. It records the shifts of that simple in $S(x)*S(x')$, by \eqref{eq:cm-product} and finite length.
\end{proof}

The opening example already gives a repeated composition factor. Write $c=\ch C$. Since $(\ch A)(\ch N)=1+qc$ and $(\ch A)c=q^2c(\ch A)$, induction gives
\[ (\ch A)^r(\ch N)^r=\prod_{j=0}^{r-1}(1+q^{2j+1}c). \]
Both $A^{*r}$ and $N^{*r}$ are simple, since each is represented by a line in a suitable seed. For $r=4$ the term $q^8c^2$ arises from precisely two pairs of exponents, $1+7$ and $3+5$. Thus $q^8(C*C)$ occurs twice in $A^{*4}*N^{*4}$.

\begin{example}\label{ex:cm-two}
For $1\to2$ with principal coefficients the two exchange columns are $\bcol_1=-e_2+e_3$ and $\bcol_2=e_1+e_4$. Mutate first at $2$, then at $1$. The intermediate columns are $e_2+e_3,-e_1-e_4$, and the final ones are $-e_2-e_3,e_1-e_4$. Thus the final frozen matrix is $-I_2$. Write $t,t',s$ for the three seeds. We have
\begin{align*}
 X_s^{e_2}=X_{t'}^{e_2}&=X_t^{-e_2}+X_t^{-e_2+\bcol_2},\\
 X_s^{e_1}=X_{t'}^{-e_1}+X_{t'}^{-e_1+e_2+e_3}
   &=X_t^{-e_1}+X_t^{-e_1+\bcol_1}+X_t^{-e_1+\bcol_1+\bcol_2}.
\end{align*}
The last expression is $Z_t(-e_1)$. Its three exponents correspond to the zero quotient, the simple quotient and the indecomposable projective at $1$ itself, as in \cite[Theorem~11.5]{Fcr}. Here $L=\operatorname{diag}(-1,-1,1,1)$ in Lemma~\ref{lem:cm-bound}.

Multiplying on the left by $X_t^{e_1}$ gives $1+qZ_t(\bcol_1)$, since $Z_t(\bcol_1)=X_t^{\bcol_1}+X_t^{\bcol_1+\bcol_2}$. The term $qZ_t(\bcol_1)$ is the character of the subobject in the first sequence of \eqref{eq:cm-sequences} after transport from $t'$ to $t$. We obtain
\[ 0\longrightarrow q S_t(\bcol_1)\longrightarrow S_t(e_1)*S_t(-e_1)\longrightarrow\mathbf1\longrightarrow0 . \]
\end{example}

\section{Polynomial frozen variables}\label{sec:cm-boundary}

Fix $D\subseteq\{n+1,\dots,m\}$. We now invert only the frozen variables whose indices lie outside $D$. Let $\CA^D$ be the $\mathbb A$-algebra generated by all seed variables and the inverses of the frozen variables outside $D$. In each seed $t$ the monomials $X_t^x$ with $x_f\ge0$ for all $f\in D$ span a subalgebra over $\mathbb A$. Let $\UCA^D$ be the intersection of these subalgebras over all seeds.

An object is \emph{regular along $D$} if every exponent $x$ in its support has $x_f\ge0$ for all $f\in D$. Write $\mathcal R^D_t$ for the full subcategory of regular objects in $\mathcal R_t$. For a nonzero object $M$ and a frozen index $f$, let $m_f(M)$ be the minimum of $x_f$ over the support of $M$.

\begin{lem}\label{lem:cm-frozen}
For every frozen index $f$ and every nonzero $M$ we have $m_f(\mathsf M_i M)=m_f(M)$.
\end{lem}
\begin{proof}
Consider a slice of grade $u$ at a mutation $i$, and write $w=u_i$. Let $\beta=b_f$ for the mutation column $b$. If $w\ge0$, the terms arising from a vector at $x=u+kb$ in \eqref{eq:cm-positive} have $f$-th coordinates
\[ x_f+w[\beta]_+-j\beta,\qquad 0\le j\le w . \]
Their minimum is $x_f$, attained at $j=w$ for $\beta\ge0$ and at $j=0$ for $\beta\le0$. These terms cannot cancel because their coefficients are nonnegative. For $w<0$ use the same calculation on the reflected slice in the reverse direction. The grades correspond bijectively, so taking the minimum over slices proves the claim.
\end{proof}

\subsection{Regular simples}

A seed \emph{optimizes} $f$ if the $f$-th row of its extended matrix is nonnegative or nonpositive. Equivalently the frozen vertex is a source or a sink relative to the mutable vertices. The following is a categorical version of the regular basis statements in \cite[Corollary~3.4]{FL} and \cite[Corollary~8.2]{Fei}.

\begin{thm}[Polynomial coefficients]\label{thm:cm-regular}
Each $\mathcal R_t^D$ is a Serre subcategory closed under the product and grading shifts. Mutation induces equivalences between these subcategories, and
\[ \CA^D\ \subseteq\ \ch K_0(\mathcal R_t^D,*)\ \subseteq\ \UCA^D . \]
Each subcategory contains the quantum monoidal seeds and exchange sequences of Theorem~\ref{thm:current-seed}. The mutable variables and the frozen variables indexed by $D$ are represented by prime simples.

Suppose $B$ admits a reddening sequence and each $f\in D$ has an optimizing seed. Then $\ch K_0(\mathcal R_t^D,*)=\UCA^D$. The characters of the normalized regular simples are the elements of the global cluster basis regular along $D$, and they form an $\mathbb A$-basis of $\UCA^D$.
\end{thm}
\begin{proof}
Exactness at each exponent gives closure under subobjects, quotients and extensions, the defining properties of a Serre subcategory. Grading shifts preserve support, and multiplication adds exponents. Lemma~\ref{lem:cm-frozen} gives the restricted equivalences. The Grothendieck group of $\mathcal R_t^D$ embeds in that of $\mathcal R_t$, since the normalized regular simples give a subset of the simple basis. Every seed variable and every permitted inverse is regular in its own seed, hence in every seed. This proves the inclusions. The sequences \eqref{eq:cm-sequences} lie in the subcategory since $b^\pm\ge0$, and the proof of the seed axioms applies unchanged.

By the dimension argument in the proof of Theorem~\ref{thm:current-seed}, both factors in any factorization of a coordinate line are lines. For a mutable coordinate line, both factors have zero coordinates throughout $D$, so its purely frozen factor is invertible in the subcategory. For $S_t(e_f)$ with $f\in D$, both factors are purely frozen and one has zero coordinates throughout $D$. The line $S_t(e_f)$ itself has no inverse in the subcategory by regularity. This proves both primeness assertions.

Now assume the hypotheses on reddening and optimizing seeds. Expand a nonzero $z\in\UCA^D$ in the basis of Theorem~\ref{thm:current-upper} and omit zero coefficients. Fix $f\in D$, and let $l$ be the smallest value of $m_f$ among the simples in this finite expansion. Pass to a seed optimizing $f$. This leaves all the minima unchanged.

Suppose first that the $f$-th row is nonnegative. The least exponent of each simple realizes its minimum at $f$. Among the simples with minimum $l$, choose one whose least exponent is minimal in the seed order. Its monomial cannot cancel. Any other contribution there would have to come from another simple with minimum $l$ and a strictly smaller least exponent. Since $z$ is regular at $f$, we obtain $l\ge0$.

When the row is nonpositive, each greatest exponent realizes the minimum at $f$. These exponents distinguish the simples by \eqref{eq:cm-greatest} and its inverse. Among the simples with minimum $l$, choose one whose greatest exponent is maximal in the seed order. The same argument gives $l\ge0$. Lemma~\ref{lem:cm-frozen} transports the conclusion back to $t$. The optimizing seed can be chosen separately for each $f$, so every simple in the expansion is regular along all of $D$. This proves spanning. Apply Theorem~\ref{thm:current-global} for the identification.
\end{proof}

\begin{cor}
If $\CA^D=\UCA^D$, then $\mathcal R_t^D$ is a monoidal categorification of $\CA^D$. For $D=\{n+1,\dots,m\}$ this uses no frozen inverses.
\end{cor}
\begin{proof}
Apply the two inclusions and the seed assertion of Theorem~\ref{thm:cm-regular}, as in Corollary~\ref{cor:cm-categorification}.
\end{proof}

\begin{example}
For principal coefficients every frozen row is nonnegative in the initial seed. Thus, if $B$ admits a reddening sequence, Theorem~\ref{thm:cm-regular} identifies the regular basis for every subset $D$. When $D$ contains every frozen index, a simple is regular precisely when the frozen part of its initial least exponent is nonnegative. For the one-vertex seed the exchange at the mutable vertex $1$ has $C_+=S(e_2)$ and $C_-=\mathbf1$. Both nonsplit extensions therefore exist with polynomial coefficients.
\end{example}

\subsection{Localization and the Serre quotient}

Fix $t$ and abbreviate $\mathcal C=\mathcal R_t^D$. Let $L_f=S_t(e_f)$ for $f\in D$, and let $P_D$ be the quantum polynomial subalgebra of $K_0(\mathcal C,*)$ generated over $\mathbb A$ by the $[L_f]$. Under the character its basis consists of the $X_t^a$ for nonnegative $a$ supported on $D$. Let $\mathcal I_D$ be the smallest \emph{Serre tensor ideal} containing the $L_f$, that is, the smallest Serre subcategory containing them and closed under multiplication on either side by every object of $\mathcal C$.

\begin{prop}\label{prop:cm-localization}
For every compatible pair the following assertions hold.
\begin{enumerate}
\item The ring $K_0(\mathcal C,*)$ is free on either side over $P_D$, with basis the classes of normalized simples $S$ satisfying $m_f(S)=0$ for every $f\in D$. Inverting the classes $[L_f]$ gives $K_0(\mathcal R_t,*)$.
\item The product descends to a biexact monoidal product on the Serre quotient $\mathcal C/\mathcal I_D$, and
\[ K_0(\mathcal C/\mathcal I_D,*)\simeq K_0(\mathcal C,*)/([L_f]:f\in D) . \]
The classes of the images of these same simples form an $\mathbb A$-basis of the quotient ring.
\end{enumerate}
\end{prop}
\begin{proof}
For $a$ supported on $D$ we have $\Omega_t(a,E_t d)=0$, even if $a$ has negative coordinates. Hence in the full category
\[ X_t^a Z_t(x)=q^{\Omega_t(a,x)}Z_t(x+a),\qquad Z_t(x)X_t^a=q^{-\Omega_t(a,x)}Z_t(x+a) \]
by \eqref{eq:pointed}. For a regular simple $S$, subtract $\sum_{f\in D}m_f(S)e_f$ from its least exponent. The translation preserves the mutable part of the exponent, so the result is again the least exponent of a finite-dimensional simple. This simple is regular with all the specified minima zero. This translation is unique, and the two formulas prove the basis assertion. They also show that each $[L_f]$ commutes up to a power of $q$ with every simple class, so denominators can be moved to either side of a finite sum. The embedding into the quantum torus shows that none of these denominators is a zero divisor. For each simple in the full category, tensoring with sufficiently high powers of the $L_f$ gives a regular simple. This proves the localization assertion.

A regular simple belongs to $\mathcal I_D$ precisely when at least one specified minimum is positive. Such a simple is, up to shift, the product of a regular simple with $L_f$ for the corresponding $f$. Conversely, if a factor has positive minimum at $f$, so does every constituent of its product with a regular object, by addition of supports. By exactness the objects filtered by these simples form a Serre tensor ideal.

By \cite[Lemma~12.10.6]{Stacks} the Serre quotient inverts morphisms whose kernel and cokernel lie in $\mathcal I_D$. Biexactness and the tensor ideal property show that multiplication in either variable preserves these morphisms. Thus the product and its constraints descend, and the descended product is exact in each variable by the universal property.

A simple outside $\mathcal I_D$ remains simple in the quotient. Indeed write a morphism to its image as a fraction $fs^{-1}$, where the kernel and cokernel of $s$ lie in $\mathcal I_D$. Its image is zero or the whole simple by exactness applied to $f$. If the morphism is nonzero and its domain is also the image of a surviving simple, then $s$ surjects onto that simple and $f$ kills $\ker s$. Thus $f$ factors through an isomorphism between the two original simples. In particular distinct surviving simples remain distinct. As every object has finite length, the images of composition series account for all simple objects of the quotient. The kernel on Grothendieck groups is therefore spanned by the classes of simples in $\mathcal I_D$. These are precisely the simple classes divisible by some $[L_f]$, which proves the ring formula and the basis assertion.
\end{proof}

\begin{example}\label{ex:cm-specialization}
Take $E=(0,1,-1)^{\tr}$ and $\Omega_{12}=1$, with all other entries above the diagonal zero. Leave both frozen variables uninverted. Mutation at $1$ gives
\[ Z(-e_1+e_3)=X^{-e_1+e_3}+X^{-e_1+e_2} . \]
Each frozen coordinate vanishes at one of the two exponents, so the simple survives in the quotient of Proposition~\ref{prop:cm-localization}. Its Laurent expression vanishes when we set both frozen variables to zero. Thus the kernel of evaluation in this seed strictly contains the ideal generated by the frozen variables. The line of exponent $e_1$ also survives. The product of its class with the class of the simple has character $X^{e_3}+qX^{e_2}$ before passage to the quotient. Hence the product of these two nonzero classes in the quotient is zero.
\end{example}

\section*{Notation}
\begin{center}
\small
\renewcommand{\arraystretch}{1.02}
\begin{tabular}{@{}llr@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
$E,B,P,\Omega$ & Exchange matrix, principal part, arrow counts, skew form & \ref{sec:current-data}\\
$\pi,\bcol_j$ & Mutable projection and column $Ee_j$ & \ref{sec:current-data}\\
$Jx,\bar x$ & Charge and exchange degree of an exponent & \ref{sec:current-data}\\
$E_{j,k},F_{j,k},H_{j,r}$ & Raising operators, lowering operators and power sums & \ref{sec:current-data}\\
$\eps_j,R_j(z)$ & Charge sign and mixed commutator series & \ref{sec:current-data}\\
$MN,M*N$ & Fusion in frame order and its reverse & \ref{sec:current-data}\\
$b=\bcol_i,R,\phi_i$ & Mutation column, linear map and tropical mutation & \ref{sec:current-data}\\
$P_b,L(a)$ & Source of weight $-b$ and sink of weight $a$ & \ref{sec:current-simples}\\
$S_g,S(x),Z(x)$ & Simple with vacuum at charge zero, its translate and character & \ref{sec:current-simples}\\
$X_{a,b}(d),c_{B,g}(d)$ & Framed moduli space and graded dimension at charge $d$ & \ref{sec:current-simples}\\
$\mathcal R^{\mathrm{pres}}(E,\Omega)$ & Category of subquotients of sums of shifted words & \ref{sec:current-simples}\\
$W,W'$ & Ordered product of frames before and after reflection & \ref{sec:current-simples}, \ref{sec:cm-transport}\\
$s_{M,N}$ & Normalized restriction to separated groups & \ref{sec:current-simples}\\
\addlinespace[4pt]
$\rho,\nu,T_\rho$ & Series, reciprocal series and truncated multiplication & \ref{sec:rankone}\\
$\kappa_\rho,D_r^\rho$ & Clifford pairing and polynomial divided difference & \ref{sec:rankone}\\
$U,a_X$ & Reflection in one color and its inclusion or projection & \ref{sec:rankone}\\
$o_W,t_W$ & Bottom and top vectors of a word & \ref{sec:cm-rankwords}\\
$A_W,b_W$ & Comparison of one-color words and the composite $A_W a_W$ & \ref{sec:cm-rankwords}, \ref{sec:current-natural}\\
\addlinespace[4pt]
$G,u,k,X_u$ & Grade lattice, grade, one-color charge and slice & \ref{sec:current-slices}\\
$v_j,m_j,\lambda_j$ & Grade, one-color charge and sign for $j\ne i$ & \ref{sec:current-slices}\\
$p_j,s_j$ & Numbers of arrows $i\to j$ and $j\to i$ & \ref{sec:current-slices}\\
$\ell,C_r$ & Frozen contribution and correction to the power sums & \ref{sec:current-slices}\\
$T_j(z),e_j^u,f_j^u$ & External letter and maps encoding the external modes & \ref{sec:current-slices}\\
$\iota,\varpi$ & Insertion and projection at the two outer letters & \ref{sec:current-slices}\\
$\delta$ & Bicharacter on the lattice of slice grades & \ref{sec:current-slices}\\
$D_\sigma,\Delta_d$ & Flag polynomial and product of Vandermonde polynomials & \ref{sec:current-flag-quotient}\\
$I,I^-,J_{\mathrm{cut}}$ & Order, tail and cut ideals & \ref{sec:current-flag-quotient}\\
$A_a,B_a,B_0$ & Polynomials of a letter and the product of the $B_a$ & \ref{sec:cm-transport}\\
$\mathcal Z,m_\sigma$ & Intermediate quotient and maps from ordered products & \ref{sec:cm-transport}\\
$\mathcal Y_u,M_\sigma$ & Quotient before alternation and maps to the slice & \ref{sec:current-descent}\\
$I_a,\mathcal D_a$ & Interchange and deletion of an external root & \ref{sec:current-descent}\\
$\Psi_{W,u},\mathsf M_i$ & Isomorphism of slices and mutation functor & \ref{sec:cm-transport}, \ref{sec:current-descent}\\
$\widehat s_{W,Y}$ & Signed restriction to separated groups & \ref{sec:cm-fusion}\\
\addlinespace[4pt]
$\varphi_i^B,f^a_{B,g}$ & Mutable tropical map and graded dimensions on a line & \ref{sec:cm-chars}\\
$\mathbb L_a,\sigma_{a,c}$ & Line of exponent $a$ and vacuum-preserving interchange & \ref{sec:cm-detection}\\
$r_f,A_i$ & Frozen linear form and sign exponent of the tensor isomorphism & \ref{sec:cm-return}\\
$K_E,\ell_\pm$ & Bilinear form and frozen terms for the interchange sign & \ref{sec:cm-return}\\
$C_s,G_s$ & Frozen rows and least mutable exponents in the initial seed & \ref{sec:current-consequences}\\
$\CA,\UCA$ & Quantum cluster and upper cluster algebras & \ref{sec:current-consequences}\\
$a_t(x)$ & Formal coefficient of the simple character $Z_t(x)$ & \ref{sec:cm-reddening}\\
$x_t,y_t$ & Least and greatest exponents in seed $t$ & \ref{sec:cm-reddening}\\
$K_g(d),N_{g,g'}(c)$ & Complexes for a simple and for geometric multiplication & \ref{sec:current-global}\\
$\nu_d$ & Graded multiplicity of the skyscraper sheaf at the origin & \ref{sec:current-global}\\
$\mathcal R^D_t,m_f(M)$ & Regular objects and the least value of frozen coordinate $f$ & \ref{sec:cm-boundary}\\
\bottomrule
\end{tabular}
\end{center}

\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT 6.3 Astra to explore proof arguments, draft the paper, and revise the exposition. 
The author takes full responsibility for the mathematical content.


\clearpage
\begin{thebibliography}{KKKO}
\small
\setlength{\itemsep}{3pt}
\bibitem[BZ]{BZ} A. Berenstein and A. Zelevinsky, \art{math/0404446}{Quantum cluster algebras}, Adv. Math. 195 (2005), 405--455.
\bibitem[Dav]{Dav} B. Davison, \art{1601.07918v6}{Positivity for quantum cluster algebras}, Ann. of Math. (2) 187 (2018), 157--219. We use the numbering of arXiv:1601.07918v6.
\bibitem[dCM]{dCM} M. A. de Cataldo and L. Migliorini, \art{0712.0349}{The decomposition theorem, perverse sheaves and the topology of algebraic maps}, Bull. Amer. Math. Soc. (N.S.) 46 (2009), 535--633.
\bibitem[DWZ]{DWZ} H. Derksen, J. Weyman and A. Zelevinsky, \art{0904.0676v3}{Quivers with potentials and their representations II. Applications to cluster algebras}, J. Amer. Math. Soc. 23 (2010), 749--790.
\bibitem[F]{Fei} J. Fei, \href{https://hexagonmath.org/pdf/2612.07794v2}{Quantum positivity of global cluster bases}, Hexagon 2612.07794v2 (2026).
\bibitem[Fcr]{Fcr} J. Fei, \href{https://hexagonmath.org/pdf/2612.12300v1}{Current representations of quivers and geometric fusion}, Hexagon 2612.12300v1 (2026).
\bibitem[FL]{FL} J. Fei and T. Liu, \art{2611.38705v3}{Common crystal lattices and upper global bases for quantum cluster algebras}, arXiv:2611.38705v3 (2026).
\bibitem[Fr]{Fr} H. Franzen, \art{1502.04327}{On the semi-stable CoHa and its modules arising from smooth models}, J. Algebra 503 (2018), 121--145.
\bibitem[FM]{FM} H. Franzen and S. Mozgovoy, \art{2111.10114}{Tautological bases of CoHA modules}, arXiv:2111.10114 (2021).
\bibitem[GGL]{GGL} D. Gaiotto, N. Grygoryev and W. Li, \art{2406.07134}{Categories of line defects and cohomological Hall algebras}, J. High Energy Phys. 07 (2026), 048.
\bibitem[HL]{HL} D. Hernandez and B. Leclerc, \art{0903.1452}{Cluster algebras and quantum affine algebras}, Duke Math. J. 154 (2010), 265--341.
\bibitem[KKKO]{KKKO} S.-J. Kang, M. Kashiwara, M. Kim and S.-J. Oh, \art{1801.05145}{Monoidal categorification of cluster algebras}, J. Amer. Math. Soc. 31 (2018), 349--426. We use the numbering of arXiv:1801.05145.
\bibitem[KKOP]{KKOP} M. Kashiwara, M. Kim, S.-J. Oh and E. Park, \art{2608.15020v2}{Monoidal seeds of the categories $\mathcal C_{w,v}$ over quiver Hecke algebras}, arXiv:2608.15020v2 (2026).
\bibitem[K]{Keller} B. Keller, with an appendix by L. Demonet, \art{1904.09247v7}{A survey on maximal green sequences}, Contemp. Math. 758 (2020), 267--286. We use the numbering of arXiv:1904.09247v7.
\bibitem[KS]{KS} M. Kontsevich and Y. Soibelman, \art{1006.2706}{Cohomological Hall algebra, exponential Hodge structures and motivic Donaldson--Thomas invariants}, Commun. Number Theory Phys. 5 (2011), 231--352.
\bibitem[MR]{MR} S. Meinhardt and M. Reineke, \art{1411.4062}{Donaldson--Thomas invariants versus intersection cohomology of quiver moduli}, J. Reine Angew. Math. 754 (2019), 143--178.
\bibitem[NZ]{NZ} T. Nakanishi and A. Zelevinsky, \art{1101.3736v3}{On tropical dualities in cluster algebras}, Contemp. Math. 565 (2012), 217--226.
\bibitem[QT]{QinTri} F. Qin, \art{1501.04085}{Triangular bases in quantum cluster algebras and monoidal categorification conjectures}, Duke Math. J. 166 (2017), 2337--2442.
\bibitem[Q]{Qin} F. Qin, \art{1902.09507}{Bases for upper cluster algebras and tropical points}, J. Eur. Math. Soc. 26 (2024), 1255--1312.
\bibitem[SP]{Stacks} The Stacks Project Authors, \href{https://stacks.math.columbia.edu/tag/02MN}{The Stacks Project, Serre subcategories}, Tag 02MN.
\end{thebibliography}
\end{document}